\documentclass[10pt,a4paper]{amsart}
\usepackage{verbatim}

\usepackage[toc]{appendix}
\usepackage[T1]{fontenc}
\usepackage{graphicx}
\usepackage{enumerate}
\usepackage{amsmath,amsfonts,amssymb}
\usepackage{color}
\def\loc{\operatorname{loc}}
\usepackage{cite}
\usepackage{ latexsym }
\definecolor{citation}{rgb}{0.11,0.67,0.84}
\definecolor{formula}{rgb}{0.1,0.2,0.6}
\definecolor{url}{rgb}{0.11,0.67,0.84}
\usepackage{pgf,tikz}
\usepackage{mathrsfs}
\usepackage{enumitem}
\usepackage{fancyhdr}
\usepackage{nicefrac}
\usepackage{dutchcal}

\newcommand{\medint}{-\kern -,375cm\int}

\newcommand{\medintinrigo}{-\kern -,315cm\int}
\makeatletter
\newcommand{\linethrough}{\mathpalette\@thickbar}
\newcommand{\@thickbar}[2]{{#1\mkern0mu\vbox{
    \sbox\z@{$#1#2\mkern-0.5mu$}%
    \dimen@=\dimexpr\ht\tw@-\ht\z@+2\p@\relax % The +2 represents the vertical shift of the line.
    \hrule\@height0.5\p@ % The 0.5 represent the thickness on the line.
    \vskip\dimen@
    \box\z@}}
}
\makeatother

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\usepackage{dsfont}

\newcommand{\reqnomode}{\tagsleft@false}

\usepackage{hyperref}

\def\dx{\,{\rm d}x}

\def\dt{\,{\rm d}t}
\def\dy{\,{\rm d}y}

\def\dist{\,{\rm dist}}

\def\supp{\,{\rm supp}}
\def\diam{\,{\rm diam}}

\allowdisplaybreaks
\makeatletter
\DeclareRobustCommand*{\bfseries}{%
  \not@math@alphabet\bfseries\mathbf
  \fontseries\bfdefault\selectfont
  \boldmath
}

\makeatother

\newlength{\defbaselineskip}
\newcommand{\mint}{\mathop{\int\hskip -1,05em -\, \!\!\!}\nolimits}

\newcommand{\R}{\mathbb{R}}

\newcommand{\eps}{\varepsilon}

\newcommand{\ti}[1]{\tilde{#1}}

\newcommand{\rr}{\varrho}
\newcommand{\snr}[1]{\lvert #1\rvert}
\newcommand{\nr}[1]{\lVert #1 \rVert}
\newcommand{\rif}[1]{(\ref{#1})}

\newcommand{\stackleq}[1]{\stackrel{\rif{#1}}{ \leq}}

\def\loc{\operatorname{loc}}
\def\eqn#1$$#2$${\begin{equation}\label#1#2\end{equation}}

\def\supp{\,{\rm supp }}

\def\eqn#1$$#2$${\begin{equation}\label#1#2\end{equation}}
\def\rif#1{(\ref{#1})}
\newcommand{\stackgeq}[1]{\stackrel{\rif{#1}}{\geq}}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\cF}{\mathcal{F}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cE}{\mathcal{E}}

\newcommand{\cP}{\mathcal{P}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\Sl}{\mathbb{S}^{\ell}}
\newcommand{\Id}{\mathbb{I}_{3}}
\newcommand{\bH}{\mathbb{H}}
\newcommand{\bM}{\mathbb{M}}
\newcommand{\bV}{\mathbb{V}}
\newcommand{\bY}{\mathbb{Y}}
\newcommand{\bX}{\mathbb{X}}
\newcommand{\bA}{\mathbb{A}}
\newcommand{\bT}{\mathbb{T}}
\newcommand{\fw}{\mathfrak{w}}
\newcommand{\fm}{\mathfrak{m}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\fd}{\mathfrak{d}}
\newcommand{\fD}{\mathfrak{D}}
\newcommand{\fE}{\mathfrak{E}}
\newcommand{\Te}{T_{\eps}}
\newcommand{\etai}{\eta_{\infty}}
\newcommand{\step}[2]{\smallskip\noindent\emph{Step #1: #2}}

\def\XXint#1#2#3{{\setbox0=\hbox{$#1{#2#3}{\int}$}
     \vcenter{\hbox{$#2#3$}}\kern-.5\wd0}}

\author[De Filippis]{Cristiana De Filippis}  \address{Cristiana De Filippis\\Dipartimento SMFI, Universit\`a di Parma\\ Parco Area delle Scienze 53/A, 43124 Parma, Italy} \email{\url{cristiana.defilippis@unipr.it}}
\author[Kristensen]{Jan Kristensen}
\address{Jan Kristensen\\
Mathematical Institute, University of Oxford\\
Radcliffe Observatory Quarter (550)\\
Woodstock Road, Oxford, OX2 6GG}
\email{\url{kristens@maths.ox.ac.uk}}

\author[Mingione]{Giuseppe Mingione}
\address{Giuseppe Mingione\\
Dipartimento SMFI, Universit\`a di Parma\\
Parco Area delle Scienze 53/a, I-43124, Parma, Italy}
\email{\url{giuseppe.mingione@unipr.it}}

\begin{document}

\subjclass[2020]{35B65, 35J47, 35J50, 49N60\vspace{1mm}} %%ALERT CHECK (the draft had 35B65, 35J70, 35J75, 35J93)

\keywords{Singular sets, partial regularity, uniformly convex integrals, null Lagrangians\vspace{1mm}}

\title[Fat singular sets of minima of uniformly convex integrals]{Fat singular sets of minima of uniformly convex integrals}

\thanks{{\it Acknowledgements.}\ This work is supported by the European Research Council, through the ERC StG project NEW, nr.~101220121.
\vspace{1mm}}

\begin{abstract}
Singular sets of minima of smooth, uniformly convex, vectorial integrals with quadratic growth can have any Hausdorff dimension within $(n-3,n-2)$. Specifically, for every $s \in (0,1)$ we construct a minimizer in three variables whose singular set is a Cantor set with positive and finite $\cH^{s}$-measure, and whose gradient blows up at the singular set at any prescribed admissible rate. This is sharp in view of the classical partial regularity theory.
\end{abstract}
 
\maketitle

\setcounter{tocdepth}{1}
{\small \tableofcontents}

\section{Introduction}\label{intro}
Aim of this paper is to determine how large the singular set of minima of regular, uniformly convex variational integrals can be. Specifically, we consider autonomous functionals of the type
\eqn{funz}
$$
W^{1,2}(\Omega;\R^N)\ni w \mapsto \cF(w;\Omega):=\int_{\Omega}F(Dw)\dx\,,
$$
where $\Omega\subset \R^n$ is an open, bounded set, $n\geq 2$, $N\geq 1$, and the integrand $F\colon \R^{N\times n}\to \R$ is smooth and uniformly convex, with bounded second derivatives. This means that
\eqn{ell}
$$
F\in C^{\infty}(\R^{N\times n}) \qquad \mbox{and}\qquad \nu\snr{\xi}^2\leq \langle \partial_{zz}F(z)\xi,\xi\rangle \leq L\snr{\xi}^2
$$
hold whenever $z,\xi \in \R^{N\times n}$, where $0<\nu\leq L$ are fixed constants. As usual, a map $u\in W^{1,2}_{\loc}(\Omega;\R^N)$ is a (local) minimizer of the functional in \rif{funz} if $\cF(u;\mathcal{A})\leq \cF(w;\mathcal{A})$ holds whenever $\mathcal{A}\Subset\Omega$ is an open subset and $w\in u+W^{1,2}_0(\mathcal{A};\R^N)$.

Functionals as in \rif{funz}-\rif{ell} are the prototype of regular integrals in the vectorial Calculus of Variations, and the regularity of their minima is a classical topic. Minima are smooth in the scalar case $N=1$ and in the two-dimensional one $n=2$; see for instance \cite{Gia, Giu}. This is in general no longer true when $n\geq 3$ and $N\geq 2$. After the first counterexamples to regularity found by De Giorgi \cite{DG} and by Giusti \& Miranda \cite{GM}, concerning elliptic systems and functionals whose integrand also depends on $x$ or on $u$, singular minima of functionals of the type in \rif{funz}-\rif{ell} were first constructed, in high dimensions, by Ne\v{c}as \cite{Ne} and by Hao, Leonardi \& Ne\v{c}as \cite{HLN}. \v{S}ver\'ak \& Yan \cite{SY1, SY2} then showed that minima can be singular, and even non-Lipschitz, already when $n=3$; the method they introduced, based on null Lagrangians, is the starting point of this paper, too. Finally, Mooney \& Savin \cite{MS} reached the optimal dimensions $n=3$ and $N=2$.

In the vectorial case one is therefore led to consider partial regularity, that is, regularity of minima outside a negligible closed subset. For this, with $u$ being a minimizer, one defines the regular set $\Omega_u$ and the singular set $\Sigma_u$ of $u$ as
\eqn{singset}
$$
\Omega_u:=\left\{x\in \Omega \, \colon \, Du \ \mbox{is continuous in a neighbourhood of} \ x \right\}\,, \qquad \Sigma_u:=\Omega\setminus \Omega_u\,,
$$
respectively. Then $\Omega_u$ is obviously open, $u\in C^{\infty}(\Omega_u;\R^N)$ and $\snr{\Sigma_u}=0$. More is actually true, as the Hausdorff dimension of the singular set can be estimated by
\eqn{dimbound}
$$
\dim_{\cH}(\Sigma_u)\leq n-2-\delta\,,
$$
where $\delta\equiv \delta (n,N,\nu,L)>0$. The bound in \rif{dimbound} follows from the higher differentiability of minima, that is $Du \in W^{1,2}_{\loc}(\Omega;\R^{N\times n})$, which is in turn upgraded to $Du \in W^{1,2+\delta}_{\loc}(\Omega;\R^{N\times n})$ via Gehring's lemma; see \cite{GiaMo, Gia, Giu} and \cite{jms89,HLN,fmm04,KM1, Min,KM2, bds25, dkms26, ddp26} for more on singular sets estimates, also in the case of general functionals. In particular, the singular set of a minimizer always has Hausdorff dimension strictly smaller than $n-2$.

On the other hand, all the singular minima mentioned above are homogeneous maps, with an isolated singularity when considered in the lowest dimension where they are available. The trivial extension to $\R^n$ of the three-dimensional ones, obtained by adding $n-3$ dummy variables, has a singular set which is a plane of dimension $n-3$. For this reason, $n-3$ has been regarded as the natural candidate for the optimal bound on the dimension of the singular set, and establishing whether this is the case is an open problem; see for instance \cite[pp.~517--518]{Mo}. Here we show that this is not the case. The bound in \rif{dimbound} cannot be improved, in the sense that singular sets of minima can have any Hausdorff dimension ranging in $(n-3,n-2)$. Moreover, they can be Cantor type sets, and the gradient can blow up at them with a prescribed rate. The outcome is in the following:

\begin{theorem}\label{t.1}
Let $n\geq 3$ be an integer and let $s,\alpha$ be numbers such that
\eqn{range}
$$
0<s<1 \qquad \mbox{and}\qquad 0<\alpha<\frac{1-s}{2}\,.
$$
There exist a positive integer $N\equiv N(s,\alpha)$, an integrand $F\colon \R^{N\times n}\to \R$ satisfying \eqref{ell} with constants $0<\nu\leq L$ depending on $s,\alpha$, and such that $F(0)=0$ and $\partial_zF(0)=0$, a Cantor set $\cC\subset B_1\subset \R^3$ contained in a line, and a map $u\in W^{1,2}(\cB_2;\R^N)\cap C^{0,1-\alpha}(\overline{\cB_2};\R^N)$, such that the following holds:
\begin{itemize}[leftmargin=7mm]
\item The map $u$ is the unique minimizer of the functional $\cF(\cdot;\cB_2)$ in \eqref{funz} in its Dirichlet class $u+W^{1,2}_0(\cB_2;\R^N)$.
\item The singular set of $u$ is $\Sigma_u=(\cC\times \R^{n-3})\cap \cB_2$, and
\eqn{misura}
$$
0<\cH^{n-3+s}(\Sigma_u)<\infty\,.
$$
In particular, $\dim_{\cH}(\Sigma_u)=n-3+s$. Moreover, $u\in C^{\infty}(\cB_2\setminus \Sigma_u;\R^N)$ and $u$ is not differentiable at any point of $\Sigma_u$.
\item The gradient of $u$ blows up at $\Sigma_u$ with rate $\alpha$. Namely, there exist constants $c\geq 1$ and $d_0\in (0,1)$, both depending on $s,\alpha$, such that
\eqn{power}
$$
\frac{1}{c\, [\dist(x',\cC)]^{\alpha}}\leq \snr{Du(x)}\leq \frac{c}{[\dist(x',\cC)]^{\alpha}}
$$
holds whenever $x=(x',x'')\in \cB_2$ is such that $0<\dist(x',\cC)\leq d_0$.
\item For $1\leq q<\infty$ it holds that
\eqn{sobolev}
$$
u\in W^{2,q}(\cB_2;\R^N) \quad \Longleftrightarrow \quad q<\frac{3-s}{1+\alpha}\,.
$$
\end{itemize}
\end{theorem}
In Theorem \ref{t.1}, and in the rest of the paper, we denote by $B_r\subset \R^3$ and $\cB_r\subset \R^n$ the open balls with radius $r$ centred at the origin, and we write $x=(x',x'')\in \R^3\times \R^{n-3}$ for the points of $\R^n$. When $n=3$ this means that $x\equiv x'$, and $\cC\times \R^{n-3}$ must be read as $\cC$. As usual, a Cantor set is a nonempty, compact, perfect and totally disconnected set. For the rest of the notation we refer to Section \ref{notsec}. Combining Theorem \ref{t.1} and \rif{dimbound} yields
\begin{corollary}\label{c.1}
Let $n\geq 3$ be an integer. Then
\eqn{supremum}
$$
\sup \, \dim_{\cH}(\Sigma_u)=n-2\,,
$$
where the supremum is taken with respect to all the minima $u$ of functionals of the type in \eqref{funz}, defined on open subsets $\Omega\subset \R^n$, as $N\geq 1$ varies amongst all positive integers and $F$ amongst all the integrands satisfying \eqref{ell} for some constants $0<\nu\leq L$. The supremum in \eqref{supremum} is not attained.
\end{corollary}
\begin{proof}
By \rif{dimbound}, every minimizer $u$ satisfies $\dim_{\cH}(\Sigma_u)<n-2$. On the other hand, for every $s\in (0,1)$ we can apply Theorem \ref{t.1} with the choice $\alpha:=(1-s)/4$, which is admissible in \rif{range}, thereby obtaining a minimizer with $\dim_{\cH}(\Sigma_u)=n-3+s$. Letting $s\to 1$ yields \rif{supremum}.
\end{proof}
A few remarks are in order.
\begin{remark}[Sharpness of \rif{range}]\label{r.1} The range of parameters in \rif{range} is optimal for the validity of \rif{power}. Indeed, minima of functionals as in \rif{funz}-\rif{ell} belong to $W^{2,2}_{\loc}$ and, on the other hand, no $W^{2,2}$-map can satisfy \rif{power} unless $s+2\alpha<1$. This follows from the implication $\Longrightarrow$ in \rif{sobolev}, whose proof only uses \rif{power} and the size of $\cC$; see Proposition \ref{p.7} below. In particular, when $s$ approaches one, the rate of blow-up of the gradient at the singular set must become smaller and smaller.
\end{remark}
\begin{remark}[Higher differentiability]\label{r.2} The higher differentiability of the maps in Theorem \ref{t.1} is, in turn, the best possible one compatible with the size of their singular sets. Indeed, by \rif{power} the gradient of $u$ has no Lebesgue point on $\Sigma_u$, and therefore a standard measure theoretic fact implies that $u\in W^{2,q}$ can only happen when $n-3+s\leq n-q$, that is, when $q\leq 3-s$. On the other hand, given any number $q$ such that $2<q<3-s$, the choice $0<\alpha<(3-s-q)/q$ is admissible in \rif{range}, and by \rif{sobolev} it provides a minimizer $u\in W^{2,q}(\cB_2;\R^N)$ with $\dim_{\cH}(\Sigma_u)=n-3+s$.
\end{remark}
\begin{remark}[The size of $N$ and $L/\nu$]\label{r.3} In Theorem \ref{t.1} both the number of components $N$ and the ellipticity ratio $L/\nu$ blow up when $s\to 1$. In view of \rif{dimbound}, this must happen at least for one of them. We have made no attempt to minimise $N$, see \rif{laenne} below for its value; the problem of determining the optimal dimension of the singular set when $N$ is fixed, and small, remains open.
\end{remark}
\subsection{Singular sets and gradient blow-up}\label{blowsec} Theorem \ref{t.1} stems from the attempt to disprove the bound $\dim_{\cH}(\Sigma_u)\leq n-3$. In three dimensions this means replacing the isolated singularities of the known examples by a singular set with positive Hausdorff dimension, and the first issue is to find a mechanism forcing a minimizer to be singular at every point of a prescribed set. To describe the one we use, let us recall that, with $u$ being a minimizer of the functional in \rif{funz}, partial regularity theory characterizes the singular set as
\begin{eqnarray}
\notag \Sigma_u&=&\Big\{x\in \Omega \, \colon \, \liminf_{r\to 0}\mint_{\cB_r(x)}\snr{Du-(Du)_{\cB_r(x)}}^2\dy>0\Big\}\\
&&\qquad \cup \ \Big\{x\in \Omega \, \colon \, \limsup_{r\to 0}\, \snr{(Du)_{\cB_r(x)}}=\infty\Big\}\,,\label{sigmachar}
\end{eqnarray}
see for instance \cite[Section 4.2]{Min}. Singular points are therefore those where the gradient keeps on oscillating at every scale, and those where its averages blow up; the two things can of course happen at the same point. The second set in \rif{sigmachar}, accounting for the blow-up of the averages, is often invisible, and we stress that this happens even when no gradient bound is assumed. Indeed, the blow-up of the averages plays no role in the description of the singular set whenever the second derivatives of the integrand have a controlled power growth. This is the setting considered by Duzaar \& Mingione \cite{dm04}, whose assumptions prescribe a power type control both on the size and on the oscillations of the second derivatives of the integrand, and cover degenerate quasiconvex integrals with $p$-growth, $p\not=2$. There no gradient bound is assumed, and yet regular points are characterized by the vanishing of the lower limit of the excess functional in \cite[(2.4)]{dm04} alone; see \cite[Theorems 2 and 3]{dm04}. This does not mean that the averages of the gradient stay bounded at singular points, but rather that, if they blow up, then the excess does not vanish either. Of course, the second set in \rif{sigmachar} is empty when local gradient bounds are available, as for instance for the systems with radial structure considered in \cite{uhl77}. In general, however, minima are not Lipschitz continuous \cite{SY2}, and estimates for the singular set must be derived without relying on gradient bounds; this is the case of \rif{dimbound} and, for strongly quasiconvex integrals, of the recent \cite[Theorem 1.4]{dkms26}.

The viewpoint of this paper goes in the opposite direction: rather than hiding it, we make the blow-up of the gradient the very source of the singularities. In this way, instead of controlling the oscillations of the gradient, it is sufficient to prescribe its size. This idea comes from \cite{DF}. There, for $p>2$, a scalar minimizer of the autonomous, nonuniformly elliptic integral with integrand $z\mapsto (1+\snr{z}^p)^{1/p}$ is constructed, whose gradient is comparable to $\snr{y}^{-2/p}$, where $y$ is the coordinate normal to a hyperplane. The gradient thus blows up on a portion of a hyperplane, that is, on a set with positive $\cH^{n-1}$-measure. In the underlying planar problem the singularity is generated, via duality, by a light ray of a maximizer of a Born-Infeld \cite{bs82} type problem, and in order to recover a Sobolev minimizer one needs an integrable stress which is divergence free across the rays \cite[Sections 3-4]{DF}; note that $\snr{y}^{-2/p}$ is locally integrable precisely when $p>2$. Moreover, in the classical area maximization problem light rays can even fill a domain \cite[Remark 1.26(2)]{eck}. The message we draw from \cite{DF}, also in the light of \cite{eck}, is that the singular sets generated by the blow-up of the gradient tend to be as large as the minimality condition can tolerate.

We now come to the uniformly convex integrals in \rif{funz}-\rif{ell}, and to the parallel with \cite{DF}. In this case the restrictions imposed by minimality are encoded in the higher differentiability of minima. These have second derivatives in $L^{2+\delta}_{\loc}$ and therefore, as recalled in \rif{dimbound}, the Hausdorff dimension of the singular set is already strictly smaller than $n-2$. No further restriction is known. This is what made us hope that, by distributing the blow-up of $\snr{Du}$ over fractals, the conjectured bound $n-3$ could be exceeded. We were thus led to look for minima whose gradient satisfies a two-sided bound as in \rif{power}, where $\cC\subset \R^3$ is a Cantor set with positive Hausdorff dimension. Theorem \ref{t.1} shows that this is possible, and that the above principle holds for uniformly convex integrals, too: all the dimensions within interval $(n-3,n-2)$ are attained and, by Remark \ref{r.1}, all the rates of blow-up compatible with the $W^{2,2}$-regularity of minima are allowed. As for the singularities, the lower bound in \rif{power} is alone sufficient to make every point of $(\cC\times \R^{n-3})\cap \cB_2$ singular. Indeed, if $x_0$ is such a point, then $\dist(x',\cC)\leq r$ holds for every $x\in \cB_r(x_0)$, and \rif{power} gives
$$
\snr{(Du)_{\cB_r(x_0)}}^2+\mint_{\cB_r(x_0)}\snr{Du-(Du)_{\cB_r(x_0)}}^2\dx=\mint_{\cB_r(x_0)}\snr{Du}^2\dx\geq \frac{1}{c^2r^{2\alpha}}
$$
for every sufficiently small radius $r$, so that $x_0$ belongs to one of the two sets on the right-hand side of \rif{sigmachar}. Notice that no information on the averages $(Du)_{\cB_r(x_0)}$ is needed here. Estimating them from below would require ruling out cancellations; for instance, the homogeneous maps of Section \ref{conesec} are even, and the averages of their gradients vanish on every ball centred at the origin.

The idea of distributing singularities over Cantor type sets has several precedents in nonautonomous problems, where the coefficients can encode the geometry of the set. In the scalar double phase case with $1<p<n$, Fonseca, Mal\'y \& Mingione \cite[Theorem 1]{fmm04} obtained sets of non-Lebesgue points with Hausdorff dimension arbitrarily close to $n-p$, and Balci, Diening \& Surnachev \cite[Theorem 1]{bds25} attained $n-p$. At nearly linear growth, the construction in \cite[Section 7.2.1 of the arXiv version]{ddp26} gives dimension at least $n-1-\eps$, for every $\eps>0$. These examples concern non-Lebesgue points of the minimizer itself. As for elliptic systems, related constructions go back to Mal\'y \cite[Theorem 2 and Section 5]{ma88}, who produced an accumulating sequence of discontinuities and explicitly discussed the gap between $n-3$ and $n-2$, and to John, Mal\'y \& Star\'a \cite[Theorem 4]{jms89}, who realised any $F_{\sigma}$ subset of $\R^3$ as the set of essential discontinuities of a bounded solution to a linear system with measurable coefficients. A particularly close precedent is due to Scheven \& Schmidt \cite[Theorem 2.6 and Section 8]{SS}. They place rescaled copies of a cut-off \v{S}ver\'ak-Yan profile in disjoint balls, in such a way that the closure of the set of the centres has positive measure, and the minimizer fails to be locally Lipschitz throughout this closure. Their integrand is required to be uniformly convex only for large values of the gradient. Here the integrand is autonomous and must be uniformly convex everywhere: the same $F$ has to cope with all the gradients produced at all scales, including those arising when passing from one generation of singularities to the next one. This is the source of most of the difficulties we are going to describe.
\subsection{Techniques}\label{techsec} We now outline the proof of Theorem \ref{t.1}. Everything takes place in $\R^3$, the case $n>3$ following by adding dummy variables, see \rif{trivialext} below.

\emph{The scheme of \v{S}ver\'ak \& Yan.} A quadratic null Lagrangian is a quadratic form $Q$ defined on matrices, which is a linear combination of minors of order two. Its basic property is that
$$
\int \langle \partial Q(Dw),D\varphi\rangle\dx=0
$$
holds for every Sobolev map $w$ and every compactly supported test map $\varphi$. Following \cite{SY1, SY2}, assume that $\hat U$ is a map and that $G$ is an integrand satisfying \rif{ell}, such that
\eqn{sk.contact}
$$
\partial G(D\hat U)=\partial Q(D\hat U)\qquad \mbox{holds almost everywhere}\,.
$$
Then $\hat U$ solves the Euler-Lagrange system of $G$ and therefore, by convexity, it is a minimizer. Now, \rif{ell} and \rif{sk.contact} impose a strong constraint on the set $\cK$ of the gradients of $\hat U$. Indeed, as $\partial Q$ is linear and $\langle \partial Q(z),z\rangle =2Q(z)$, the monotonicity of $\partial G$ gives
$
2Q(z_1-z_2)=\langle \partial G(z_1)-\partial G(z_2),z_1-z_2\rangle\geq \nu \snr{z_1-z_2}^2
$ for all $z_1,z_2\in \cK$,
that is
\eqn{goal}
$$
Q(z_1-z_2)\geq \frac{\snr{z_1-z_2}^2}{c}\qquad \mbox{for all $z_1,z_2\in \cK$}\,.
$$
The core of the method is that this necessary condition is essentially sufficient. If \rif{goal} holds and $\cK$ is a closed, smooth, embedded submanifold, then there exists an integrand $G$ satisfying \rif{ell} and \rif{sk.contact}; this is Proposition \ref{p.6}. Summarizing, we have to find a quadratic null Lagrangian $Q$ and a map $\hat U$ with the properties described in Theorem \ref{t.1}, such that \rif{goal} holds. The difficulty is that \rif{goal} is a nonlocal condition. It involves pairs of points, and these can be close to different singularities, or can see the singular set at very different scales.

\emph{Step 1: One singularity.} With $\gamma\in (0,1/2)$ and with $\ell$ being an even integer, we consider the homogeneous map
$$
g(x):=\snr{x}^{1-\gamma}\left(\frac{x}{\snr{x}}\right)^{\otimes \ell}\,,
$$
taking values in the space of symmetric tensors of order $\ell$ on $\R^3$. Its gradient blows up at the origin like $\snr{x}^{-\gamma}$. This is a higher order version of the homogeneous maps, taking values in symmetric matrices, considered in \cite[Section 3]{SY2} in order to produce non-Lipschitz minima in three dimensions; the classical example of Ne\v{c}as, see \cite[(1.3)]{SY1}, is instead Lipschitz. The rotations of $\R^3$ act on symmetric tensors, and the generators $J_1,J_2,J_3$ of this action give the quadratic null Lagrangian
$$
Q_{\ell}(Z):=\langle J_1Z_2,Z_3\rangle +\langle J_2Z_3,Z_1\rangle +\langle J_3Z_1,Z_2\rangle\,,
$$
where $Z_1,Z_2,Z_3$ are the columns of $Z$. The values of $Q_{\ell}$ on pairs of gradients of $g$ can be computed explicitly, and they only depend on the angle between the points considered (Lemma \ref{l.5}). It follows that \rif{goal} holds for the gradients of $g$ provided $\ell$ is large enough, depending on $\gamma$ (Proposition \ref{p.1}); here $\ell\to \infty$ when $\gamma \to 1/2$, see Remark \ref{r.4}. It is convenient to express the result in the variable $p:=\snr{x}^{-1-\gamma}x$, that we call the gauge variable. Indeed $Dg(x)=H(p)$, where $H$ is positively homogeneous of degree one, Lipschitz continuous and such that
$$
Q_{\ell}(H(p)-H(\ti p))\geq \frac{\snr{p-\ti p}^2}{c}\,.
$$
In the next steps all the errors will be measured in the gauge variables: an error which is a Lipschitz function of $p$, with a small Lipschitz constant, does not affect \rif{goal}.

\emph{Step 2: From one singularity to $m$.} Let $m$ be a large integer and let $x_1,\ldots,x_m$ be equally spaced points on a segment. We want to replace the singularity of $g$ at the origin with $m$ singularities, located at the points $x_i$, in such a way that the procedure can be repeated around each $x_i$ at the smaller scale $\lambda:=m^{-1/s}$, and so on. The limiting singular set is then a self-similar Cantor set $\cC$, whose dimension is $s$ as $m\lambda^s=1$. The basic idea is to place the $m$ copies of $g$ in mutually orthogonal copies of the target space, that is, to consider
\eqn{sk.naive}
$$
\frac{1}{\sqrt{m}}\sum_{i=1}^mf_i\otimes g(x-x_i)\,,
$$
where $\{f_1,\ldots,f_m\}$ is the standard basis of $\R^m$. The gradient of the map in \rif{sk.naive} is the list $m^{-1/2}(H(p_1),\ldots,H(p_m))$, where $p_i$ is the gauge variable of the $i$-th copy, and therefore \rif{goal} follows from Step 1 applied componentwise, with a constant which is independent of $m$. Far from the origin all the copies look the same, and the map in \rif{sk.naive} is close to $f_0\otimes g(x)$, where $f_0:=m^{-1/2}\sum_if_i$ is a unit vector: the squares of the weights sum up to one. Close to $x_i$ it is instead a perturbation of $m^{-1/2}f_i\otimes g(x-x_i)$. By homogeneity, when read at the scale $\lambda$ around $x_i$, this last map is a copy of the original profile multiplied by $\lambda^{1-\gamma}/\sqrt{m}$. Therefore, at each new generation gradients get multiplied by
\eqn{sk.Lambda}
$$
\Lambda:=\frac{\lambda^{-\gamma}}{\sqrt{m}}=\lambda^{-\alpha}>1\,, \qquad \mbox{provided we choose}\qquad \gamma:=\frac s2+\alpha\,.
$$
After $j$ generations, that is, at distance $\approx \lambda^j$ from $\cC$, the gradient has size $\Lambda^j=(\lambda^j)^{-\alpha}$, and this accounts for \rif{power}. Similarly, there are $m^j$ corrections of the $j$-th generation, each one supported in a ball of radius $\approx \lambda^j$, and the squares of the $L^2$-norms of their second derivatives form a geometric progression with ratio
$$
m\lambda^3\left(\frac{\Lambda}{\lambda}\right)^2=\lambda^{1-s-2\alpha}\,,
$$
which is smaller than one exactly when \rif{range} holds. Notice that the profile $g$ is more singular than the final map, as $\gamma>\alpha$. The difference $s/2$ is the price to pay for distributing a singularity over $m=\lambda^{-s}$ orthogonal directions.

\emph{Step 3: Back to the initial direction.} In order to iterate, close to $x_i$ the new map must be an exact copy of the map we started from, up to an affine map. In other words, it must be a multiple of $f_0\otimes g(x-x_i)$, and not of $f_i\otimes g(x-x_i)$. We therefore rotate the target direction of the $i$-th copy from $f_i$ to $f_0$ as $x$ approaches $x_i$. The rotation generates an error in the gradient which, in the gauge variable, is proportional to its logarithmic speed. We make it small by rotating very slowly, over a range of scales of size $e^{1/\eps}$, with $\eps$ being small. Two more adjustments are needed to have exact copies. Far from the origin the $m$ copies are recentred by means of suitable diffeomorphisms, and close to $x_i$ the copies centred at the other points are frozen to their values at $x_i$. The corresponding errors are small uniformly with respect to $m$, and this is another point where $\gamma<1/2$ is used. The resulting map is denoted by $V$, and it is constructed in Section \ref{cellsec}.

\emph{Step 4: Markers.} As the target directions approach $f_0$, the difference of the leading terms at two points lying close to different centres $x_i\not= x_j$, and having the same gauge variable, can become arbitrarily small compared with the difference of the rotation errors. This prevents a uniform estimate of the form \rif{goal}. We fix this by adding to $V$, for each $i$, three more components, located in a separate slot of the target space and supported near $x_i$; we call them the marker of $x_i$. The marker is $\mu \eta(\snr{p_i})(x-x_i)$, where $\mu$ is a small number, and $\eta(r)$ is equal to $r$ until the rotation is completed and becomes constant soon after. As long as the rotation takes place the marker has the same homogeneity of $g$, and its contribution to \rif{goal}, computed via the null Lagrangian given by the sum of the principal minors of order two, dominates the rotation error; this requires $\eps\ll \mu$. Afterwards the marker becomes a linear map. Its gradient is then a constant multiple of the identity, which is inherited, suitably rescaled, by all the subsequent generations; in this way every point remembers the centres it has met. The outcome of Steps 2-4 is Proposition \ref{p.2}: the inequality in \rif{goal} holds for the gradients of $V$, also when shifted by these constant matrices, with constants that are independent of $m$.

\emph{Step 5: Iteration.} By construction, $V(x_i+\lambda y)=\cA_i(y)+\lambda\Lambda V(y)$ holds for $y$ in a large annulus, where $\cA_i$ is an affine map. We can therefore replace $V$, in a small ball around each $x_i$, with a rescaled copy of itself, and iterate. This leads to a limiting map $U$ such that
$$
U(x_i+\lambda y)=\cA_i(y)+\lambda\Lambda U(y)\,.
$$
As a consequence, if a point $x$ is reached after $k$ replacements, then $DU(x)$ is $\Lambda^k$ times the gradient of $V$ at a suitable point, shifted by a constant matrix coming from the markers. When two points of the same generation are compared, \rif{goal} follows from Step 4. When the generations are different we use that $m$ is still free. Taking $m$ large makes $\Lambda$ large, so that gradients belonging to non-consecutive generations have very different sizes, and \rif{goal} follows from its one-point version $Q(z)\geq \snr{z}^2/c$ via an elementary perturbation argument (Lemma \ref{l.1}). Consecutive generations are reduced to the previous cases using again the self-similarity of $V$. This is the content of Proposition \ref{p.5}. Finally, in order to have a set of gradients which is an embedded submanifold, we add to $U$ three quadratic components whose gradient determines the point $x$. This gives the map $\hat U$.

\emph{Step 6: The integrand.} In the examples of \cite{SY1, MS} the set of gradients is compact. In the non-Lipschitz example of \cite{SY2} it is already unbounded, but by homogeneity the gradient is completely determined by its values on the unit sphere. Here we no longer have such a homogeneity, and we have to keep the upper bound in \rif{ell} under control on the whole space. We start from the supremum of the paraboloids touching $Q$ from below along $\cK$. This function is uniformly convex, but in general it is not differentiable far from $\cK$. We then regularise it via infimal convolution with a quadratic kernel, which yields a bounded Hessian and preserves uniform convexity. As this operation moves the contact points in the direction of the gradient, we preliminarily move the data in the opposite direction. Smoothness near $\cK$ follows from the implicit function theorem, and this is where the manifold structure is needed; far from $\cK$ we mollify. Subtracting from the resulting integrand $G$ its affine part at the origin we obtain $F_3$, and finally
\eqn{trivialext}
$$
u(x',x''):=\hat U(x')\qquad \mbox{and}\qquad F(z',z''):=F_3(z')+\frac{\snr{z''}^2}{2}
$$
give Theorem \ref{t.1} in every dimension $n\geq 3$.
\subsection*{Organization of the paper} In Section \ref{notsec} we fix the notation and collect a few elementary facts on quadratic forms, null Lagrangians and symmetric tensors. In Section \ref{conesec} we introduce the homogeneous map $g$ and prove \rif{goal} for its gradients. In Section \ref{cellsec} we describe the basic replacement procedure, turning one singularity into $m$ singularities, and in Section \ref{compsec} we prove that \rif{goal} holds for the gradients of the resulting map, uniformly with respect to $m$. Section \ref{itsec} contains the iteration scheme and the analysis of the limiting map. In Section \ref{extsec} we prove the extension result leading to the integrand $F$. Finally, the proof of Theorem \ref{t.1} is completed in Section \ref{finalsec}.

\subsection*{Use of AI} The authors shared the ideas outlined in Section \ref{blowsec} with GPT-6.2 and asked it to explore how the construction of non-Lipschitz minimizers due to Šverák \& Yan \cite{SY1,SY2} could be adapted to spread the isolated singularity of their example over a fractal set of positive Hausdorff dimension. In the first construction obtained with GPT-6.2, the singular set consisted of a Cantor set together with isolated points. Astra 6.3 subsequently refined the construction, producing three-dimensional minimizers whose singular set consists entirely of a self-similar Cantor set of arbitrarily prescribed Hausdorff dimension in $(0,1)$.

\section{Preliminaries}\label{notsec}
\subsection{Notation}\label{notation}
In this paper, following a usual custom, we denote by $c$ a general constant such that $c\geq 1$. Different occurrences from line to line will be still denoted by $c$. Special occurrences will be denoted by $c_0, c_1, c_*, \ti c$ or likewise. Relevant dependencies on parameters will be as usual emphasised by putting them in parentheses; for instance, $c\equiv c(\gamma)$ means that $c$ depends on $\gamma$. We denote by
$$B_r(x_0):=\{x\in \R^3 \, \colon \, \snr{x-x_0}<r\} \qquad \mbox{and} \qquad \cB_r(x_0):=\{x\in \R^n \, \colon \, \snr{x-x_0}<r\}$$
the open balls with centre $x_0$ and radius $r>0$, in $\R^3$ and in $\R^n$, respectively. When the centre is the origin we simply write $B_r\equiv B_r(0)$ and $\cB_r\equiv \cB_r(0)$. Finally, when $n>3$, we denote by $B_r^{n-3}$ the open ball of $\R^{n-3}$ centred at the origin and with radius $r$. As already mentioned, points of $\R^n$ are written as $x=(x',x'')$ with $x'\in \R^3$ and $x''\in \R^{n-3}$. By $\{e_1,e_2,e_3\}$ we denote the standard basis of $\R^3$, by $x\cdot y$ and $x\times y$ the scalar and the vector product of $x,y \in \R^3$, respectively, and by $\Id$ the identity of $\R^3$. With $\mathcal{A}\subset \R^k$ being a measurable subset with positive and finite measure $0<\snr{\mathcal{A}}<\infty$, and with $w\colon \mathcal{A}\to \R^d$ being an integrable map, we denote by
$$
(w)_{\mathcal{A}}\equiv \mint_{\mathcal{A}}w(x)\dx:=\frac{1}{\snr{\mathcal{A}}}\int_{\mathcal{A}}w(x)\dx
$$
its integral average. All the vector spaces considered in this paper are real, finite dimensional and endowed with an inner product; we shall call them Euclidean spaces. If $\bV$ is such a space, then $\langle \cdot,\cdot\rangle$ and $\snr{\cdot}$ denote its inner product and the induced norm, respectively. For an integer $k\geq 1$, we denote by $\bV\otimes \R^k$ the space of linear maps from $\R^k$ to $\bV$. Any $Z\in \bV\otimes \R^k$ is identified with the $k$-tuple of its columns $(Z_1,\ldots,Z_k)\in \bV^k$, where $Z_j:=Ze_j$ and $\{e_j\}$ is the standard basis of $\R^k$; the space $\bV\otimes \R^k$ is itself an Euclidean space when equipped with the inner product $\langle Z,Y\rangle:=\sum_{j}\langle Z_j,Y_j\rangle$. When $\bV=\R^N$ this is nothing but the space $\R^{N\times k}$ of $N\times k$ matrices with its usual Frobenius norm. With $a\in \bV$ and $\omega \in \R^k$, the symbol $a\otimes \omega \in \bV\otimes \R^k$ denotes the linear map $\xi \mapsto (\omega\cdot \xi)a$, whose columns are $\omega_ja$; note that $\snr{a\otimes \omega}=\snr{a}\snr{\omega}$. If $w\colon \mathcal{A}\to \bV$ is a differentiable map defined on an open subset $\mathcal{A}\subset \R^k$, then $Dw(x)\in \bV\otimes \R^k$ is its differential at $x\in \mathcal{A}$, whose columns are the partial derivatives $\partial_jw(x)$. We shall also deal with lists of vectors. Namely, for an integer $m\geq 1$, the space $\bV^m$ is endowed with the product inner product, and, with $a=(a_1,\ldots,a_m)\in \R^m$ and $b\in \bV$, we set
\eqn{listnot}
$$
a\otimes b:=(a_1b,\ldots,a_mb)\in \bV^m\,, \qquad \mbox{so that} \qquad \snr{a\otimes b}=\snr{a}\snr{b}\,.
$$
No ambiguity will arise from the simultaneous use of the two meanings of the symbol $\otimes$, as the nature of the factors will always be clear from the context. Function spaces are denoted in the usual way; for instance $W^{1,2}(\mathcal{A};\bV)$ is the Sobolev space of $\bV$-valued maps defined on $\mathcal{A}$.

Finally, we recall the definition of Hausdorff measures. With $t\geq 0$ and $\mathcal{A}\subset \R^k$, we set
$$
\cH^{t}(\mathcal{A}):=\lim_{\delta \to 0}\cH^{t}_{\delta}(\mathcal{A})\,, \qquad \cH^{t}_{\delta}(\mathcal{A}):=\inf \, \Big\{ \sum_{j}\, [\diam (\mathcal{A}_j)]^{t} \, \colon \, \mathcal{A}\subset \bigcup_{j}\mathcal{A}_j\,, \ \diam (\mathcal{A}_j)\leq \delta\Big\}\,,
$$
where the infimum is taken with respect to all countable coverings $\{\mathcal{A}_j\}$ of $\mathcal{A}$. Here we do not need the usual normalization constant. The Hausdorff dimension of $\mathcal{A}$ is then defined as $\dim_{\cH}(\mathcal{A}):=\inf\, \{t\geq 0 \, \colon \, \cH^{t}(\mathcal{A})=0\}$.
\subsection{Quadratic forms}\label{quadsec} Let $\bV$ be an Euclidean space and let $\cQ\colon \bV\to \R$ be a quadratic form. We keep on denoting by $\cQ$ the associated symmetric bilinear form, that is
$$
\cQ(X,Y):=\frac{\cQ(X+Y)-\cQ(X)-\cQ(Y)}{2}\,, \qquad X,Y\in \bV\,,
$$
so that $\cQ(X,X)=\cQ(X)$, and we set $\nr{\cQ}:=\max\, \{\snr{\cQ(X)}\, \colon \, \snr{X}=1\}$. As $\cQ(\cdot,\cdot)$ is symmetric, we have
\eqn{bil}
$$
\snr{\cQ(X,Y)}\leq \nr{\cQ}\snr{X}\snr{Y}\qquad \mbox{for all} \ X,Y\in \bV\,.
$$
Moreover, we shall repeatedly use the identities
\eqn{polar}
$$
\begin{cases}
\ \cQ(X\pm Y)=\cQ(X)\pm 2\cQ(X,Y)+\cQ(Y)\\[3pt]
\ \cQ(X)-\cQ(Y)-\langle \partial \cQ(Y),X-Y\rangle =\cQ(X-Y)\,,
\end{cases}
$$
where $\partial \cQ(Y)\in \bV$ denotes the gradient of $\cQ$ at $Y$, so that $\langle \partial \cQ(Y),X\rangle =2\cQ(Y,X)$. In particular, \rif{bil} and \rif{polar}$_1$ give
\eqn{pert}
$$
\snr{\cQ(X+Y)-\cQ(X)}\leq \nr{\cQ}\left(2\snr{X}\snr{Y}+\snr{Y}^2\right)\qquad \mbox{for all} \ X,Y\in \bV\,.
$$
All the inequalities of the type in \rif{goal} proved in this paper are obtained in the same way: the difference of the two matrices is split into a main term, on which the quadratic form is positive for structural reasons, and a remainder which is small with respect to the main term. The following elementary lemma takes care of the remainder.
\begin{lemma}\label{l.1}
Let $\cQ\colon \bV\to \R$ be a quadratic form and let $\mathfrak{n}>0$ be a number such that $\nr{\cQ}\leq \mathfrak{n}$. Let $Z_0,Z_1\in \bV$ and let $\fd\geq 0$ and $a,b\geq 1$ be numbers such that
\eqn{ratioass}
$$
\cQ(Z_0)\geq \frac{\fd^2}{a}\,, \qquad \snr{Z_0}\leq b\fd \qquad \mbox{and} \qquad \snr{Z_1}\leq \frac{\fd}{6ab\mathfrak{n}}\,.
$$
Then
\eqn{ratio}
$$
\cQ(Z_0+Z_1)\geq \frac{\fd^2}{2a}\geq \frac{\snr{Z_0+Z_1}^2}{8ab^2}\qquad \mbox{and}\qquad \snr{Z_0+Z_1}\leq 2b\fd\,.
$$
In particular, if $X,Y\in \bV$ are such that $\cQ(X)\geq \snr{X}^2/a$ and $\snr{Y}\leq \snr{X}/(6a\mathfrak{n})$, then
\eqn{ratio2}
$$
\cQ(X-Y)\geq \frac{\snr{X-Y}^2}{8a}\,.
$$
\end{lemma}
\begin{proof}
We can assume that $\fd>0$, otherwise $Z_0=Z_1=0$ and there is nothing to prove. Then \rif{ratioass} gives $\fd^2/a\leq \cQ(Z_0)\leq \mathfrak{n}b^2\fd^2$, that is $ab^2\mathfrak{n}\geq 1$. It follows that $\snr{Z_1}\leq b\fd/6$, which implies \rif{ratio}$_2$, and that $\mathfrak{n}\snr{Z_1}^2\leq \fd^2/(36a)$. Using \rif{pert} and \rif{ratioass} we then find
$$
\cQ(Z_0+Z_1)\geq \frac{\fd^2}{a}-2\mathfrak{n}\snr{Z_0}\snr{Z_1}-\mathfrak{n}\snr{Z_1}^2\geq \frac{\fd^2}{a}-\frac{\fd^2}{3a}-\frac{\fd^2}{36a}\geq \frac{\fd^2}{2a}\,,
$$
and \rif{ratio}$_1$ follows using \rif{ratio}$_2$ once again. Finally, \rif{ratio2} is \rif{ratio}$_1$ with the choice $Z_0=X$, $Z_1=-Y$, $\fd=\snr{X}$ and $b=1$.
\end{proof}
\subsection{Quadratic null Lagrangians}\label{nullsec} We shall use null Lagrangians in the following form.
\begin{definition}\label{d.1}
Let $\bV$ be an Euclidean space and let $k\geq 2$ be an integer. A quadratic form $\cQ\colon \bV\otimes \R^k\to \R$ is called a quadratic null Lagrangian if it is of the type
\eqn{nullform}
$$
\cQ(Z)=\sum_{1\leq i<j\leq k}\langle \cJ_{ij}Z_i,Z_j\rangle\,, \qquad Z\equiv (Z_1,\ldots,Z_k)\in \bV\otimes \R^k\,,
$$
where $\cJ_{ij}\colon \bV\to \bV$ are skew-symmetric linear maps, that is, $\langle \cJ_{ij}a,b\rangle =-\langle a,\cJ_{ij}b\rangle$ holds for all $a,b \in \bV$.
\end{definition}
When coordinates with respect to an orthonormal basis of $\bV$ are used, so that $Z$ becomes a matrix $(Z_{ai})$, each term in \rif{nullform} reads as
$$
\langle \cJ Z_i,Z_j\rangle=\sum_{a<b}\cJ_{ba}\left(Z_{ai}Z_{bj}-Z_{bi}Z_{aj}\right)\,,
$$
where $(\cJ_{ba})$ is the skew-symmetric matrix representing $\cJ$. Therefore quadratic null Lagrangians are exactly the linear combinations of $2\times 2$ minors of the matrix $Z$. Obviously, the direct sum of two quadratic null Lagrangians, defined on $\bV_1\otimes \R^k$ and on $\bV_2\otimes \R^k$, respectively, is a quadratic null Lagrangian on $(\bV_1\times \bV_2)\otimes \R^k$. The basic property we are going to use is the following classical one.
\begin{lemma}\label{l.2}
Let $\cQ\colon \bV\otimes \R^k\to \R$ be a quadratic null Lagrangian and let $\mathcal{A}\subset \R^k$ be an open subset. Then
\eqn{nullvar}
$$
\int_{\mathcal{A}}\langle \partial \cQ(Dw),D\varphi\rangle\dx=0
$$
holds whenever $w\in W^{1,2}_{\loc}(\mathcal{A};\bV)$ and $\varphi \in W^{1,2}(\mathcal{A};\bV)$ has compact support in $\mathcal{A}$.
\end{lemma}
\begin{proof}
The integrand in \rif{nullvar} equals $2\cQ(Dw,D\varphi)$, see Section \ref{quadsec}, and this last quantity is bilinear in $(Dw,D\varphi)$. Therefore, by a standard approximation argument via mollification, we can assume that $w\in C^{\infty}(\mathcal{A};\bV)$ and $\varphi\in C^{\infty}_c(\mathcal{A};\bV)$. Moreover, it is sufficient to consider the case in which $\cQ(Z)=\langle \cJ Z_i,Z_j\rangle$, where $i\not=j$ and $\cJ$ is skew-symmetric. In this situation we have
$$
2\cQ(Dw,D\varphi)=\langle \cJ \partial_iw,\partial_j\varphi\rangle+\langle \cJ\partial_i\varphi,\partial_jw\rangle
=\langle \cJ \partial_iw,\partial_j\varphi\rangle-\langle \cJ\partial_jw,\partial_i\varphi\rangle\,,
$$
so that, integrating by parts, we conclude with
$$
2\int_{\mathcal{A}}\cQ(Dw,D\varphi)\dx=-\int_{\mathcal{A}}\langle \cJ \partial_j\partial_iw,\varphi\rangle\dx+\int_{\mathcal{A}}\langle \cJ\partial_i\partial_jw,\varphi\rangle\dx=0\,,
$$
and the proof is complete.
\end{proof}
\subsection{Symmetric tensors}\label{tensec} Let $\ell\geq 2$ be an integer. We denote by $(\R^3)^{\otimes \ell}$ the space of tensors of order $\ell$ on $\R^3$, that is, the space of arrays $T=(T_{i_1\ldots i_{\ell}})$ with $i_1,\ldots,i_{\ell}\in \{1,2,3\}$, equipped with the inner product
$$
\langle T,S\rangle:=\sum_{i_1,\ldots,i_{\ell}}T_{i_1\ldots i_{\ell}}S_{i_1\ldots i_{\ell}}\,.
$$
With $a_1,\ldots,a_{\ell}\in \R^3$, the tensor $a_1\otimes \cdots \otimes a_{\ell}$ is defined by $(a_1\otimes \cdots \otimes a_{\ell})_{i_1\ldots i_{\ell}}:=(a_1)_{i_1}\cdots (a_{\ell})_{i_{\ell}}$, and we write $x^{\otimes \ell}:=x\otimes \cdots \otimes x$ when $x\in \R^3$. It follows that
\eqn{prodten}
$$
\langle a_1\otimes \cdots \otimes a_{\ell},b_1\otimes \cdots \otimes b_{\ell}\rangle =\prod_{k=1}^{\ell}\, (a_k\cdot b_k) \qquad \mbox{and}\qquad \langle x^{\otimes \ell},y^{\otimes \ell}\rangle =(x\cdot y)^{\ell}\,.
$$
We denote by $\Sl\subset (\R^3)^{\otimes \ell}$ the subspace of symmetric tensors, that is, of those tensors whose entries are invariant under permutations of the indices. Symmetric tensors are in one-to-one correspondence with homogeneous polynomials of degree $\ell$ in three variables, and therefore
\eqn{dimsl}
$$
\dim \Sl=\binom{\ell+2}{2}\,.
$$
Next, given a linear map $A\colon \R^3\to \R^3$, we consider the linear map $A^{(\ell)}\colon (\R^3)^{\otimes \ell}\to (\R^3)^{\otimes \ell}$ acting on one factor at a time, that is, the one uniquely defined by
$$
A^{(\ell)}(a_1\otimes \cdots \otimes a_{\ell}):=\sum_{k=1}^{\ell}a_1\otimes \cdots \otimes a_{k-1}\otimes Aa_k\otimes a_{k+1}\otimes \cdots \otimes a_{\ell}\,.
$$
The map $A^{(\ell)}$ commutes with permutations of the indices and therefore $A^{(\ell)}(\Sl)\subset \Sl$. Moreover, by \rif{prodten}$_1$, if $A$ is skew-symmetric, then each of the $\ell$ summands defining $A^{(\ell)}$ is skew-symmetric with respect to the inner product of $(\R^3)^{\otimes \ell}$, and its operator norm equals the one of $A$. We apply this to the maps $z\mapsto e_i\times z$, which are skew-symmetric and have operator norm equal to one, and we define
\eqn{defJ}
$$
J_i\colon \Sl\to \Sl\,, \qquad J_i:=\left(z\mapsto e_i\times z\right)^{(\ell)}\,, \qquad i\in \{1,2,3\}\,.
$$
By the above discussion, and since $(e_i\times x)\cdot y=(x\times y)_i$, we conclude with
\eqn{propJ}
$$
\begin{cases}
\ \langle J_iT,S\rangle =-\langle T,J_iS\rangle \quad \mbox{and} \quad \snr{J_iT}\leq \ell \snr{T} \quad \mbox{for all $T,S\in \Sl$}\\[3pt]
\ \langle J_ix^{\otimes \ell},y^{\otimes \ell}\rangle=\ell\, (x\cdot y)^{\ell-1}(x\times y)_i\quad \mbox{for all $x,y\in \R^3$}\,.
\end{cases}
$$
\subsection{A lower bound for Hausdorff measures} We shall use the following standard fact, whose short proof we include for completeness.
\begin{lemma}\label{l.3}
Let $t>0$, let $\fm$ be a finite Borel measure on $\R^k$ and let $\mathcal{A}\subset \R^k$ be a Borel set. Assume that there exists a constant $c_{\fm}\geq 1$ such that $\fm(\cB)\leq c_{\fm}\rr^{t}$ holds for every open ball $\cB\subset \R^k$ with radius $\rr>0$. Then $\cH^{t}(\mathcal{A})\geq \fm(\mathcal{A})/(2^tc_{\fm})$.
\end{lemma}
\begin{proof}
Let $\{\mathcal{A}_j\}$ be a countable covering of $\mathcal{A}$; we can assume that the sets $\mathcal{A}_j$ are nonempty and we pick $x_j\in \mathcal{A}_j$. If $\diam(\mathcal{A}_j)>0$, then $\mathcal{A}_j$ is contained in the open ball with centre $x_j$ and radius $2\diam(\mathcal{A}_j)$, whose measure does not exceed $2^tc_{\fm}[\diam(\mathcal{A}_j)]^t$. If $\diam(\mathcal{A}_j)=0$, then $\mathcal{A}_j=\{x_j\}$ is contained in open balls with arbitrarily small radii, and so $\fm(\mathcal{A}_j)=0$. In any case
$
\fm(\mathcal{A})\leq 2^tc_{\fm}\sum_{j}\, [\diam (\mathcal{A}_j)]^{t}
$
and the assertion follows taking the infimum with respect to all the coverings.
\end{proof}

\section{A family of homogeneous maps}\label{conesec}
In this section we introduce the model singularity, that is, a family of homogeneous maps $g$ taking values in symmetric tensors, together with a quadratic null Lagrangian $Q_{\ell}$ which is adapted to them. The main result is Proposition \ref{p.1}, asserting that \rif{goal} holds on the set of the gradients of $g$. We fix numbers
\eqn{gamma}
$$
0<\gamma<\frac 12 \qquad \mbox{and} \qquad \beta:=1-\gamma\in \left(\frac 12,1\right)\,,
$$
and we determine $\ell\equiv \ell(\gamma)$ as the smallest even integer such that
\eqn{ellchoice}
$$
\ell\geq 8 \qquad \mbox{and} \qquad (1-2\gamma)\ell\geq 1\,.
$$
Note that $\ell(\gamma)\to \infty$ when $\gamma\to 1/2$. Recalling the notation introduced in Section \ref{tensec}, we consider the map $g\colon \R^3\to \Sl$ defined by
\eqn{defg}
$$
g(x):=\snr{x}^{\beta-\ell}x^{\otimes \ell}=\snr{x}^{\beta}\left(\frac{x}{\snr{x}}\right)^{\otimes \ell} \quad \mbox{for $x\not=0$} \qquad \mbox{and}\qquad g(0):=0\,.
$$
Then $g\in C^{\infty}(\R^3\setminus \{0\};\Sl)$ is positively homogeneous of degree $\beta$, it is even, as $\ell$ is such, and $\snr{g(x)}=\snr{x}^{\beta}$ by \rif{prodten}. As a consequence, $D^jg$ is positively homogeneous of degree $\beta-j$ for every integer $j\geq 1$, and therefore
\eqn{growthg}
$$
\snr{Dg(x)}\leq c\snr{x}^{-\gamma} \qquad \mbox{and}\qquad \snr{D^2g(x)}\leq c\snr{x}^{-\gamma-1}
$$
hold for every $x\in \R^3\setminus \{0\}$, where $c\equiv c(\gamma)$. In order to compute the size of $Dg$, we differentiate \rif{defg}; this gives
$$
\partial_jg(x)=(\beta-\ell)\snr{x}^{\beta-\ell-2}x_jx^{\otimes \ell}+\snr{x}^{\beta-\ell}\sum_{k=1}^{\ell}x^{\otimes (k-1)}\otimes e_j\otimes x^{\otimes (\ell-k)}
$$
for $j\in \{1,2,3\}$ and $x\not =0$. Therefore, if $\omega\in \R^3$ is a unit vector and $\tau \in \R^3$ is orthogonal to $\omega$, we have
$$
Dg(\omega)\omega=\beta\, \omega^{\otimes \ell} \qquad \mbox{and} \qquad Dg(\omega)\tau=\sum_{k=1}^{\ell}\omega^{\otimes (k-1)}\otimes \tau\otimes \omega^{\otimes (\ell-k)}\,.
$$
By \rif{prodten}$_1$, the $\ell$ tensors appearing in the last sum are mutually orthogonal, they are orthogonal to $\omega^{\otimes \ell}$, and they all have norm equal to $\snr{\tau}$; moreover, the tensors $Dg(\omega)\tau_1$ and $Dg(\omega)\tau_2$ are orthogonal if so are $\tau_1$ and $\tau_2$. Computing the norm of $Dg(\omega)$ with respect to an orthonormal basis of the type $\{\omega,\tau_1,\tau_2\}$ we conclude with
\eqn{normg}
$$
\snr{Dg(\omega)}^2=\beta^2+2\ell \qquad \mbox{for every $\omega \in \R^3$ with $\snr{\omega}=1$}\,.
$$
It is convenient to read the gradient of $g$ in the new variable $p:=\snr{x}^{-1-\gamma}x$, with respect to which it becomes positively homogeneous of degree one. Accordingly, we define $H\colon \R^3\to \Sl\otimes \R^3$ as
\eqn{defH}
$$
H(p):=\snr{p}\, Dg\left(\frac{p}{\snr{p}}\right) \quad \mbox{for $p\not=0$} \qquad \mbox{and}\qquad H(0):=0\,.
$$
\begin{lemma}\label{l.4}
The map $H$ in \eqref{defH} has the following properties:
\begin{itemize}[leftmargin=7mm]
\item $Dg(x)=H(\snr{x}^{-1-\gamma}x)$ for every $x\in \R^3\setminus \{0\}$.
\item $H(tp)=tH(p)$ and $\snr{H(p)}=(\beta^2+2\ell)^{1/2}\snr{p}$, for every $p\in \R^3$ and $t\geq 0$.
\item $H\in C^{\infty}(\R^3\setminus \{0\};\Sl\otimes \R^3)$ and there exists a constant $c_H\equiv c_H(\gamma)\geq 1$ such that
\eqn{lipH}
$$
\snr{H(p)-H(\ti p)}\leq c_H\snr{p-\ti p} \qquad \mbox{and}\qquad \snr{DH(p)}\leq c_H
$$
hold whenever $p,\ti p\in \R^3$, with $p\not=0$ in the second inequality.
\end{itemize}
\end{lemma}
\begin{proof}
The first two assertions follow from the fact that $Dg$ is positively homogeneous of degree $-\gamma$, and from \rif{normg}. As for the third one, $H$ is smooth outside the origin and its differential $DH$ is positively homogeneous of degree zero, and therefore it is bounded by a constant $c_H$ depending only on $\gamma$; we can assume that $c_H\geq (\beta^2+2\ell)^{1/2}$. Then \rif{lipH}$_1$ follows from the mean value theorem when the segment joining $p$ and $\ti p$ does not contain the origin. In the remaining case it is $\snr{p-\ti p}=\snr{p}+\snr{\ti p}$, and \rif{lipH}$_1$ follows using that $\snr{H(p)}\leq c_H\snr{p}$.
\end{proof}
We now introduce the quadratic form $Q_{\ell}\colon \Sl\otimes \R^3\to \R$ defined by
\eqn{defQl}
$$
Q_{\ell}(Z):=\langle J_1Z_2,Z_3\rangle +\langle J_2Z_3,Z_1\rangle +\langle J_3Z_1,Z_2\rangle\,, \qquad Z\equiv (Z_1,Z_2,Z_3)\,,
$$
where the maps $J_i$ have been defined in \rif{defJ}. By \rif{propJ}$_1$ it is $\langle J_2Z_3,Z_1\rangle=-\langle J_2Z_1,Z_3\rangle$, so that $Q_{\ell}$ is a quadratic null Lagrangian in the sense of Definition \ref{d.1}. Again \rif{propJ}$_1$ gives
\eqn{normQl}
$$
\snr{Q_{\ell}(Z)}\leq \ell \left(\snr{Z_2}\snr{Z_3}+\snr{Z_3}\snr{Z_1}+\snr{Z_1}\snr{Z_2}\right)\leq \ell \snr{Z}^2 \quad \Longrightarrow \quad \nr{Q_{\ell}}\leq \ell\,.
$$
The remarkable feature of $Q_{\ell}$ is that its values on pairs of gradients of $g$ can be computed explicitly, and they only depend on the angle between the points considered.
\begin{lemma}\label{l.5}
Let $x,y\in \R^3$ be such that $\snr{x}=\snr{y}=1$. Then
\eqn{kernel1}
$$
Q_{\ell}(Dg(x),Dg(y))=\kappa(x\cdot y)\,,
$$
where, for $t\in [-1,1]$, we have set
\eqn{kernel2}
$$
\kappa(t):=\ell\left\{(2\beta+1)t^{\ell-1}+\frac{1-t^2}{2}\left[(\ell-\beta)^2t^{\ell-1}-(\ell-1)(\ell-2)t^{\ell-3}\right]\right\}\,.
$$
\end{lemma}
\begin{proof} The proof is in three steps.

\step{1}{Reduction to a scalar function.} We denote by $\epsilon_{ijk}$ the Levi-Civita symbol, so that
$$
(x\times y)_i=\sum_{j,k=1}^3\epsilon_{ijk}x_jy_k \qquad \mbox{and}\qquad \sum_{i=1}^3\epsilon_{ijk}(x\times y)_i=x_jy_k-x_ky_j
$$
hold for all $x,y\in \R^3$. Using that the maps $J_i$ are skew-symmetric, it is easy to see that the symmetric bilinear form associated to $Q_{\ell}$ in \rif{defQl} is
\eqn{ker0}
$$
Q_{\ell}(X,Y)=\frac 12\sum_{i,j,k=1}^3\epsilon_{ijk}\langle J_iX_j,Y_k\rangle\,, \qquad X,Y\in \Sl\otimes \R^3\,.
$$
Indeed, the right-hand side of \rif{ker0} is symmetric with respect to $X$ and $Y$, and it reduces to $Q_{\ell}(X)$ when $X=Y$; for instance, the two terms with $i=1$ add up to $\langle J_1X_2,X_3\rangle-\langle J_1X_3,X_2\rangle=2\langle J_1X_2,X_3\rangle$. Next, we consider the function
$$
\phi(x,y):=\snr{x}^{\beta-\ell}\snr{y}^{\beta-\ell}(x\cdot y)^{\ell-1}\,, \qquad x,y\in \R^3\setminus \{0\}\,.
$$
By \rif{defg} and \rif{propJ}$_2$ we have
\eqn{ker1}
$$
\langle J_ig(x),g(y)\rangle =\ell \, \phi(x,y)(x\times y)_i \qquad \mbox{for} \ i\in \{1,2,3\}\,.
$$
As the maps $J_i$ are linear, differentiating \rif{ker1} with respect to $x_j$ and $y_k$ gives $\langle J_i\partial_jg(x),\partial_kg(y)\rangle=\ell\, \partial_{x_j}\partial_{y_k}[\phi(x,y)(x\times y)_i]$. Using this in \rif{ker0}, with $X=Dg(x)$ and $Y=Dg(y)$, we conclude with
\eqn{ker2}
$$
\frac{2}{\ell}\, Q_{\ell}(Dg(x),Dg(y))=\sum_{j,k=1}^3\partial_{x_j}\partial_{y_k}\left[(x_jy_k-x_ky_j)\phi(x,y)\right]\,.
$$

\step{2}{Euler's identity.} The function $\phi$ is positively homogeneous of degree $\beta-1=-\gamma$ with respect to each of its two variables, and therefore
$$
\sum_{j=1}^3x_j\partial_{x_j}\phi=-\gamma \phi \qquad \mbox{and}\qquad \sum_{k=1}^3y_k\partial_{y_k}\phi=-\gamma \phi\,.
$$
Using these identities, and recalling that $3-\gamma=\beta+2$, we find
$$
\sum_{j,k=1}^3\partial_{x_j}\partial_{y_k}\left[x_jy_k\phi\right]=\sum_{j=1}^3\partial_{x_j}\left[x_j(3-\gamma)\phi\right]=(\beta+2)^2\phi
$$
and
\begin{eqnarray*}
\sum_{j,k=1}^3\partial_{x_j}\partial_{y_k}\left[x_ky_j\phi\right]&=&\sum_{j=1}^3\partial_{x_j}\left[x_j\phi\right]+\sum_{j,k=1}^3\partial_{x_j}\left[x_ky_j\partial_{y_k}\phi\right]\\
&=&(3-\gamma)\phi+\sum_{j=1}^3y_j\partial_{y_j}\phi+\sum_{j,k=1}^3y_jx_k\partial_{x_j}\partial_{y_k}\phi\\
&=&(2\beta+1)\phi+\sum_{j,k=1}^3y_jx_k\partial_{x_j}\partial_{y_k}\phi\,.
\end{eqnarray*}
Merging the content of the last two displays with \rif{ker2} yields
\eqn{ker3}
$$
\frac{2}{\ell}\, Q_{\ell}(Dg(x),Dg(y))=(\beta^2+2\beta+3)\phi(x,y)-\sum_{j,k=1}^3y_jx_k\partial_{x_j}\partial_{y_k}\phi(x,y)\,.
$$
\step{3}{The mixed derivative.} The last sum in \rif{ker3} is the mixed derivative at $\sigma=\tau=0$ of the function $(\sigma,\tau)\mapsto \phi(x+\sigma y,y+\tau x)$. From now on we take $\snr{x}=\snr{y}=1$ and set $t:=x\cdot y$. Then
$$
\snr{x+\sigma y}^2=1+2t\sigma+\sigma^2\,, \quad \snr{y+\tau x}^2=1+2t\tau+\tau^2\,, \quad (x+\sigma y)\cdot (y+\tau x)=t+\sigma+\tau+t\sigma\tau\,,
$$
and therefore
$$
\phi(x+\sigma y,y+\tau x)=\vartheta(\sigma)\vartheta(\tau)\rho(\sigma,\tau)\,,
$$
where $\vartheta(\sigma):=(1+2t\sigma+\sigma^2)^{(\beta-\ell)/2}$ and $\rho(\sigma,\tau):=(t+\sigma+\tau+t\sigma\tau)^{\ell-1}$. As
$$
\begin{cases}
\ \vartheta(0)=1\,, \quad \vartheta'(0)=(\beta-\ell)t\,, \quad \rho(0,0)=t^{\ell-1}\,, \quad \partial_{\sigma}\rho(0,0)=\partial_{\tau}\rho(0,0)=(\ell-1)t^{\ell-2}\\[3pt]
\ \partial_{\sigma}\partial_{\tau}\rho(0,0)=(\ell-1)(\ell-2)t^{\ell-3}+(\ell-1)t^{\ell-1}\,,
\end{cases}
$$
we find
$$
\sum_{j,k=1}^3y_jx_k\partial_{x_j}\partial_{y_k}\phi(x,y)=(\ell-\beta)^2t^{\ell+1}-(\ell-1)(2\ell-2\beta-1)t^{\ell-1}+(\ell-1)(\ell-2)t^{\ell-3}\,.
$$
We plug this last identity in \rif{ker3}, where now $\phi(x,y)=t^{\ell-1}$. An elementary computation gives
$$
\beta^2+2\beta+3+(\ell-1)(2\ell-2\beta-1)=2(2\beta+1)+(\ell-\beta)^2+(\ell-1)(\ell-2)\,,
$$
and therefore
\begin{eqnarray*}
\frac{2}{\ell}\, Q_{\ell}(Dg(x),Dg(y))&=&2(2\beta+1)t^{\ell-1}+(\ell-\beta)^2\left(t^{\ell-1}-t^{\ell+1}\right)\\
&&-\, (\ell-1)(\ell-2)\left(t^{\ell-3}-t^{\ell-1}\right)\\
&=&2(2\beta+1)t^{\ell-1}+(1-t^2)\left[(\ell-\beta)^2t^{\ell-1}-(\ell-1)(\ell-2)t^{\ell-3}\right]\,,
\end{eqnarray*}
that is \rif{kernel1}.
\end{proof}
The fact that the right-hand side of \rif{kernel1} only depends on $x\cdot y$ is not surprising. The map $g$ is equivariant with respect to the natural action of the rotations of $\R^3$ on $\Sl$, and it is not difficult to see that $Q_{\ell}$ is invariant under the corresponding action on $\Sl\otimes \R^3$; the use of null Lagrangians respecting the symmetries of the map considered goes back to \cite{SY1, SY2}. The point of Lemma \ref{l.5} is the explicit expression of $\kappa$, which leads to the main result of this section.
\begin{proposition}\label{p.1}
There exists a constant $c_0\equiv c_0(\gamma)\geq 1$ such that
\eqn{cone1}
$$
Q_{\ell}(H(p)-H(\ti p))\geq \frac{\snr{p-\ti p}^2}{c_0} \qquad \mbox{holds for all $p,\ti p\in \R^3$}\,.
$$
In particular, by Lemma \ref{l.4}, it follows that
\eqn{cone2}
$$
Q_{\ell}(Dg(x)-Dg(\ti x))\geq \frac{\snr{Dg(x)-Dg(\ti x)}^2}{c_0c_H^2} \qquad \mbox{holds for all $x,\ti x\in \R^3\setminus \{0\}$}\,.
$$
\end{proposition}
\begin{proof} The proof is in three steps and makes use of the function $\kappa$ in \rif{kernel2}.

\step{1}{Basic properties of $\kappa$.} The function $\kappa$ is an odd polynomial, as $\ell$ is even, and $\kappa(1)=\ell(2\beta+1)$. We set
$$
\Delta:=(\ell-\beta)^2-(\ell-1)(\ell-2)\,,
$$
so that $\Delta>0$ as $\beta<1$. With $t\in [0,1]$ and $z:=1-t^2$, writing $t^{\ell-3}=t^{\ell-1}+zt^{\ell-3}$ in \rif{kernel2} we obtain
\eqn{kappa1}
$$
\frac{\kappa(t)}{\ell}=t^{\ell-1}\left(2\beta+1+\frac{\Delta z}{2}\right)-\frac{(\ell-1)(\ell-2)}{2}\, t^{\ell-3}z^2\,.
$$
Differentiating \rif{kappa1} at $t=1$, where $z=0$ and ${\rm d}z/{\rm d}t=-2$, we find
\eqn{kappa2}
$$
\frac{\kappa'(1)}{\ell}=(\ell-1)(2\beta+1)-\Delta=(4\beta-2)\left(\ell-\frac 12\right)-\beta^2\geq 1+2\gamma-\beta^2>0\,.
$$
Here we have used that $(4\beta-2)(\ell-1/2)=(1-2\gamma)(2\ell-1)\geq 2-(1-2\gamma)$, which follows from \rif{ellchoice}$_2$.

\step{2}{$\kappa(t)<\kappa(1)$ for every $t\in [-1,1)$.} Let us first consider the case $0<t<1$, so that $z\in (0,1)$. Bernoulli's inequality gives $(1-z)^{-(\ell-1)/2}\geq 1+(\ell-1)z/2$, that is $t^{\ell-1}[1+(\ell-1)z/2]\leq 1$. Using this, \rif{kappa1} and the inequality $\Delta<(\ell-1)(2\beta+1)$ coming from \rif{kappa2}, we have
$$
\frac{\kappa(t)}{\ell}\leq t^{\ell-1}\left(2\beta+1+\frac{\Delta z}{2}\right)<(2\beta+1)\, t^{\ell-1}\left[1+\frac{(\ell-1)z}{2}\right]\leq 2\beta+1=\frac{\kappa(1)}{\ell}\,.
$$
The case $t=0$ is trivial, as $\kappa(0)=0$. Finally, when $-1\leq t<0$ we use that $\kappa$ is odd, and apply \rif{kappa1} to $\snr{t}\in (0,1]$. With $z=1-t^2\in [0,1)$ we then have
\begin{eqnarray*}
\frac{\kappa(t)}{\ell}=-\frac{\kappa(\snr{t})}{\ell}&\leq &\frac{(\ell-1)(\ell-2)}{2}\, (1-z)^{(\ell-3)/2}z^2\\
&\leq &\frac{(\ell-1)(\ell-2)}{2}\, z^2e^{-(\ell-3)z/2}\\
&\leq &\frac{8(\ell-1)(\ell-2)}{e^2(\ell-3)^2}\leq \frac{336}{25e^2}<2<2\beta+1=\frac{\kappa(1)}{\ell}\,.
\end{eqnarray*}
Here we have used, in turn, that $1-z\leq e^{-z}$, that the maximum of $z\mapsto z^2e^{-bz}$ on $[0,\infty)$ is $4/(eb)^2$ when $b>0$, that $\ell\mapsto (\ell-1)(\ell-2)/(\ell-3)^2$ is decreasing on $[8,\infty)$ together with \rif{ellchoice}$_1$, and finally that $\beta>1/2$.

\step{3}{Conclusion.} By Steps 1 and 2 the function $t\mapsto [\kappa(1)-\kappa(t)]/(1-t)$, extended to $t=1$ with the value $\kappa'(1)$, is continuous and positive on $[-1,1]$. Therefore there exists a constant $c\equiv c(\gamma)\geq 1$ such that
\eqn{kappa3}
$$
\kappa(1)-\kappa(t)\geq \frac{1-t}{c}\qquad \mbox{holds for every $t\in [-1,1]$}\,.
$$
Let now $p,\ti p\in \R^3$ and write $p=r\omega$ and $\ti p=\ti r\ti \omega$, where $r,\ti r\geq 0$ and $\snr{\omega}=\snr{\ti \omega}=1$. Then $H(p)=rDg(\omega)$ and $H(\ti p)=\ti rDg(\ti \omega)$ by \rif{defH}, so that \rif{polar}$_1$ and Lemma \ref{l.5} yield
\begin{eqnarray*}
Q_{\ell}(H(p)-H(\ti p))&=&r^2\kappa(1)-2r\ti r\kappa(\omega\cdot \ti \omega)+\ti r^2\kappa(1)\\
&=& \kappa(1)(r-\ti r)^2+2r\ti r\left[\kappa(1)-\kappa(\omega\cdot \ti \omega)\right]\\
&\stackgeq{kappa3}&\frac{(r-\ti r)^2+2r\ti r(1-\omega\cdot \ti \omega)}{c}=\frac{\snr{p-\ti p}^2}{c}\,,
\end{eqnarray*}
where we have also used that $\kappa(1)\geq 1$. This is \rif{cone1} with $c_0:=c$, and the proof is complete.
\end{proof}
\begin{remark}\label{r.4}
The role of \rif{ellchoice}$_2$ is to guarantee that $\kappa'(1)>0$, see \rif{kappa2}, and a condition of this type cannot be avoided. Indeed, if an even integer $\ell$ is such that $(4\beta-2)(\ell-1/2)<\beta^2$, then \rif{kappa2} gives $\kappa'(1)<0$, and the first two lines of the last display in the proof of Proposition \ref{p.1} show that \rif{cone1} fails for suitable $p,\ti p$ with $\snr{p}=\snr{\ti p}$. As $4\beta-2\to 0$ when $\gamma \to 1/2$, this explains the need for tensors of arbitrarily large order. Also notice that the condition $\gamma<1/2$ in \rif{gamma} is equivalent to $g\in W^{2,2}_{\loc}(\R^3;\Sl)$.
\end{remark}

\section{Replacing one singularity with many}\label{cellsec}
In this section, the numbers $\gamma,\beta$ and the integer $\ell\equiv \ell(\gamma)$ are fixed as in \rif{gamma}-\rif{ellchoice}. With $m\geq 2$ being an integer, we construct a map $V$, which is smooth outside $m$ points $x_1,\ldots,x_m$ lying on a segment, and which is the building block of the whole construction. Far from the origin, the map $V$ is a multiple of $g$, distributed over $m$ mutually orthogonal copies of the target space $\Sl$. Close to each point $x_i$, it is the sum of an affine map and of a small copy of the map it coincides with far from the origin, this time centred at $x_i$. In between, the gradient of $V$ stays close, in a quantified way, to the gradients considered in Section \ref{conesec}. The construction depends on $m$ and on a set of parameters
\eqn{params}
$$
\mu,\eps\in (0,1)\,, \qquad R\geq R_0\,, \qquad K\geq 8\,, \qquad T\geq 4\,,
$$
which will be eventually chosen, in Section \ref{compsec}, as functions of $\gamma$ only. Their roles are the following: $R$ is the scale at which the $m$ copies of $g$ are recentred, $K$ fixes the size of $V$, the numbers $T$ and $\eps$ determine where and how slowly the target directions rotate, and $\mu$ is the size of the markers. The number $R_0\geq 8$ is an absolute constant that we determine in \rif{R0} below. In this section the parameters in \rif{params} and the integer $m$ are arbitrary. We shall constantly use a fixed cut-off function
\eqn{chi}
$$
\chi\in C^{\infty}([0,\infty))\,, \quad \chi \ \mbox{is nonincreasing}\,, \quad \chi\equiv 1 \ \mbox{on} \ [0,1]\,, \quad \chi\equiv 0 \ \mbox{on} \ [2,\infty)\,.
$$
As $\chi$ is fixed once and for all, the dependence of the constants on $\chi$ will not be mentioned. Accordingly, a constant will be called absolute if it only depends on $\chi$.
\subsection{Target space and quadratic forms} We let
$$
\bY:=(\Sl)^m\times (\R^3)^m\,, \qquad \bX:=\bY\otimes \R^3=(\Sl\otimes \R^3)^m\times (\R^{3\times 3})^m\,.
$$
The map $V$ will take values in $\bY$ and therefore its gradient will take values in $\bX$. Elements of $\bX$ are denoted by $(Z,M)$, where $Z\equiv (Z^1,\ldots,Z^m)$ with $Z^i\in \Sl\otimes \R^3$, and $M\equiv (M^1,\ldots,M^m)$ with $M^i\in \R^{3\times 3}$. On $\R^{3\times 3}$ we consider the quadratic form
\eqn{defE2}
$$
\cE_2(M):=\frac 12\left[(\tr M)^2-\tr (M^2)\right]=\sum_{1\leq i<j\leq 3}\left(M_{ii}M_{jj}-M_{ij}M_{ji}\right)\,,
$$
that is, the sum of the principal minors of order two of $M$. Therefore $\cE_2$ is a quadratic null Lagrangian. Moreover, as $\snr{\tr M}^2\leq 3\snr{M}^2$ and $\snr{\tr (M^2)}\leq \snr{M}^2$, we have
\eqn{propE2}
$$
\nr{\cE_2}\leq 2 \qquad \mbox{and} \qquad \cE_2(t\,\Id)=3t^2=\snr{t\,\Id}^2 \quad \mbox{for every $t\in \R$}\,.
$$
Recalling \rif{defQl}, we then define the quadratic forms
\eqn{defQ}
$$
Q_1(Z):=\sum_{i=1}^mQ_{\ell}(Z^i)\,, \qquad Q_2(M):=\sum_{i=1}^m\cE_2(M^i)\,, \qquad Q(Z,M):=Q_1(Z)+Q_2(M)\,.
$$
By the discussion in Section \ref{nullsec}, $Q$ is a quadratic null Lagrangian on $\bX=\bY\otimes \R^3$, and \rif{normQl} and \rif{propE2} give
\eqn{normQ}
$$
\nr{Q_1}\leq \ell\,, \qquad \nr{Q_2}\leq 2\,, \qquad \nr{Q}\leq \ell\,.
$$
The essential point here is that the bounds in \rif{normQ} are independent of $m$. With $\xi\equiv (\xi_1,\ldots,\xi_m)\in \R^m$ we denote
\eqn{defI}
$$
\cI(\xi):=(\xi_1\Id,\ldots,\xi_m\Id)\in (\R^{3\times 3})^m\,, \qquad \mbox{so that}\qquad Q_2(\cI(\xi))=3\snr{\xi}^2=\snr{\cI(\xi)}^2
$$
by \rif{propE2}. Finally, with $P\equiv (p_1,\ldots,p_m)\in (\R^3)^m$, we set
$$
\bH(P):=(H(p_1),\ldots,H(p_m))\in (\Sl\otimes \R^3)^m\,.
$$
Lemma \ref{l.4} and Proposition \ref{p.1}, applied componentwise, then imply that
\eqn{propHH}
$$
\begin{cases}
\displaystyle
\ Q_1(\bH(P)-\bH(\ti P))\geq \frac{\snr{P-\ti P}^2}{c_0}\\[10pt]
\ \snr{\bH(P)-\bH(\ti P)}\leq c_H\snr{P-\ti P} \quad \mbox{and} \quad \snr{\bH(P)}=(\beta^2+2\ell)^{1/2}\snr{P}\\[5pt]
\ \bH(a\otimes p)=a\otimes H(p) \quad \mbox{if all the entries of $a\in \R^m$ are nonnegative}
\end{cases}
$$
hold whenever $P,\ti P\in (\R^3)^m$ and $p\in \R^3$; here we are using the notation in \rif{listnot}.
\subsection{Centres and cut-off functions}\label{cutsec} We denote by $\{f_1,\ldots,f_m\}$ the standard basis of $\R^m$ and we set
\eqn{centres}
$$
f_0:=\frac{1}{\sqrt{m}}\sum_{i=1}^mf_i \qquad \mbox{and}\qquad x_i:=\frac{i}{2m}\, e_3 \quad \mbox{for} \ i\in \{1,\ldots,m\}\,.
$$
Thus $f_0$ is a unit vector, the points $x_i$ belong to $\overline{B_{1/2}}$ and $\snr{x_i-x_j}=\snr{i-j}/(2m)$. With $\chi$ as in \rif{chi}, and with $T,\eps$ as in \rif{params}, we set
\eqn{defTe}
$$
\Te:=Te^{1/\eps}
$$
and, for $r>0$, we define
\eqn{clocks}
$$
\begin{cases}
\ \zeta(r):=1-\chi(2r)\\[4pt]
\ \theta(r):=1-\chi\left(1+\eps \log (r/T)\right) \quad \mbox{if $r>T$} \qquad \mbox{and}\qquad \theta(r):=0 \quad \mbox{if $r\leq T$}\\[4pt]
\displaystyle \ w_i(r):=\frac{(1-\theta(r))f_i+\theta(r)f_0}{\snr{(1-\theta(r))f_i+\theta(r)f_0}}\,, \qquad i\in \{1,\ldots,m\}\\[10pt]
\displaystyle \ \eta(r):=\zeta(r)\int_0^r\chi(t/\Te)\dt\,.
\end{cases}
$$
The argument $r$ of these functions will always be the size of a gauge variable, see \rif{gauge} below, which is large close to a centre. The function $\zeta$ is a switch, which is turned on when $r$ goes from $1/2$ to $1$. The unit vector $w_i(r)$ rotates from $f_i$ to $f_0$ when $r$ goes from $T$ to $\Te$, and $\eps$ controls its speed. Finally, $\eta(r)$ is equal to $r$ between $1$ and $\Te$, and it becomes constant after $2\Te$.
\begin{lemma}\label{l.6}
The functions in \eqref{clocks} are smooth on $(0,\infty)$ and have the following properties:
\begin{itemize}[leftmargin=7mm]
\item $0\leq \zeta\leq 1$, $\zeta\equiv 0$ on $(0,1/2]$ and $\zeta\equiv 1$ on $[1,\infty)$.
\item $w_i\equiv f_i$ on $(0,T]$ and $w_i\equiv f_0$ on $[\Te,\infty)$. Moreover, $\snr{w_i(r)}=1$, all the entries of $w_i(r)$ are nonnegative, and
\eqn{wslow}
$$
r\snr{w_i'(r)}+r^2\snr{w_i''(r)}\leq c\eps
$$
holds for every $r>0$, where $c$ is an absolute constant.
\item $\eta\equiv 0$ on $(0,1/2]$, $\eta(r)=r$ for $r\in [1,\Te]$ and $\eta\equiv \etai$ on $[2\Te,\infty)$, where $\Te\leq \etai\leq 2\Te$. Moreover
\eqn{etabounds}
$$
\begin{cases}
\ 0\leq r\eta'(r)\leq \eta(r) \quad \mbox{and} \quad \eta(r)\geq 1\quad \mbox{for every} \ r\geq 1\\[3pt]
\ 0\leq \eta(r)\leq r \quad \mbox{and} \quad \snr{\eta'(r)}+r\snr{\eta''(r)}\leq c\quad \mbox{for every} \ r>0\,,
\end{cases}
$$
where $c$ is again an absolute constant.
\end{itemize}
\end{lemma}
\begin{proof}
The assertion on $\zeta$ is obvious. The function $\theta$ is smooth since $\chi\equiv 1$ on $[0,1]$, so that all the derivatives of $\chi$ vanish at $1$; moreover $0\leq \theta \leq 1$, $\theta\equiv 0$ on $(0,T]$ and $\theta\equiv 1$ on $[\Te,\infty)$, as $1+\eps\log (r/T)\geq 2$ when $r\geq \Te$. As $\eps<1$, a direct computation gives $r\snr{\theta'(r)}+r^2\snr{\theta''(r)}\leq c\eps$. Next, the vector $(1-\theta)f_i+\theta f_0=f_i+\theta(f_0-f_i)$ has nonnegative entries and
$$
\snr{(1-\theta)f_i+\theta f_0}^2=(1-\theta)^2+\theta^2+\frac{2\theta(1-\theta)}{\sqrt{m}}\geq \frac 12\,.
$$
Being $\snr{f_0-f_i}\leq \sqrt{2}$, it follows that $w_i$ is a smooth function of $\theta\in [0,1]$, whose first and second derivatives are bounded by absolute constants. This and the chain rule give \rif{wslow}, and the rest of the assertion on $w_i$ follows from the properties of $\theta$. Finally, we come to $\eta$. As $\Te\geq 4$, we have $\chi(t/\Te)=1$ for $t\leq 4$. Therefore $\eta(r)=\zeta(r)r$ when $r\leq 1$, while, when $r\geq 1$, it is $\eta(r)=\int_0^r\chi(t/\Te)\dt$. From these expressions all the assertions concerning the values of $\eta$ follow, with $\etai:=\Te\int_0^2\chi(t)\dt$. Moreover, for $r\geq 1$ we have $\eta'(r)=\chi(r/\Te)\in [0,1]$ and, as $\chi$ is nonincreasing, $r\chi(r/\Te)\leq \int_0^r\chi(t/\Te)\dt$; in particular, $\eta$ is nondecreasing on $[1,\infty)$ and $\eta(1)=1$. This proves \rif{etabounds}$_1$. Finally, when $r\geq 1$, the function $\eta''(r)=\chi'(r/\Te)/\Te$ vanishes unless $\Te\leq r\leq 2\Te$, so that $r\snr{\eta''(r)}\leq 2\nr{\chi'}_{L^{\infty}}$. This, and the explicit expression of $\eta$ on $(0,1]$, give \rif{etabounds}$_2$.
\end{proof}
\subsection{Warped translations and the gauge variables} With $R$ as in \rif{params}, we set
\eqn{R0}
$$
\Phi_i(x):=x-\chi(\snr{x}/R)x_i\,, \quad x\in \R^3\,, \qquad \mbox{and}\qquad R_0:=\max\{8,\nr{\chi'}_{L^{\infty}}\}\,.
$$
As $\snr{x_i}\leq 1/2$ and $R\geq R_0$, the map $x\mapsto \chi(\snr{x}/R)x_i$ is smooth, it is constant in $B_R$ and outside $B_{2R}$, and its Lipschitz constant does not exceed $1/2$. We therefore have
\eqn{propPhi}
$$
\begin{cases}
\ \Phi_i(x)=x-x_i \ \ \mbox{if $\snr{x}\leq R$}\,,\qquad \Phi_i(x)=x \ \ \mbox{if $\snr{x}\geq 2R$}\\[4pt]
\displaystyle \ \snr{x}-\frac 12\leq \snr{\Phi_i(x)}\leq \snr{x}+\frac 12\\[8pt]
\displaystyle \ \snr{D\Phi_i(x)-\Id}\leq \frac{R_0}{2R}\leq \frac 12 \quad \mbox{and} \quad \snr{D^2\Phi_i(x)}\leq \frac{c}{R^2}
\end{cases}
$$
for every $x\in \R^3$, where $c$ is an absolute constant, and where in \rif{propPhi}$_3$ the bound $1/2$ refers to the operator norm. By \rif{propPhi}$_3$ and the contraction principle, applied to the maps $x\mapsto y+x-\Phi_i(x)$ with $y\in \R^3$, the map $\Phi_i$ is a smooth diffeomorphism of $\R^3$ onto itself, and the operator norm of $(D\Phi_i)^{-1}$ does not exceed $2$. Moreover $\Phi_i(x_i)=0$. Next, with $K$ as in \rif{params}, we define
\eqn{gauge}
$$
\Psi(y):=\frac{y}{K\sqrt{m}\snr{y}^{1+\gamma}}\,, \quad y\in \R^3\setminus \{0\}\,,\qquad \qquad p_i:=\Psi\circ \Phi_i\,, \qquad \rr_i:=\snr{p_i}
$$
and
\eqn{gauge2}
$$
G_i(x):=\frac{g(\Phi_i(x))}{K\sqrt{m}}\,,\qquad P(x):=(p_1(x),\ldots,p_m(x))\,, \qquad \rr(x):=\max_{1\leq i\leq m}\rr_i(x)\,.
$$
The maps $p_i$ and the functions $\rr_i$ are defined on $\R^3\setminus \{x_i\}$, the maps $G_i$ on the whole $\R^3$, while $P$ and $\rr$ are defined on $\R^3\setminus \{x_1,\ldots,x_m\}$. We shall refer to $p_i$ as to the $i$-th gauge variable. Note that
\eqn{rhoi}
$$
\rr_i(x)=\frac{1}{K\sqrt{m}\snr{\Phi_i(x)}^{\gamma}} \qquad \mbox{for every $x\in \R^3\setminus \{x_i\}$}\,.
$$
\begin{lemma}\label{l.7}
The following properties hold for every $i\in \{1,\ldots,m\}$:
\begin{itemize}[leftmargin=7mm]
\item The map $p_i$ is a smooth diffeomorphism from $\R^3\setminus \{x_i\}$ onto $\R^3\setminus \{0\}$. Its inverse $\pi_i$ satisfies
\eqn{invgauge}
$$
\snr{D\pi_i(p)}\leq \frac{c\snr{\Phi_i(\pi_i(p))}}{\snr{p}}\qquad \mbox{for every $p\in \R^3\setminus \{0\}$}\,,
$$
with $c\equiv c(\gamma)$.
\item For every $x\in \R^3\setminus \{x_i\}$ it holds that
\eqn{gradG}
$$
DG_i(x)=H(p_i(x))D\Phi_i(x)\,.
$$
In particular, $DG_i(x)=H(p_i(x))$ if either $\snr{x}<R$ or $\snr{x}>2R$.
\item If $t\geq 1/2$, then
\eqn{balls}
$$
\{x\in \R^3\setminus \{x_i\}\, \colon \, \rr_i(x)\geq t\}=\overline{B_{r(t)}(x_i)}\setminus \{x_i\}\,, \qquad \mbox{where} \quad r(t):=(tK\sqrt{m})^{-1/\gamma}\leq \frac{1}{16m}\,,
$$
and, on such a set, $p_i(x)=\Psi(x-x_i)$ and $\rr_i(x)=\snr{x-x_i}^{-\gamma}/(K\sqrt{m})$.
\item The closed balls $\overline{B_{r(1/2)}(x_i)}$, $i\in \{1,\ldots,m\}$, are pairwise disjoint and contained in $B_1$.
\item If $x\in \R^3$ is such that either $x\in \overline{B_{r(1/2)}(x_i)}$, or $\snr{x-x_i}=\min_j\snr{x-x_j}$, then
\eqn{separation}
$$
\snr{x-x_j}\geq \frac{\snr{i-j}}{4m}\ \ \mbox{for every $j\not= i$}\qquad \mbox{and}\qquad \frac 1m\sum_{j\not=i}\frac{1}{\snr{x-x_j}^{2\gamma}}\leq \frac{8}{1-2\gamma}\,.
$$
\end{itemize}
\end{lemma}
\begin{proof}
The map $\Psi$ is a smooth diffeomorphism of $\R^3\setminus \{0\}$ onto itself, with $\snr{\Psi(y)}=\snr{y}^{-\gamma}/(K\sqrt{m})$. A direct computation gives
$$
D\Psi(y)=\frac{\snr{\Psi(y)}}{\snr{y}}\left[\Id-(1+\gamma)\frac{y}{\snr{y}}\otimes \frac{y}{\snr{y}}\right]\,,
$$
whose eigenvalues are $\snr{\Psi(y)}/\snr{y}$, with multiplicity two, and $-\gamma \snr{\Psi(y)}/\snr{y}$. Therefore the operator norm of $(D\Psi(y))^{-1}$ equals $\snr{y}/(\gamma \snr{\Psi(y)})$. As $\Phi_i$ is a diffeomorphism of $\R^3$ with $\Phi_i(x_i)=0$, the first assertion follows, with \rif{invgauge} being a consequence of the chain rule and of the bound on $(D\Phi_i)^{-1}$. As for \rif{gradG}, the homogeneity of $Dg$ and \rif{defH} give $Dg(y)/(K\sqrt{m})=H(\Psi(y))$ for every $y\not=0$, and then it is sufficient to use the chain rule in \rif{gauge2}; the last part of the assertion follows from \rif{propPhi}$_1$. In order to prove \rif{balls}, note that $K\geq 8$, $\gamma<1/2$ and $m\geq 2$ imply
$$
r(t)\leq r(1/2)=\left(\frac{2}{K}\right)^{1/\gamma}m^{-1/(2\gamma)}\leq \frac{1}{16m}\qquad \mbox{for every $t\geq 1/2$}\,,
$$
and therefore $\overline{B_{r(t)}(x_i)}\subset B_R$. By \rif{propPhi}$_1$ the bijection $\Phi_i$ maps $\overline{B_{r(t)}(x_i)}$ onto $\overline{B_{r(t)}}$, and the assertion follows from \rif{rhoi}. Recalling \rif{centres}, the bound $r(1/2)\leq 1/(16m)$ also implies that the balls $\overline{B_{r(1/2)}(x_i)}$ are pairwise disjoint and contained in $B_1$. Finally, we prove \rif{separation}. Let $j\not=i$. If $x\in \overline{B_{r(1/2)}(x_i)}$, then
$$
\snr{x-x_j}\geq \snr{x_i-x_j}-r(1/2)\geq \frac{\snr{i-j}}{2m}-\frac{1}{16m}\geq \frac{\snr{i-j}}{4m}\,.
$$
If $\snr{x-x_i}\leq \snr{x-x_j}$, the triangle inequality gives $\snr{x_i-x_j}\leq 2\snr{x-x_j}$, which is again \rif{separation}$_1$. As for \rif{separation}$_2$, using \rif{separation}$_1$ and $2\gamma<1$ we have
$$
\frac 1m\sum_{j\not=i}\frac{1}{\snr{x-x_j}^{2\gamma}}\leq 2(4m)^{2\gamma}m^{-1}\sum_{k=1}^m\frac{1}{k^{2\gamma}}\leq 8m^{2\gamma-1}\int_0^m\frac{\dt}{t^{2\gamma}}=\frac{8}{1-2\gamma}\,,
$$
and the proof is complete.
\end{proof}
The bound in \rif{separation}$_2$ is the reason why all the estimates of this paper are independent of $m$. The left-hand side is essentially a Riemann sum of the function $t\mapsto \snr{t}^{-2\gamma}$, which is integrable on the real line around the origin precisely because $\gamma<1/2$.
\subsection{The map $V$}\label{Vsec} We are ready to define the map $V\colon \R^3\setminus \{x_1,\ldots,x_m\}\to \bY$. For $i\in \{1,\ldots,m\}$ we set
\eqn{background}
$$
\Gamma_i(x):=\sum_{j\not= i}f_j\otimes G_j(x)\in (\Sl)^m\,,
$$
and, using the functions and the parameters in \rif{params}-\rif{clocks}, we define $V\equiv (V_1,V_2)$ as
\eqn{defV}
$$
\begin{cases}
\displaystyle
\ V_1(x):=\sum_{i=1}^m\Big\{w_i(\rr_i(x))\otimes G_i(x)-\zeta(\rr_i(x))\left[\Gamma_i(x)-\Gamma_i(x_i)\right]\Big\}\\[14pt]
\displaystyle
\ V_2(x):=\mu \sum_{i=1}^m\eta (\rr_i(x))f_i\otimes (x-x_i)\,.
\end{cases}
$$
Thus, $V_1$ takes values in $(\Sl)^m$ and $V_2$ in $(\R^3)^m$; here we are again using the notation in \rif{listnot}. As the functions $\rr_i$ and the maps $G_i$ are smooth outside the points $x_1,\ldots,x_m$, we have that $V\in C^{\infty}(\R^3\setminus \{x_1,\ldots,x_m\};\bY)$. To understand the meaning of \rif{defV}, recall that $w_i\equiv f_i$, $\zeta\equiv 0$ and $\eta\equiv 0$ on $(0,1/2]$ by Lemma \ref{l.6}, while the sets $\{\rr_i\geq 1/2\}=\overline{B_{r(1/2)}(x_i)}\setminus \{x_i\}$ are pairwise disjoint by Lemma \ref{l.7}. Therefore:
\begin{itemize}[leftmargin=7mm]
\item If $\rr(x)\leq 1/2$, that is, if $x$ lies outside all the balls $B_{r(1/2)}(x_i)$, then
\eqn{Vout}
$$
V_1(x)=\sum_{j=1}^mf_j\otimes G_j(x)\,, \qquad V_2(x)=0\,.
$$
\item If $r:=\rr_i(x)\geq 1/2$ for some $i\in \{1,\ldots,m\}$, that is, if $0<\snr{x-x_i}\leq r(1/2)$, then all the terms with index different from $i$ in \rif{defV} are as in \rif{Vout}, and
\eqn{Vin}
$$
\begin{cases}
\displaystyle
\ V_1(x)=w_i(r)\otimes G_i(x)+\Gamma_i(x)-\zeta(r)\left[\Gamma_i(x)-\Gamma_i(x_i)\right]\\[6pt]
\ V_2(x)=\mu \eta (r)f_i\otimes (x-x_i)\,.
\end{cases}
$$
\end{itemize}
Let now $x$ approach $x_i$, so that $r=\rr_i(x)$ increases to infinity. By \rif{Vin} and Lemma \ref{l.6}, the following things happen, in the order (see also Figure \ref{fig.zones}):
\begin{itemize}[leftmargin=7mm]
\item When $r$ goes from $1/2$ to $1$, the components $G_j$ with $j\not=i$, which are smooth around $x_i$, are replaced by their values at $x_i$. At the same time the last group of components is switched on, and from then on it is equal to $\mu \rr_i(x)f_i\otimes (x-x_i)$ as long as $r\leq \Te$. We shall call $V_2$ the marker of the centre $x_i$.
\item When $r$ goes from $T$ to $\Te$, the target direction $w_i(r)$ of the singular component $G_i$ rotates from $f_i$ to the common direction $f_0$. The rotation is slow by \rif{wslow}.
\item When $r$ goes from $\Te$ to $2\Te$, the marker becomes the linear map $\mu \etai f_i\otimes (x-x_i)$.
\end{itemize}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
\draw[->,thick] (0,0)--(15.1,0);
\node[below] at (14.5,-0.08) {\footnotesize $r=\rr_i(x)$};
\foreach \x/\lab in {2.6/{$1/2$},4.9/{$1$},6.7/{$T$},10.1/{$\Te$},12.4/{$2\Te$}}
  {\draw[thick] (\x,0.12)--(\x,-0.12) node[below] {\footnotesize \lab};
   \draw[densely dashed,gray] (\x,0.12)--(\x,1.35);}
\node[align=center] at (1.3,0.72) {\footnotesize $V_1=\sum_jf_j\otimes G_j$\\[1pt] \footnotesize $V_2=0$};
\node[align=center] at (3.75,0.72) {\footnotesize $\Gamma_i$ is frozen,\\[1pt] \footnotesize marker on};
\node[align=center] at (5.8,0.72) {\footnotesize $w_i=f_i$};
\node[align=center] at (8.4,0.72) {\footnotesize slow rotation\\[1pt] \footnotesize of $w_i$ from $f_i$ to $f_0$};
\node[align=center] at (11.25,0.72) {\footnotesize marker\\[1pt] \footnotesize gets linear};
\node[align=center] at (13.75,0.72) {\footnotesize affine map\\[1pt] \footnotesize plus copy};
\end{tikzpicture}
\caption{The map $V$ around the centre $x_i$, in terms of $r=\rr_i(x)$; this quantity increases to infinity when $x$ approaches $x_i$. The picture is not to scale.}\label{fig.zones}
\end{figure}

The two regimes that matter for the iteration are described in the next
\begin{lemma}\label{l.8}
The map $V$ in \eqref{defV} has the following properties:
\begin{itemize}[leftmargin=7mm]
\item If $\snr{x}\geq 2R$, then
\eqn{outer}
$$
V(x)=\left(\frac{f_0\otimes g(x)}{K},0\right)\,.
$$
\item If $i\in \{1,\ldots,m\}$ and $\rr_i(x)\geq 2\Te$, that is, if $0<\snr{x-x_i}\leq r(2\Te)$, then
\eqn{inner}
$$
V(x)=a_i+\left(\frac{f_0\otimes g(x-x_i)}{K\sqrt{m}},\mu\etai f_i\otimes (x-x_i)\right)\,,
$$
where $a_i:=(\Gamma_i(x_i),0)\in \bY$.
\end{itemize}
\end{lemma}
\begin{proof}
If $\snr{x}\geq 2R$, then $\Phi_j(x)=x$ for every $j$ by \rif{propPhi}$_1$, and \rif{rhoi} gives $\rr(x)<1/2$; then \rif{outer} follows from \rif{Vout} and \rif{centres}. If $r=\rr_i(x)\geq 2\Te$, then $\zeta(r)=1$, $w_i(r)=f_0$ and $\eta(r)=\etai$ by Lemma \ref{l.6}, while $G_i(x)=g(x-x_i)/(K\sqrt{m})$ by \rif{balls} and \rif{propPhi}$_1$, so that \rif{inner} follows from \rif{Vin}.
\end{proof}
\subsection{The gradient of $V$ away from the centres} The next lemma shows that, in the region where the target directions have not started rotating yet, the first component of the gradient of $V$ is a small Lipschitz perturbation of $\bH(P)$, when everything is expressed in terms of the gauge variables. As for the marker, its gradient is always a Lipschitz function of the gauge variables.
\begin{lemma}\label{l.9}
There exists a constant $c_2\equiv c_2(\gamma)\geq 1$ such that the following holds. Let
\eqn{deferr}
$$
\fE(x):=DV_1(x)-\bH(P(x))\,,\qquad x\in \R^3\setminus \{x_1,\ldots,x_m\}\,.
$$
Then $\fE(x)=0$ when $\snr{x}\geq 2R$, and
\eqn{pre}
$$
\snr{\fE(x)-\fE(\ti x)}\leq c_2\left(\frac 1R+\frac 1K\right)\snr{P(x)-P(\ti x)}
$$
holds whenever $x,\ti x\in \R^3\setminus \{x_1,\ldots,x_m\}$ are such that $\rr(x)\leq T$ and $\rr(\ti x)\leq T$. Moreover
\eqn{marker}
$$
DV_2(x)=\mu \bM(P(x)) \qquad \mbox{holds for every $x\in \R^3\setminus \{x_1,\ldots,x_m\}$}\,,
$$
where $\bM(P):=(\cM(p_1),\ldots,\cM(p_m))$ for $P\equiv (p_1,\ldots,p_m)\in (\R^3)^m$, and
\eqn{defM}
$$
\cM(p):=\eta(\snr{p})\Id-\gamma\snr{p}\eta'(\snr{p})\frac{p}{\snr{p}}\otimes \frac{p}{\snr{p}} \quad \mbox{for $p\not =0$}\,, \qquad \cM(0):=0\,.
$$
Finally
\eqn{lipM}
$$
\snr{\bM(P)-\bM(\ti P)}\leq c_2\snr{P-\ti P} \qquad \mbox{holds for all $P,\ti P \in (\R^3)^m$}\,.
$$
\end{lemma}
\begin{proof} The proof is in five steps; all the constants denoted by $c$ will depend only on $\gamma$.

\step{1}{A representation formula.} For $j\in \{1,\ldots,m\}$ we consider the map $E_j:=H(p_j)[D\Phi_j-\Id]$, which is defined on $\R^3\setminus \{x_j\}$ and accounts for the recentring of the $j$-th copy. For $i\in \{1,\ldots,m\}$ we define
\eqn{defW}
$$
W_i(x):=
\begin{cases}
\ -\zeta(\rr_i(x))\left[\Gamma_i(x)-\Gamma_i(x_i)\right] & \mbox{if $0<\snr{x-x_i}\leq r(1/2)$}\\[3pt]
\ 0 & \mbox{otherwise}\,,
\end{cases}
$$
where $\Gamma_i$ is as in \rif{background}; this map accounts for the freezing of the copies centred at the points $x_j$, with $j\not=i$, close to $x_i$. As $\zeta$ vanishes on $(0,1/2]$, it follows that $W_i\in C^{\infty}(\R^3\setminus \{x_i\};(\Sl)^m)$. We claim that
\eqn{repr}
$$
\fE(x)=\sum_{j=1}^mf_j\otimes E_j(x)+\sum_{i=1}^mDW_i(x) \qquad \mbox{holds whenever} \ \rr(x)\leq T\,.
$$
Indeed, by Lemma \ref{l.6} we have $w_i(\rr_i(x))=f_i$ for every $i$ whenever $\rr(x)\leq T$, and therefore \rif{defV}$_1$ reads as $V_1=\sum_{j}f_j\otimes G_j+\sum_iW_i$ on the set $\{\rr\leq T\}$. As such a set is the closure of its interior, this last identity can be differentiated on it, and \rif{repr} follows via \rif{gradG}.

\step{2}{The maps $E_j$.} By \rif{propPhi}, $E_j$ vanishes outside the set $\{R\leq \snr{x}\leq 2R\}$, where it is $\snr{\Phi_j(x)}\leq 3R$. Recalling Lemma \ref{l.7}, we consider the map $\ti E_j:=E_j\circ \pi_j$, which is defined on $\R^3\setminus \{0\}$ and vanishes in a neighbourhood of the origin. We extend it by $\ti E_j(0):=0$, thereby obtaining a smooth map on $\R^3$. By \rif{lipH}, \rif{propPhi} and \rif{invgauge} we have
$$
\snr{D\ti E_j(p)}\leq \snr{DH(p)}\snr{D\Phi_j-\Id}+\snr{H(p)}\snr{D^2\Phi_j}\snr{D\pi_j(p)}\leq \frac{c}{R}+\frac{c\snr{p}}{R^2}\frac{R}{\snr{p}}\leq \frac{c}{R}\,,
$$
where $\Phi_j$ and its derivatives are evaluated at $\pi_j(p)$. We conclude with
\eqn{lipE}
$$
\snr{\ti E_j(p)-\ti E_j(\ti p)}\leq \frac{c}{R}\snr{p-\ti p}\qquad \mbox{for all $p,\ti p\in \R^3$}\,.
$$
\step{3}{The maps $W_i$.} We first prove that
\eqn{background2}
$$
\snr{D\Gamma_i(x)}+\snr{x-x_i}\snr{D^2\Gamma_i(x)}\leq \frac{c}{K}\qquad \mbox{holds for every $x\in \overline{B_{r(1/2)}(x_i)}$}\,.
$$
For this, let $j\not=i$. On $\overline{B_{r(1/2)}(x_i)}$ we have $G_j(x)=g(x-x_j)/(K\sqrt{m})$ and $\snr{x-x_i}\leq r(1/2)\leq \snr{x-x_j}$, see \rif{separation}$_1$, so that \rif{growthg} gives
$$
\snr{DG_j(x)}^2+\snr{x-x_i}^2\snr{D^2G_j(x)}^2\leq \frac{c}{K^2m\snr{x-x_j}^{2\gamma}}\,.
$$
Summing over $j\not=i$ and using \rif{separation}$_2$ we obtain \rif{background2}. Next, on $\overline{B_{r(1/2)}(x_i)}\setminus \{x_i\}$ we have $\rr_i(x)=\snr{x-x_i}^{-\gamma}/(K\sqrt{m})$ and therefore
\eqn{derrho}
$$
D\rr_i(x)=-\gamma \rr_i(x)\frac{x-x_i}{\snr{x-x_i}^2}\,, \qquad \snr{D\rr_i(x)}\leq \frac{\rr_i(x)}{\snr{x-x_i}}\,, \qquad \snr{D^2\rr_i(x)}\leq \frac{c\rr_i(x)}{\snr{x-x_i}^2}\,.
$$
Moreover, \rif{background2} and the mean value theorem give $\snr{\Gamma_i(x)-\Gamma_i(x_i)}\leq c\snr{x-x_i}/K$. Finally, the derivatives of $\zeta$ are bounded and supported in $[1/2,1]$. Differentiating \rif{defW} and using all these facts, we obtain
\eqn{derW}
$$
\snr{DW_i(x)}+\snr{x-x_i}\snr{D^2W_i(x)}\leq \frac{c}{K}\qquad \mbox{whenever $0<\snr{x-x_i}\leq r(1/2)$}\,.
$$
We then consider the map $\ti W_i:=DW_i\circ \pi_i$, which is defined on $\R^3\setminus \{0\}$ and vanishes on $B_{1/2}\setminus \{0\}$; we extend it by $\ti W_i(0):=0$. When $\snr{p}\geq 1/2$, by \rif{balls} the point $x=\pi_i(p)$ belongs to $\overline{B_{r(1/2)}(x_i)}\setminus \{x_i\}$, where $\Phi_i(x)=x-x_i$, and therefore \rif{invgauge} and \rif{derW} imply
$$
\snr{D\ti W_i(p)}\leq \snr{D^2W_i(x)}\snr{D\pi_i(p)}\leq \frac{c}{K\snr{x-x_i}}\frac{\snr{x-x_i}}{\snr{p}}\leq \frac{c}{K}\,.
$$
We conclude with
\eqn{lipW}
$$
\snr{\ti W_i(p)-\ti W_i(\ti p)}\leq \frac{c}{K}\snr{p-\ti p}\qquad \mbox{for all $p,\ti p\in \R^3$}\,.
$$
\step{4}{Proof of \rif{pre}.} That $\fE(x)=0$ when $\snr{x}\geq 2R$ follows from \rif{outer} and \rif{gradG}. Let now $x,\ti x$ be such that $\rr(x)\leq T$ and $\rr(\ti x)\leq T$. By \rif{repr} we have
$$
\fE(x)-\fE(\ti x)=\sum_{j=1}^mf_j\otimes \big[\ti E_j(p_j(x))-\ti E_j(p_j(\ti x))\big]+\sum_{i=1}^m\big[\ti W_i(p_i(x))-\ti W_i(p_i(\ti x))\big]\,.
$$
By \rif{lipE}, the norm of the first sum is bounded by
$$
\Big(\sum_{j=1}^m\snr{\ti E_j(p_j(x))-\ti E_j(p_j(\ti x))}^2\Big)^{1/2}\leq \frac{c}{R}\Big(\sum_{j=1}^m\snr{p_j(x)-p_j(\ti x)}^2\Big)^{1/2}=\frac{c}{R}\snr{P(x)-P(\ti x)}\,.
$$
As for the second sum, $\ti W_i(p_i(x))\not=0$ implies $\rr_i(x)>1/2$, and this can happen for at most one index $i$, since the balls $\overline{B_{r(1/2)}(x_i)}$ are pairwise disjoint. The same holds for $\ti x$. Therefore the second sum contains at most two nonzero terms, each of which is bounded via \rif{lipW} by $c\snr{P(x)-P(\ti x)}/K$. This completes the proof of \rif{pre}.

\step{5}{The marker.} The map $\cM$ in \rif{defM} vanishes in $B_{1/2}$, as $\eta\equiv 0$ on $(0,1/2]$, and therefore it is smooth on $\R^3$. By \rif{etabounds}$_2$ its differential is bounded by an absolute constant, so that
\eqn{lipM0}
$$
\snr{\cM(p)-\cM(\ti p)}\leq c\snr{p-\ti p}\qquad \mbox{holds for all $p,\ti p\in \R^3$}\,,
$$
and \rif{lipM} follows summing up over the components. It remains to prove \rif{marker}. For this we fix $i\in \{1,\ldots,m\}$ and consider the $i$-th term of the sum in \rif{defV}$_2$. Outside the ball $\overline{B_{r(1/2)}(x_i)}$ it vanishes, and so does $\cM(p_i(x))$, as $\rr_i(x)<1/2$ there. In $\overline{B_{r(1/2)}(x_i)}\setminus \{x_i\}$ we use \rif{derrho} and, setting $r:=\rr_i(x)$, we obtain
$$
D\left[\eta(\rr_i(x))(x-x_i)\right]=\eta(r)\Id-\gamma r\eta'(r)\frac{x-x_i}{\snr{x-x_i}}\otimes \frac{x-x_i}{\snr{x-x_i}}=\cM(p_i(x))\,,
$$
where we have used that $p_i(x)$ and $x-x_i$ have the same direction. Summing over $i$ gives \rif{marker}.
\end{proof}
\subsection{The gradient of $V$ near the centres} We now compute the gradient of $V$ in the region where the components $G_j$, with $j\not=i$, have already been frozen.
\begin{lemma}\label{l.10}
There exists a constant $c_3\equiv c_3(\gamma)\geq 1$ such that the following holds. Let $i\in \{1,\ldots,m\}$ and let $x$ be such that $\rr_i(x)\geq 1$. Then, setting $p:=p_i(x)$, we have
\eqn{rotation}
$$
DV_1(x)=\bH(w_i(\snr{p})\otimes p)+\cR_i(p) \qquad \mbox{and}\qquad DV_2(x)=\mu f_i\otimes \cM(p)\,,
$$
where $\cM$ is as in \eqref{defM} and $\cR_i\colon \R^3\to (\Sl\otimes \R^3)^m$ is the map defined by
\eqn{defR}
$$
\cR_i(p):=-\gamma \snr{p}^2w_i'(\snr{p})\otimes \left[\left(\frac{p}{\snr{p}}\right)^{\otimes \ell}\otimes \frac{p}{\snr{p}}\right] \quad \mbox{for $p\not=0$}\,,\qquad \cR_i(0):=0\,.
$$
The map $\cR_i$ vanishes outside the set $\{T<\snr{p}<\Te\}$ and
\eqn{error}
$$
\snr{\cR_i(p)}\leq c_3\eps \snr{p}\qquad \mbox{and}\qquad \snr{\cR_i(p)-\cR_i(\ti p)}\leq c_3\eps \snr{p-\ti p}
$$
hold for all $p,\ti p\in \R^3$.
\end{lemma}
\begin{proof}
The second identity in \rif{rotation} follows from \rif{marker}, as $\cM(p_j(x))=0$ when $j\not =i$. As for the first one, on the set $\{\rr_i\geq 1\}$, which is the closure of its interior, we have $\zeta(\rr_i)\equiv 1$ and therefore \rif{Vin}$_1$ reads as
$$
V_1(x)=w_i(\rr_i(x))\otimes G_i(x)+\Gamma_i(x_i)\,.
$$
Set $r:=\rr_i(x)=\snr{p}$ and $\omega:=(x-x_i)/\snr{x-x_i}=p/\snr{p}$. By \rif{propPhi}$_1$ and \rif{defg} we have $G_i(x)=\snr{x-x_i}^{\beta}\omega^{\otimes \ell}/(K\sqrt{m})=r\snr{x-x_i}\omega^{\otimes \ell}$, while $DG_i(x)=H(p)$ by \rif{gradG} and $D\rr_i(x)=-\gamma r\omega/\snr{x-x_i}$ by \rif{derrho}. Therefore
\begin{eqnarray*}
DV_1(x)&=&w_i(r)\otimes DG_i(x)+w_i'(r)\otimes \left[G_i(x)\otimes D\rr_i(x)\right]\\
&=&w_i(r)\otimes H(p)-\gamma r^2w_i'(r)\otimes \left[\omega^{\otimes \ell}\otimes \omega\right]\,,
\end{eqnarray*}
and \rif{rotation}$_1$ follows from \rif{propHH}$_3$, as the entries of $w_i(r)$ are nonnegative. Finally, by Lemma \ref{l.6} the function $w_i'$ vanishes outside $(T,\Te)$, so that $\cR_i$ is smooth on $\R^3$ and vanishes outside $\{T<\snr{p}<\Te\}$. Then \rif{error}$_1$ follows from \rif{wslow}, as $\snr{\omega^{\otimes \ell}\otimes \omega}=1$. Moreover, differentiating \rif{defR}, and observing that the differential of $p\mapsto (p/\snr{p})^{\otimes \ell}\otimes (p/\snr{p})$ is bounded by $c(\ell)/\snr{p}$, again \rif{wslow} gives $\snr{D\cR_i(p)}\leq c\eps$ with $c\equiv c(\gamma)$, that is \rif{error}$_2$.
\end{proof}

\section{The comparison estimate at a single scale}\label{compsec}
With $V$ being the map constructed in Section \ref{cellsec}, and with $\xi\in \R^m$, we consider the matrices
\eqn{defX}
$$
X_{\xi}(x):=DV(x)+(0,\cI(\xi))\in \bX\,, \qquad x\in \R^3\setminus \{x_1,\ldots,x_m\}\,,
$$
where $\cI(\xi)$ has been defined in \rif{defI}. The additional term $(0,\cI(\xi))$ accounts for the gradients of the affine maps which will be generated along the iteration of Section \ref{itsec}. The main result of this section asserts that the parameters in \rif{params} can be chosen, depending only on $\gamma$, in such a way that the null Lagrangian $Q$ in \rif{defQ} satisfies an inequality of the type in \rif{goal} on the set of all the matrices in \rif{defX}, with constants that are independent of the number $m$ of the centres.
\begin{proposition}\label{p.2}
There exist parameters $\mu,\eps,R,K,T$ as in \eqref{params}, a number $\delta_0\in (0,1)$ and constants $c_1,c_*,c^*\geq 1$, all depending only on $\gamma$, such that the following holds for every integer $m\geq 2$. With the map $V$ being defined in Section \ref{Vsec} accordingly, let $x,\ti x\in \R^3\setminus \{x_1,\ldots,x_m\}$, and let $\xi,\ti \xi\in \R^m$ be such that
\eqn{xibound}
$$
\snr{\xi}\leq \delta_0 \qquad \mbox{and}\qquad \snr{\ti \xi}\leq \delta_0\,.
$$
Then
\eqn{single}
$$
Q(X_{\xi}(x)-X_{\ti \xi}(\ti x))\geq \frac{\snr{X_{\xi}(x)-X_{\ti \xi}(\ti x)}^2}{c_1}
$$
and, in particular,
\eqn{alone}
$$
Q(X_{\xi}(x))\geq \frac{\snr{X_{\xi}(x)}^2}{c_1}\,.
$$
Moreover, we have
\eqn{lower}
$$
\snr{X_{\xi}(x)}\geq \frac{1}{c_*}\qquad \mbox{provided} \ \snr{x}\leq 4R\,,
$$
and
\eqn{upper}
$$
\snr{X_{\xi}(x)}\leq c^*\max\{1,\rr(x)\}\,.
$$
\end{proposition}
\begin{proof}
The proof is in six steps. After fixing the parameters in Step 1, we compare the two points $x$ and $\ti x$ according to their position with respect to the centres: both far from the centres (Step 2), both close to the same centre (Step 3), close to two different centres (Step 4), one very close to a centre and the other one far from all of them (Step 6). We recall that $c_0,c_H$ are the constants appearing in Proposition \ref{p.1} and Lemma \ref{l.4}, respectively, while $c_2,c_3$ are those from Lemmas \ref{l.9} and \ref{l.10}. All of them depend only on $\gamma$, and so does $\ell$. We also recall that
\eqn{sizeH}
$$
4\leq (\beta^2+2\ell)^{1/2}\leq c_H\,,
$$
see \rif{ellchoice}$_1$ and the proof of Lemma \ref{l.4}.

\step{1}{Choice of the parameters $\mu,\eps,R,K$ and strategy.} We set
\eqn{sigma0}
$$
\sigma_0:=\frac{1}{6\ell c_0c_H}
$$
and choose
\eqn{choice}
$$
R=K:=\max\left\{R_0,\frac{4c_2}{\sigma_0}\right\}\,, \qquad \mu:=\frac{\sigma_0}{4c_2}\,, \qquad \eps:=\frac{\sigma_0\mu}{4c_3}\,, \qquad \delta_0:=\frac{\sigma_0\mu}{8}\,,
$$
where $R_0\geq 8$ is the absolute constant in \rif{R0}. This choice complies with \rif{params} and implies
\eqn{small}
$$
c_2\left(\frac 1R+\frac 1K\right)\leq \frac{\sigma_0}{2}\,, \qquad c_2\mu= \frac{\sigma_0}{4}\,,\qquad c_3\eps=\frac{\sigma_0\mu}{4}\leq \frac{\sigma_0}{4}\,.
$$
The parameter $T\geq 4$ will be chosen in Step 6, as a function of $\gamma$. This is possible since $c_2$ and $c_3$ are independent of $T$; accordingly, in Steps 2--5 the number $T\geq 4$ is arbitrary. In each of the next three steps we shall write
\eqn{split}
$$
X_{\xi}(x)-X_{\ti \xi}(\ti x)=Z_0+Z_1\,,
$$
and exhibit a number $\fd\geq 0$ such that
\eqn{splitprop}
$$
Q(Z_0)\geq \frac{\fd^2}{c_0}\,, \qquad \snr{Z_0}\leq c_H\fd \qquad \mbox{and}\qquad \snr{Z_1}\leq \sigma_0\fd\,.
$$
Recalling that $\nr{Q}\leq \ell$ by \rif{normQ}, Lemma \ref{l.1}, applied with $\mathfrak{n}=\ell$, $a=c_0$ and $b=c_H$, then gives
\eqn{splitconc}
$$
Q(X_{\xi}(x)-X_{\ti \xi}(\ti x))\geq \frac{\fd^2}{2c_0}\geq \frac{\snr{X_{\xi}(x)-X_{\ti \xi}(\ti x)}^2}{8c_0c_H^2}\,.
$$
\step{2}{Proof of \rif{single} when $\rr(x)\leq T$ and $\rr(\ti x)\leq T$.} By \rif{deferr} and \rif{marker} we have \rif{split} with
$$
\begin{cases}
\ Z_0:=\big(\bH(P(x))-\bH(P(\ti x)),\cI(\xi-\ti \xi)\big)\\[4pt]
\ Z_1:=\big(\fE(x)-\fE(\ti x),\mu \left[\bM(P(x))-\bM(P(\ti x))\right]\big)\,.
\end{cases}
$$
We set $\fd:=(\snr{P(x)-P(\ti x)}^2+\snr{\xi-\ti \xi}^2)^{1/2}$. By \rif{defQ}, \rif{defI}, \rif{propHH} and \rif{sizeH} we have
$$
Q(Z_0)=Q_1\big(\bH(P(x))-\bH(P(\ti x))\big)+Q_2(\cI(\xi-\ti \xi))\geq \frac{\snr{P(x)-P(\ti x)}^2}{c_0}+3\snr{\xi-\ti \xi}^2\geq \frac{\fd^2}{c_0}
$$
and $\snr{Z_0}^2\leq c_H^2\snr{P(x)-P(\ti x)}^2+3\snr{\xi-\ti \xi}^2\leq c_H^2\fd^2$. On the other hand, \rif{pre} and \rif{lipM} give
$$
\snr{Z_1}\leq c_2\left(\frac 1R+\frac 1K+\mu\right)\snr{P(x)-P(\ti x)}\stackleq{small}\sigma_0\fd\,.
$$
Therefore \rif{splitprop} holds, and \rif{splitconc} follows.

\step{3}{Proof of \rif{single} when $\rr_i(x)\geq 1$ and $\rr_i(\ti x)\geq 1$ for the same index $i$.} We set $p:=p_i(x)$, $\ti p:=p_i(\ti x)$, $r:=\snr{p}$ and $\ti r:=\snr{\ti p}$. By Lemma \ref{l.10} we have \rif{split}, where this time
$$
\begin{cases}
\ Z_0:=\big(\bH(w_i(r)\otimes p)-\bH(w_i(\ti r)\otimes \ti p),\cI(\xi-\ti \xi)\big)\\[4pt]
\ Z_1:=\big(\cR_i(p)-\cR_i(\ti p),\mu f_i\otimes \left[\cM(p)-\cM(\ti p)\right]\big)\,.
\end{cases}
$$
We let
$$
\fd_0:=\snr{w_i(r)\otimes p-w_i(\ti r)\otimes \ti p}\qquad \mbox{and}\qquad \fd:=\left(\fd_0^2+\snr{\xi-\ti \xi}^2\right)^{1/2}\,.
$$
As in Step 2, by \rif{propHH} and \rif{defI} we have $Q(Z_0)\geq \fd^2/c_0$ and $\snr{Z_0}\leq c_H\fd$. In order to compare $\fd_0$ and $\snr{p-\ti p}$ we use the following observation: if $a,\ti a\in \R^m$ are unit vectors with nonnegative entries, then
\eqn{weights}
$$
\snr{a\otimes p-\ti a\otimes \ti p}^2=\snr{p}^2+\snr{\ti p}^2-2(a\cdot \ti a)(p\cdot \ti p)\geq \frac{\snr{p-\ti p}^2}{2}\,.
$$
Indeed, it is $0\leq a\cdot \ti a\leq 1$. If $p\cdot \ti p\geq 0$, the middle quantity in \rif{weights} is not smaller than $\snr{p-\ti p}^2$; otherwise it is not smaller than $\snr{p}^2+\snr{\ti p}^2\geq \snr{p-\ti p}^2/2$. By Lemma \ref{l.6}, we can apply \rif{weights} with $a=w_i(r)$ and $\ti a=w_i(\ti r)$, thereby getting $\snr{p-\ti p}\leq \sqrt{2}\, \fd_0$. Then \rif{error}, and \rif{lipM} applied to the lists $f_i\otimes p$ and $f_i\otimes \ti p$, imply
$$
\snr{Z_1}\leq (c_3\eps+c_2\mu)\snr{p-\ti p}\leq \sqrt{2}\, (c_3\eps+c_2\mu)\fd_0\stackleq{small}\sigma_0\fd\,.
$$
Again \rif{splitprop} holds, and \rif{splitconc} follows.

\step{4}{Proof of \rif{single} when $\rr_i(x)\geq 1$ and $\rr_j(\ti x)\geq 1$ with $i\not=j$.} This is the case where the markers come into play. We set $p:=p_i(x)$, $\ti p:=p_j(\ti x)$, $r:=\snr{p}$, $\ti r:=\snr{\ti p}$ and
$$
\fd_0:=\snr{w_i(r)\otimes p-w_j(\ti r)\otimes \ti p}\,, \qquad \fD:=\left([\eta(r)]^2+[\eta(\ti r)]^2\right)^{1/2}\,, \qquad \fd:=\left(\fd_0^2+\mu^2\fD^2\right)^{1/2}\,.
$$
Note that $\fd_0$ might vanish, as it happens for instance when $p=\ti p$ and $r\geq \Te$, while $\fD\geq \sqrt{2}$ by \rif{etabounds}$_1$. By Lemma \ref{l.10} we have \rif{split} with
$$
\begin{cases}
\ Z_0:=\big(\bH(w_i(r)\otimes p)-\bH(w_j(\ti r)\otimes \ti p),\mu \left[f_i\otimes \cM(p)-f_j\otimes \cM(\ti p)\right]\big)\\[4pt]
\ Z_1:=\big(\cR_i(p)-\cR_j(\ti p),\cI(\xi-\ti \xi)\big)\,,
\end{cases}
$$
that is, the markers are now part of the main term, while the shifts are treated as a remainder. We start from $Z_0$. The matrix $\cM(p)$ in \rif{defM} is symmetric and its eigenvalues are $\eta(r)$, with multiplicity two, and $\eta(r)-\gamma r\eta'(r)$. As $\cE_2$ in \rif{defE2} is the second elementary symmetric function of the eigenvalues, \rif{etabounds}$_1$ implies
\eqn{goodmark}
$$
\cE_2(\cM(p))=\eta(r)\left[3\eta(r)-2\gamma r\eta'(r)\right]\geq 2[\eta(r)]^2\qquad \mbox{and}\qquad \snr{\cM(p)}\leq \sqrt{3}\, \eta(r)\,,
$$
and the same holds for $\cM(\ti p)$. As $i\not=j$, the two matrices $\cM(p)$ and $\cM(\ti p)$ occupy different slots, and therefore \rif{defQ}, \rif{propHH} and \rif{goodmark} give
$$
Q(Z_0)\geq \frac{\fd_0^2}{c_0}+\mu^2\left[\cE_2(\cM(p))+\cE_2(\cM(\ti p))\right]\geq \frac{\fd_0^2}{c_0}+2\mu^2\fD^2\geq \frac{\fd^2}{c_0}
$$
and $\snr{Z_0}^2\leq c_H^2\fd_0^2+3\mu^2\fD^2\leq c_H^2\fd^2$. We now come to $Z_1$. By Lemma \ref{l.10} the map $\cR_i$ vanishes outside the set $\{T<\snr{p}<\Te\}$, where $\eta(\snr{p})=\snr{p}$ by Lemma \ref{l.6}. Therefore \rif{error} implies $\snr{\cR_i(p)}\leq c_3\eps \eta(r)$ and, similarly, $\snr{\cR_j(\ti p)}\leq c_3\eps \eta(\ti r)$. Using also \rif{xibound}, \rif{choice} and $\fD\geq \sqrt{2}$, we conclude with
$$
\snr{Z_1}\leq c_3\eps \left[\eta(r)+\eta(\ti r)\right]+\sqrt{3}\, \snr{\xi-\ti \xi}\leq \sqrt{2}\, c_3\eps \fD+2\sqrt{3}\, \delta_0\leq \left(\frac{\sqrt{2}}{4}+\frac{\sqrt{3}}{4\sqrt{2}}\right)\sigma_0\mu\fD\leq \sigma_0\fd\,.
$$
Once again \rif{splitprop} holds, and \rif{splitconc} follows.

\step{5}{The size of $X_{\xi}$.} Here we prove three auxiliary bounds. The first one is
\eqn{sizefar}
$$
3\snr{P(x)}\leq \snr{DV_1(x)}\leq 2c_H\snr{P(x)} \quad \mbox{and} \quad \snr{DV_2(x)}\leq \snr{P(x)}\,,\qquad \mbox{whenever $\rr(x)\leq T$}\,.
$$
For this, we let $\snr{\ti x}\to \infty$ in \rif{pre}. By \rif{propPhi}-\rif{rhoi} we have $P(\ti x)\to 0$, while $\fE(\ti x)=0$ when $\snr{\ti x}\geq 2R$ by Lemma \ref{l.9}. Therefore \rif{pre} and \rif{small} give $\snr{\fE(x)}\leq \sigma_0\snr{P(x)}/2$ and, similarly, \rif{marker}, \rif{lipM} and $\bM(0)=0$ give $\snr{DV_2(x)}\leq c_2\mu \snr{P(x)}\leq \snr{P(x)}$. Recalling \rif{deferr} and \rif{propHH}$_2$, we then obtain \rif{sizefar} from \rif{sizeH}. The second bound is
\eqn{alonenear}
$$
Q(X_{\xi}(x))\geq \frac{\snr{X_{\xi}(x)}^2}{8c_0c_H^2}\quad \mbox{and} \quad 3\rr(x)\leq \snr{X_{\xi}(x)}\leq 2c_H\rr(x)\,,\qquad \mbox{whenever $\rr(x)\geq 1$}\,.
$$
To prove it, let $i$ be such that $r:=\rr_i(x)=\rr(x)\geq 1$ and set $p:=p_i(x)$. By Lemma \ref{l.10} we have $X_{\xi}(x)=Z_0+Z_1$, where
$$
Z_0:=\big(\bH(w_i(r)\otimes p),0\big)\qquad \mbox{and}\qquad Z_1:=\big(\cR_i(p),\mu f_i\otimes \cM(p)+\cI(\xi)\big)\,.
$$
As $\snr{w_i(r)\otimes p}=r$, \rif{propHH} gives $Q(Z_0)\geq r^2/c_0$ and $\snr{Z_0}=(\beta^2+2\ell)^{1/2}r\leq c_Hr$. Moreover, by \rif{error}, \rif{goodmark}, \rif{etabounds}$_2$, \rif{xibound} and \rif{choice}, and recalling that $r\geq 1$, we have
$$
\snr{Z_1}\leq c_3\eps r+\sqrt{3}\mu \eta(r)+\sqrt{3}\snr{\xi}\leq \left(\frac 14+\frac{\sqrt{3}}{4}+\frac{\sqrt{3}}{8}\right)\sigma_0r\leq \sigma_0r\,.
$$
Therefore Lemma \ref{l.1}, applied as in Step 1 with $\fd=r$, and the fact that $\snr{X_{\xi}(x)}\geq \snr{Z_0}-\snr{Z_1}\geq [(\beta^2+2\ell)^{1/2}-\sigma_0]r$, give \rif{alonenear}. The third bound is
\eqn{sizesmall}
$$
\snr{X_{\xi}(x)}\leq c_4\qquad \mbox{whenever $\rr(x)\leq 1$}\,,
$$
where $c_4\equiv c_4(\gamma)\geq 1$. To prove it we first show that
\eqn{sizeP}
$$
\snr{P(x)}^2\leq [\rr(x)]^2+\frac{8}{1-2\gamma} \qquad \mbox{holds for every $x\in \R^3\setminus \{x_1,\ldots,x_m\}$}\,.
$$
Indeed, if $\snr{x}>R$, then \rif{propPhi}$_2$ and \rif{rhoi} give $\snr{p_j(x)}^2\leq 1/m$ for every $j$, and \rif{sizeP} follows. If $\snr{x}\leq R$, we take $i$ such that $\snr{x-x_i}=\min_j\snr{x-x_j}$, so that $\snr{p_i(x)}=\rr(x)$ and, as $\Phi_j(x)=x-x_j$ for every $j$, \rif{separation}$_2$ gives
$$
\sum_{j\not=i}\snr{p_j(x)}^2=\frac{1}{K^2m}\sum_{j\not=i}\frac{1}{\snr{x-x_j}^{2\gamma}}\leq \frac{8}{1-2\gamma}\,.
$$
Combining \rif{sizeP}, \rif{sizefar} and \rif{xibound} we obtain \rif{sizesmall}, as $\snr{X_{\xi}(x)}\leq \snr{DV_1(x)}+\snr{DV_2(x)}+\snr{\cI(\xi)}\leq 3c_H\snr{P(x)}+1$.

\step{6}{Choice of $T$ and conclusion.} We choose
\eqn{choiceT}
$$
T:=\max\left\{4,16\ell c_0c_H^2c_4\right\}\,.
$$
Up to exchanging $x$ and $\ti x$, the only case which is not covered by Steps 2--4 is the one in which $\rr(x)<1$ and $\rr(\ti x)>T$. By \rif{sizesmall}, \rif{alonenear} and \rif{choiceT} we then have
$$
\snr{X_{\xi}(x)}\leq c_4\leq \frac{3T}{48\ell c_0c_H^2}\leq \frac{\snr{X_{\ti \xi}(\ti x)}}{48\ell c_0c_H^2}\,.
$$
Recalling \rif{alonenear} and \rif{normQ}, this means that we can apply the second part of Lemma \ref{l.1} with $\mathfrak{n}=\ell$, $a=8c_0c_H^2$ and with the choice $X=X_{\ti \xi}(\ti x)$ and $Y=X_{\xi}(x)$; as $Q$ is even, \rif{ratio2} gives \rif{single} with $c_1:=64c_0c_H^2$. By \rif{splitconc}, this value of $c_1$ works in the cases considered in Steps 2--4, too, and the proof of \rif{single} is complete. As for \rif{alone}, it is sufficient to take $\ti \xi=0$ and to let $\snr{\ti x}\to \infty$ in \rif{single}, since $X_0(\ti x)=DV(\ti x)\to 0$ by \rif{outer} and \rif{growthg}. We finally come to \rif{lower} and \rif{upper}. Let $\snr{x}\leq 4R$. If $\rr(x)\geq 1$, then $\snr{X_{\xi}(x)}\geq 3$ by \rif{alonenear}. If $\rr(x)<1$, then \rif{propPhi}$_2$ and \rif{rhoi} give $\snr{p_j(x)}^2\geq (4R+1)^{-2\gamma}/(K^2m)$ for every $j$, and therefore \rif{sizefar} implies
$$
\snr{X_{\xi}(x)}\geq \snr{DV_1(x)}\geq 3\snr{P(x)}\geq \frac{3}{K(4R+1)^{\gamma}}\,.
$$
Thus \rif{lower} holds with $c_*:=K(4R+1)^{\gamma}$. Finally, \rif{upper} follows from \rif{alonenear} and \rif{sizesmall} with $c^*:=\max\{2c_H,c_4\}$. The proof is complete.
\end{proof}
\begin{remark}\label{r.5}
From now on, the parameters $\mu,\eps,R,K,T$ and the number $\delta_0$ are those determined in Proposition \ref{p.2}. Therefore they depend only on $\gamma$, and so do the numbers $\Te$ and $\etai$ defined in \rif{defTe} and in Lemma \ref{l.6}, respectively.
\end{remark}

\section{Iteration}\label{itsec}
From now on we fix numbers $s,\alpha$ as in \rif{range} and we set
\eqn{gammafix}
$$
\gamma:=\frac s2+\alpha\,, \qquad \mbox{so that}\qquad 0<\gamma<\frac 12\,.
$$
All the objects introduced in Sections \ref{conesec}--\ref{compsec} are considered with this choice of $\gamma$. In particular, see Remark \ref{r.5}, the integer $\ell$, the parameters $\mu,\eps,R,K,T$, the numbers $\delta_0,\Te,\etai$ and the constants $c_1,c_*,c^*$ from Proposition \ref{p.2}, all depend on $s,\alpha$ only. The only parameter which is still free is the integer $m$.
\subsection{The choice of $m$ and the self-similarity of $V$} With $m\geq 2$ being an integer, we define
\eqn{scales}
$$
\lambda:=m^{-1/s}\,, \qquad \Lambda:=\lambda^{-\alpha}\,, \qquad S_i(y):=x_i+\lambda y \quad \mbox{for $y\in \R^3$ and $i\in \{1,\ldots,m\}$}\,,
$$
where the points $x_i$ are those in \rif{centres}. By \rif{gammafix} we have
\eqn{scales2}
$$
m\lambda^{s}=1\,, \qquad \Lambda=\frac{\lambda^{-\gamma}}{\sqrt{m}}\,, \qquad \lambda\Lambda=\frac{\lambda^{\beta}}{\sqrt{m}}=\lambda^{1-\alpha}<1\,.
$$
Here $\lambda$ is the ratio between the length scales of two consecutive generations of singularities, and $\Lambda$ is the corresponding ratio between the sizes of the gradients; the first identity in \rif{scales2} will eventually determine the dimension of the singular set. When $m\to \infty$, we have that $m\lambda=m^{1-1/s}\to 0$ and $\Lambda=m^{\alpha/s}\to \infty$. Therefore we can fix $m\equiv m(s,\alpha)$ as the smallest integer $m\geq 2$ such that
\eqn{choicem}
$$
\begin{cases}
\displaystyle
\ 40Rm\lambda\leq 1\\[4pt]
\displaystyle
\ \Lambda \geq 4K\Te(4R)^{\gamma} \quad \mbox{and} \quad \Lambda\geq 1+\frac{8\etai}{\sigma_0}\\[8pt]
\ \Lambda \geq 12\ell c_1c_*c^*\Te\,,
\end{cases}
$$
where $\sigma_0$ is the number defined in \rif{sigma0}. From now on $m$ is fixed in this way and therefore all the constants, including those depending on $m,\lambda$ and $\Lambda$, will depend on $s,\alpha$ only. Roughly speaking, \rif{choicem}$_1$ keeps the singularities of each generation far apart from each other, \rif{choicem}$_2$ makes room for exact rescaled copies of $V$ and keeps the shifts generated by the markers small, and \rif{choicem}$_3$ creates a gap between the sizes of the gradients of different generations. Notice that \rif{choicem}$_1$ implies $\lambda\leq 1/4$, as $R\geq 8$. In the following, a word of length $k\geq 1$ is an element $\fw\equiv (i_1,\ldots,i_k)\in \{1,\ldots,m\}^k$; we denote $\snr{\fw}:=k$ and
\eqn{words}
$$
S_{\fw}:=S_{i_1}\circ \cdots \circ S_{i_k}\,, \qquad \mbox{so that}\qquad S_{\fw}(y)=x_{\fw}+\lambda^ky\,, \quad x_{\fw}:=\sum_{j=1}^k\lambda^{j-1}x_{i_j}\,.
$$
We also consider the empty word $\emptyset$, for which $\snr{\emptyset}:=0$ and $S_{\emptyset}$ is the identity map. If $\fw=(i_1,\ldots,i_k)$ is a word and $i\in \{1,\ldots,m\}$, then $\fw i:=(i_1,\ldots,i_k,i)$. The starting point of the iteration is the following self-similarity property of the map $V$.
\begin{lemma}\label{l.11}
The following holds:
\begin{itemize}[leftmargin=7mm]
\item The closed balls $S_i(\overline{B_{4R}})=\overline{B_{4R\lambda}(x_i)}$, $i\in \{1,\ldots,m\}$, are pairwise disjoint and contained in $B_1$. As a consequence, for every $k\geq 1$, the balls $S_{\fw}(\overline{B_{4R}})=\overline{B_{4R\lambda^k}(x_{\fw})}$, with $\snr{\fw}=k$, are pairwise disjoint and $S_{\fw i}(\overline{B_{4R}})\subset S_{\fw}(B_1)$ holds for every $i\in \{1,\ldots,m\}$.
\item Setting $\rho_{\Lambda}:=[\Lambda/(2K\Te)]^{1/\gamma}$, we have $\rho_{\Lambda}>4R$ and
\eqn{rhoself}
$$
\rr_i(S_i(y))=\frac{\Lambda}{K\snr{y}^{\gamma}}\geq 2\Te\qquad \mbox{whenever} \ 0<\snr{y}\leq \rho_{\Lambda}\,.
$$
\item For every $i\in \{1,\ldots,m\}$ it holds that
\eqn{collar}
$$
V(S_i(y))=\cA_i(y)+\lambda\Lambda V(y) \qquad \mbox{whenever} \ 2R\leq \snr{y}\leq \rho_{\Lambda}\,,
$$
where $\cA_i\colon \R^3\to \bY$ is the affine map defined by
\eqn{affine}
$$
\cA_i(y):=a_i+\big(0,\mu\etai\lambda f_i\otimes y\big)\,,
$$
and $a_i$ is as in \eqref{inner}.
\end{itemize}
\end{lemma}
\begin{proof}
By \rif{choicem}$_1$ we have $4R\lambda\leq 1/(10m)$, and the first part of the first assertion follows recalling that $\snr{x_i}\leq 1/2$ and $\snr{x_i-x_j}\geq 1/(2m)$ when $i\not=j$. In particular, $S_i(\overline{B_{4R}})\subset B_1\subset B_{4R}$. The second part then follows by induction on $k$, using that the maps $S_{\fw}$ are injective: if $\fw i$ and $\ti{\fw}j$ are different words of length $k+1$, then the balls $S_{\fw i}(\overline{B_{4R}})\subset S_{\fw}(B_1)$ and $S_{\ti{\fw}j}(\overline{B_{4R}})\subset S_{\ti{\fw}}(B_1)$ are disjoint by the induction assumption when $\fw\not=\ti{\fw}$, and by the case $k=1$ when $\fw=\ti{\fw}$ and $i\not=j$. Next, $\rho_{\Lambda}\geq 2^{1/\gamma}4R>4R$ by \rif{choicem}$_2$. By \rif{scales2} we have $\lambda^{\gamma}\Lambda=m^{-1/2}$ and therefore, using the notation in \rif{balls}, it is $\lambda\rho_{\Lambda}=r(2\Te)$. Then \rif{rhoself} follows from Lemma \ref{l.7}. To prove \rif{collar}, let $2R\leq \snr{y}\leq \rho_{\Lambda}$. By \rif{rhoself} we can use \rif{inner} at the point $S_i(y)$, and \rif{outer} at the point $y$. Recalling that $g$ is positively homogeneous of degree $\beta$, and using \rif{scales2}, we obtain
\begin{eqnarray*}
V(S_i(y))&=&a_i+\left(\frac{f_0\otimes g(\lambda y)}{K\sqrt{m}},\mu \etai \lambda f_i\otimes y\right)\\
&=&\cA_i(y)+\frac{\lambda^{\beta}}{\sqrt{m}}\left(\frac{f_0\otimes g(y)}{K},0\right)=\cA_i(y)+\lambda\Lambda V(y)\,,
\end{eqnarray*}
and the proof is complete.
\end{proof}
\subsection{The approximating maps} By \rif{collar}, in each of the balls $S_i(B_{4R})$ the map $V$ can be replaced with a rescaled copy of itself, up to an affine map, and the procedure can be iterated. In order to deal with smooth maps at each stage, it is convenient to first remove the singularities of $V$, and then to add, one generation after the other, the corrections that restore them at smaller and smaller scales. We set
$$
U_0(x):=\left(\left[1-\chi(\snr{x}/R)\right]\frac{f_0\otimes g(x)}{K},0\right)\,, \qquad x\in \R^3\,,
$$
and
\eqn{defU1}
$$
U_{1}(x):=
\begin{cases}
\ V(x) & \mbox{if} \ x\in \R^3\setminus \bigcup_{i=1}^mS_i(B_{4R})\\[4pt]
\ \cA_i(y)+\lambda\Lambda U_0(y) & \mbox{if} \ x=S_i(y) \ \mbox{with} \ y\in B_{4R}\,, \ i\in \{1,\ldots,m\}\,.
\end{cases}
$$
Thus $U_0$ is the profile seen far from the origin, with the singularity removed, and $U_1$ is the map $V$, with its $m$ singularities replaced by rescaled copies of $U_0$. The basic correction and its rescaled copies are then defined as
\eqn{defvk}
$$
v_0:=U_1-U_0 \qquad \mbox{and}\qquad v_k(x):=(\lambda\Lambda)^k\sum_{\snr{\fw}=k}v_0\big(S_{\fw}^{-1}(x)\big)\,, \quad x\in \R^3\,,
$$
for every integer $k\geq 1$. Finally, we set
\eqn{defUk}
$$
U_k:=U_0+\sum_{j=0}^{k-1}v_j \qquad \mbox{for every integer $k\geq 1$}\,,
$$
which is consistent with \rif{defU1} when $k=1$.
\begin{lemma}\label{l.12}
For every integer $k\geq 0$ the following holds:
\begin{itemize}[leftmargin=7mm]
\item $U_k\in C^{\infty}(\R^3;\bY)$ and $U_k(x)=V(x)$ when $\snr{x}\geq 2R$. Moreover, if $k\geq 1$, then $U_k=V$ on the open set $\R^3\setminus \bigcup_{i}S_i(\overline{B_{2R}})$.
\item $v_0\in C^{\infty}_c(\R^3;\bY)$ and $\supp v_0\subset \overline{B_{2R}}$. If $k\geq 1$, then $v_k$ is the sum of $m^k$ smooth maps, whose supports are pairwise disjoint and contained in the balls $S_{\fw}(\overline{B_{2R}})$ with $\snr{\fw}=k$. In particular, $v_k$ vanishes outside $\bigcup_{i}S_i(\overline{B_{2R}})$. Moreover
\eqn{vscale}
$$
v_k(S_i(y))=\lambda\Lambda v_{k-1}(y)\qquad \mbox{for every $y\in B_{4R}$ and $i\in \{1,\ldots,m\}$}\,.
$$
\item The map $U_{k+1}$ is obtained from $V$ by replacing it, in each of the balls $S_i(B_{4R})$, with a rescaled copy of $U_k$, up to an affine map. Namely
\eqn{iterate}
$$
U_{k+1}(x)=
\begin{cases}
\ V(x) & \mbox{if} \ x\in \R^3\setminus \bigcup_{i=1}^mS_i(B_{4R})\\[4pt]
\ \cA_i(y)+\lambda\Lambda U_k(y) & \mbox{if} \ x=S_i(y) \ \mbox{with} \ y\in B_{4R}\,, \ i\in \{1,\ldots,m\}\,.
\end{cases}
$$
\item For every $q\in [1,\infty)$ and $j\in \{0,1,2\}$ it holds that
\eqn{sup}
$$
\nr{v_k}_{L^{\infty}(\R^3)}=(\lambda\Lambda)^k\nr{v_0}_{L^{\infty}(\R^3)}\,, \qquad \nr{Dv_k}_{L^{\infty}(\R^3)}=\Lambda^k\nr{Dv_0}_{L^{\infty}(\R^3)}
$$
and
\eqn{sob}
$$
\nr{D^jv_k}_{L^{q}(\R^3)}^q=\left[m\lambda^{3}\left(\lambda^{1-j}\Lambda\right)^q\right]^k\nr{D^jv_0}_{L^{q}(\R^3)}^q\,.
$$
\end{itemize}
\end{lemma}
\begin{proof}
The map $U_0$ is smooth, as $1-\chi(\snr{x}/R)$ vanishes in $B_R$, and, by \rif{chi} and \rif{outer}, it coincides with $V$ outside $B_{2R}$. Then \rif{defU1} and \rif{collar}, which we can use as $\rho_{\Lambda}>4R$, imply that
$$
U_{1}(S_i(y))=\cA_i(y)+\lambda\Lambda V(y)=V(S_i(y)) \qquad \mbox{holds whenever $2R<\snr{y}<4R$}\,.
$$
Therefore $U_{1}=V$ on the open set $\mathcal{O}:=\R^3\setminus \bigcup_{i}S_i(\overline{B_{2R}})$, where $V$ is smooth since $x_i=S_i(0)\not \in \mathcal{O}$. On the other hand, $U_{1}$ is smooth in each of the open balls $S_i(B_{4R})$ by \rif{defU1}. These balls, together with $\mathcal{O}$, cover $\R^3$, and we conclude that $U_{1}$ is smooth. Finally, by Lemma \ref{l.11} the complement of $\mathcal{O}$ is contained in $B_1$, so that $U_{1}=V=U_0$ outside $B_{2R}$. This proves that $v_0$ is smooth and vanishes outside $B_{2R}$. Let now $k\geq 1$ and let $\fw=(i_1,\ldots,i_k)$ be a word of length $k$. The map $v_0\circ S_{\fw}^{-1}$ is smooth and its support is contained in $S_{\fw}(\overline{B_{2R}})$. By Lemma \ref{l.11} these balls are pairwise disjoint as $\fw$ varies amongst the words of length $k$, and $S_{\fw}(\overline{B_{2R}})\subset S_{i_1}(\overline{B_{2R}})$. This proves the assertions on the support of $v_k$ and, recalling \rif{defUk}, that $U_k=U_1=V$ on $\mathcal{O}$ for every $k\geq 1$; the first assertion is therefore completely proved. To prove \rif{vscale}, let $y\in B_{4R}$. If $i_1\not=i$, then $S_i(y)$ does not belong to $S_{i_1}(B_{4R})$ and therefore $v_0(S_{\fw}^{-1}(S_i(y)))=0$. If $i_1=i$, then $S_{\fw}^{-1}(S_i(y))=S_{\fw'}^{-1}(y)$, where $\fw':=(i_2,\ldots,i_k)$, with $\fw'=\emptyset$ when $k=1$. Summing over $\fw$ in \rif{defvk} we obtain \rif{vscale}. In turn, \rif{defU1}, \rif{defUk} and \rif{vscale} give, for every $y\in B_{4R}$,
$$
U_{k+1}(S_i(y))=U_1(S_i(y))+\sum_{j=1}^{k}v_j(S_i(y))=\cA_i(y)+\lambda\Lambda \Big[U_0(y)+\sum_{j=1}^{k}v_{j-1}(y)\Big]=\cA_i(y)+\lambda\Lambda U_k(y)\,,
$$
while $U_{k+1}=U_1=V$ outside the balls $S_i(B_{4R})$, where all the maps $v_j$ with $j\geq 1$ vanish. This is \rif{iterate}. Finally, by \rif{words} we have $D^j[v_0\circ S_{\fw}^{-1}]=\lambda^{-jk}(D^jv_0)\circ S_{\fw}^{-1}$ when $\snr{\fw}=k$. As the $m^k$ maps appearing in the sum in \rif{defvk} have pairwise disjoint supports, a change of variables gives
$$
\nr{D^jv_k}_{L^{\infty}(\R^3)}=(\lambda^{1-j}\Lambda)^k \nr{D^jv_{0}}_{L^{\infty}(\R^3)}\,, \quad \nr{D^jv_k}_{L^{q}(\R^3)}^q=m^k\lambda^{3k}\left(\lambda^{1-j}\Lambda\right)^{kq}\nr{D^jv_{0}}_{L^{q}(\R^3)}^q\,,
$$
that is \rif{sup}-\rif{sob}.
\end{proof}
\subsection{The limiting map} We now pass to the limit in the sequence $\{U_k\}$.
\begin{proposition}\label{p.3}
The sequence $\{U_k\}$ converges uniformly in $\R^3$ to a map $U\in C^{0}(\R^3;\bY)$ with the following properties:
\begin{itemize}[leftmargin=7mm]
\item There exists a constant $c\equiv c(s,\alpha)$ such that
\eqn{holder}
$$
\snr{U(x)-U(\ti x)}\leq c\snr{x-\ti x}^{1-\alpha}\qquad \mbox{holds whenever $x,\ti x\in \R^3$ satisfy $\snr{x-\ti x}\leq 1$}\,.
$$
\item $U\in W^{2,q}_{\loc}(\R^3;\bY)$ for every $q$ such that
\eqn{qstar}
$$
1\leq q<\frac{3-s}{1+\alpha}\,,
$$
and $U_k\to U$ in $W^{2,q}_{\loc}(\R^3;\bY)$. Note that $(3-s)/(1+\alpha)>2$ by \eqref{range}.
\item For every $i\in \{1,\ldots,m\}$ it holds that
\eqn{copy}
$$
U(S_i(y))=\cA_i(y)+\lambda\Lambda U(y)\qquad \mbox{for every $y\in B_{4R}$}\,.
$$
\item $U=V$ on the open set $\R^3\setminus \bigcup_{i}S_i(\overline{B_{2R}})$.
\end{itemize}
\end{proposition}
\begin{proof}
We have $U_k=U_0+\sum_{j<k}v_j$. As $\lambda\Lambda<1$ by \rif{scales2}, \rif{sup} implies that the series $\sum_jv_j$ converges uniformly in $\R^3$, and this defines $U$. Then \rif{copy} follows letting $k\to \infty$ in \rif{iterate}, and the last assertion follows from Lemma \ref{l.12}. As for the Sobolev regularity, by \rif{scales}-\rif{scales2} the number in square brackets in \rif{sob} is
$$
m\lambda^{3}\left(\lambda^{1-j}\Lambda\right)^q=\lambda^{3-s+q(1-j-\alpha)}\leq \lambda^{3-s-q(1+\alpha)}\,, \qquad j\in \{0,1,2\}\,,
$$
and the last quantity is smaller than one exactly when \rif{qstar} holds. In this case the series $\sum_jv_j$ converges in $W^{2,q}(\R^3;\bY)$, and the second assertion follows as $U_0$ is smooth. It remains to prove \rif{holder}. For this, let $0<\snr{x-\ti x}\leq 1$ and determine the integer $k\geq 0$ such that $\lambda^{k+1}<\snr{x-\ti x}\leq \lambda^k$. We estimate the increments of $v_j$ via \rif{sup}$_2$ when $j<k$, and via \rif{sup}$_1$ when $j\geq k$; this gives
\begin{eqnarray*}
\snr{U(x)-U(\ti x)}&\leq &\snr{U_0(x)-U_0(\ti x)}+\sum_{j<k}\snr{v_j(x)-v_j(\ti x)}+\sum_{j\geq k}\snr{v_j(x)-v_j(\ti x)}\\
&\leq &\nr{DU_0}_{L^{\infty}(\R^3)}\snr{x-\ti x}+\frac{\nr{Dv_0}_{L^{\infty}(\R^3)}}{\Lambda-1}\, \Lambda^k\snr{x-\ti x}+\frac{2\nr{v_0}_{L^{\infty}(\R^3)}}{1-\lambda \Lambda}\, (\lambda\Lambda)^k\,.
\end{eqnarray*}
Note that $DU_0$ is bounded in $\R^3$ by \rif{growthg}. Recalling that $\Lambda=\lambda^{-\alpha}$, we have
$$
\Lambda^k\snr{x-\ti x}\leq \Lambda^k\lambda^{k\alpha}\snr{x-\ti x}^{1-\alpha}=\snr{x-\ti x}^{1-\alpha}\quad \mbox{and} \quad (\lambda\Lambda)^k=\lambda^{k(1-\alpha)}\leq \frac{\snr{x-\ti x}^{1-\alpha}}{\lambda}\,,
$$
and \rif{holder} follows.
\end{proof}
\subsection{The Cantor set} We define
\eqn{cantor}
$$
\cC:=\bigcap_{k\geq 1}\, \bigcup_{\snr{\fw}=k}S_{\fw}(\overline{B_{4R}})\,, \qquad \cC_{\fw}:=S_{\fw}(\cC)\,,
$$
and
\eqn{regions}
$$
\cD_{\infty}:=\R^3\setminus \bigcup_{i=1}^mS_i(B_{4R})\,, \qquad \cD_0:=\cD_{\infty}\cap B_{4R}\,.
$$
The set $\cC$ is where the singularities accumulate, while $\cD_{\infty}$ and $\cD_0$ are the regions where no replacement takes place at the first step and at the subsequent ones, respectively. The relevant geometric information is collected in the following
\begin{lemma}\label{l.13}
The following holds:
\begin{itemize}[leftmargin=7mm]
\item The set $\cC$ is compact and
\eqn{cantor2}
$$
\cC=\Big\{\sum_{j=1}^{\infty}\lambda^{j-1}x_{i_j} \, \colon \, i_j\in \{1,\ldots,m\} \ \mbox{for every $j\geq 1$}\Big\}\,.
$$
In particular, $\cC$ is contained in the segment $\{te_3\, \colon \, 0<t\leq 2/3\}$, we have $\cC=\bigcup_{i}S_i(\cC)$ and, for every word $\fw$ with $\snr{\fw}=k\geq 1$, it holds that
\eqn{pieces}
$$
\cC_{\fw}=\cC\cap S_{\fw}(\overline{B_{4R}})\subset \overline{B_{2\lambda^k/3}(x_{\fw})}\,.
$$
\item Every point $x\in \R^3\setminus \cC$ can be written in a unique way as
\eqn{stop}
$$
x=S_{\fw}(y)\,, \qquad \mbox{where} \ \ y\in \cD_{\infty} \ \mbox{if $\fw=\emptyset$} \ \ \mbox{and} \ \ y\in \cD_{0} \ \mbox{if $\fw\not=\emptyset$}\,.
$$
\item If $x=S_{\fw}(y)$ with $\snr{\fw}=k\geq 1$ and $y\in \cD_0$, then
\eqn{distC}
$$
(4R-1)\lambda^{k+1}\leq \dist(x,\cC)\leq (4R+1)\lambda^k\,.
$$
Moreover, $\dist(x,\cC)\geq (4R-1)\lambda$ for every $x\in \cD_{\infty}$.
\end{itemize}
\end{lemma}
\begin{proof}
For $k\geq 1$ set $\cC^{k}:=\bigcup_{\snr{\fw}=k}S_{\fw}(\overline{B_{4R}})$. By Lemma \ref{l.11}, $\{\cC^{k}\}$ is a decreasing sequence of compact sets, and therefore $\cC$ is compact. If $x\in \cC$, then for every $k\geq 1$ there exists a unique word $\fw_k$ of length $k$ such that $x\in S_{\fw_k}(\overline{B_{4R}})$, and again by Lemma \ref{l.11} the word $\fw_{k+1}$ is obtained by adding a letter to $\fw_k$. This yields a sequence $\{i_j\}$ such that $\fw_k=(i_1,\ldots,i_k)$ and, as $\snr{x-x_{\fw_k}}\leq 4R\lambda^k$, by \rif{words} we conclude that $x=\sum_j\lambda^{j-1}x_{i_j}$. Conversely, if $x$ is the sum of such a series, then for every $k\geq 1$, using that $\lambda\leq 1/4$ and $\snr{x_i}\leq 1/2$ we find
$$
\snr{x-x_{\fw_k}}=\lambda^k\, \Big| \sum_{j>k}\lambda^{j-k-1}x_{i_j}\Big|\leq \frac{\lambda^k}{2(1-\lambda)}\leq \frac{2\lambda^k}{3}\,,
$$
so that $x\in \cC^{k}$. This proves \rif{cantor2} and, at the same time, \rif{pieces}, since $\cC_{\fw}$ is the set of the points in \rif{cantor2} corresponding to sequences starting with $\fw$. The remaining properties in the first assertion follow from \rif{cantor2} and \rif{centres}. We now come to \rif{stop}. If $x\in \cD_{\infty}$ we take $\fw=\emptyset$. Otherwise there exists a unique $i_1$ such that $x\in S_{i_1}(B_{4R})$ and we consider $y_1:=S_{i_1}^{-1}(x)\in B_{4R}$. If $y_1\in \cD_{\infty}$, and therefore $y_1\in \cD_0$, we stop and take $\fw=(i_1)$. Otherwise there exists a unique $i_2$ such that $y_1\in S_{i_2}(B_{4R})$, and we proceed in the same way. If this procedure did not stop after a finite number of steps, then we would have $x\in \cC^{k}$ for every $k\geq 1$, that is $x\in \cC$. The representation in \rif{stop} is unique since the choice made at each step of the above procedure is forced. Finally, let $x$ be as in \rif{distC}. As $\cC\subset \overline{B_{2/3}}$ and $\snr{y}<4R$, we have $\dist(x,\cC_{\fw})=\lambda^k\dist(y,\cC)\leq (4R+2/3)\lambda^k$, which proves the upper bound in \rif{distC}. On the other hand, $y$ does not belong to any of the balls $S_i(B_{4R})$, while $\cC\subset \bigcup_iS_i(\overline{B_{2/3}})$ by \rif{pieces}; therefore $\dist(y,\cC)\geq (4R-2/3)\lambda$ and so $\dist(x,\cC_{\fw})\geq (4R-1)\lambda^{k+1}$. If $\ti{\fw}\not=\fw$ is another word of length $k$, then $\snr{x_{\fw}-x_{\ti{\fw}}}>8R\lambda^k$ by Lemma \ref{l.11}, and \rif{pieces} gives $\dist(x,\cC_{\ti{\fw}})\geq (4R-2/3)\lambda^k$. As $\cC$ is the union of the sets $\cC_{\ti{\fw}}$ with $\snr{\ti{\fw}}=k$, the lower bound in \rif{distC} follows. The last assertion has been proved along the way.
\end{proof}
\subsection{The gradient of $U$} We now derive a representation formula for the gradient of $U$ outside $\cC$, in terms of the matrices considered in Section \ref{compsec}. With $\fw=(i_1,\ldots,i_k)$ being a word of length $k\geq 1$, we define
\eqn{xiw}
$$
\xi_{\fw}:=\mu \etai\sum_{j=1}^k\Lambda^{j-1-k}f_{i_j}\in \R^m\,,\qquad \mbox{and}\qquad \xi_{\emptyset}:=0\,.
$$
These are the shifts generated by the markers of the centres met along the word $\fw$. Note that \rif{choicem}$_2$ and \rif{choice} imply
\eqn{xiw2}
$$
\snr{\xi_{\fw}}\leq \mu \etai\sum_{j=1}^{\infty}\Lambda^{-j}=\frac{\mu\etai}{\Lambda-1}\leq \delta_0\qquad \mbox{and} \qquad \xi_{\fw i}=\frac{\xi_{\fw}+\mu\etai f_i}{\Lambda}
$$
for every word $\fw$ and every $i\in \{1,\ldots,m\}$, so that the shifts are admissible in Proposition \ref{p.2}.
\begin{lemma}\label{l.14}
The map $U$ belongs to $C^{\infty}(\R^3\setminus \cC;\bY)$. Moreover, if $x\in \R^3\setminus \cC$ is written as in \eqref{stop}, with $\snr{\fw}=k\geq 0$, then
\eqn{word}
$$
DU(x)=\Lambda^kX_{\xi_{\fw}}(y)\,,
$$
where the notation in \eqref{defX} is used. As a consequence
\eqn{size}
$$
\frac{\Lambda^k}{c_*}\leq \snr{DU(x)}\leq c^*\Lambda^{k+1}\,,
$$
where the left-hand side inequality requires that $\snr{y}\leq 4R$, and therefore holds in particular when $k\geq 1$.
\end{lemma}
\begin{proof}
With the notation of the proof of Lemma \ref{l.13}, the support of $v_j$ is contained in $\cC^{j}$ for every $j\geq 1$. If $x\not \in \cC$, then there exists $j_0$ such that $x\not\in \cC^{j_0}$ and, as the sets $\cC^{j}$ are closed and decreasing, a whole neighbourhood of $x$ does not intersect $\cC^{j}$ for $j\geq j_0$. Therefore $U=U_{j_0}$ in such a neighbourhood, and $U$ is smooth around $x$. We now prove \rif{word} by induction on $k$. When $k=0$, we have $x=y\in \cD_{\infty}$ and, by Proposition \ref{p.3}, $U=V$ in a neighbourhood of $\cD_{\infty}$; then \rif{word} follows as $\xi_{\emptyset}=0$. Next, differentiating \rif{copy} and recalling \rif{affine} and \rif{defI}, we find
\eqn{copyder}
$$
DU(S_i(z))=\Lambda\left[DU(z)+\Big(0,\cI\Big(\frac{\mu\etai f_i}{\Lambda}\Big)\Big)\right]\qquad \mbox{for every $z\in B_{4R}\setminus \cC$}\,.
$$
Let now $k\geq 1$ and $\fw=(i_1,\ldots,i_k)$, and set $\fw':=(i_2,\ldots,i_k)$, with $\fw'=\emptyset$ when $k=1$. Then $x=S_{i_1}(z)$, where $z:=S_{\fw'}(y)\in B_{4R}\setminus \cC$. Using \rif{copyder} and the induction assumption for $z$, we obtain
$$
DU(x)=\Lambda^k\left[DV(y)+\big(0,\cI(\xi_{\fw'}+\Lambda^{-k}\mu\etai f_{i_1})\big)\right]=\Lambda^kX_{\xi_{\fw}}(y)\,,
$$
where the last identity follows from \rif{xiw}. Finally, the left-hand side inequality in \rif{size} follows from \rif{word}, \rif{xiw2} and \rif{lower}. As for the right-hand side one, we observe that if $y\in \cD_{\infty}$ and $\rr_i(y)\geq 1/2$ for some $i$, then $\snr{y-x_i}\geq 4R\lambda$ and therefore Lemma \ref{l.7} and \rif{scales2} imply $\rr_i(y)\leq \Lambda/[K(4R)^{\gamma}]\leq \Lambda$. Thus $\rr(y)\leq \Lambda$, and the assertion follows from \rif{word} and \rif{upper}.
\end{proof}
The first consequence of Lemma \ref{l.14} is that the gradient of $U$ blows up at $\cC$ with rate $\alpha$.
\begin{proposition}\label{p.4}
There exists a constant $c\equiv c(s,\alpha)\geq 1$ such that
\eqn{powerU}
$$
\frac{1}{c\, [\dist(x,\cC)]^{\alpha}}\leq \snr{DU(x)}\leq \frac{c}{[\dist(x,\cC)]^{\alpha}}
$$
holds whenever $x\in \R^3\setminus \cC$ is such that $\dist(x,\cC)<(4R-1)\lambda$.
\end{proposition}
\begin{proof}
By the last assertion of Lemma \ref{l.13}, the point $x$ does not belong to $\cD_{\infty}$, and therefore $x=S_{\fw}(y)$ with $y\in \cD_0$ and $\snr{\fw}=k\geq 1$. As $\Lambda^k=\lambda^{-\alpha k}$, inequalities \rif{distC} give
$$
\frac{1}{\Lambda\, [\dist(x,\cC)]^{\alpha}}\leq \Lambda^k\leq \frac{(4R+1)^{\alpha}}{[\dist(x,\cC)]^{\alpha}}\,,
$$
and \rif{powerU} follows from \rif{size}.
\end{proof}
\subsection{The comparison estimate across the scales} We are now ready to prove that the null Lagrangian $Q$ satisfies an inequality as in \rif{goal} on the whole set of the gradients of $U$. By \rif{word}, gradients of the same generation are compared via Proposition \ref{p.2}. For different generations, the gap between the sizes of the gradients created by taking $m$ large in \rif{choicem} comes into play. As the sizes of the gradients of two consecutive generations overlap, see \rif{size}, in this case we shall also use \rif{collar} to move, when needed, a point from one generation to the next one.
\begin{proposition}\label{p.5}
The inequality
\eqn{all}
$$
Q(DU(x)-DU(\ti x))\geq \frac{\snr{DU(x)-DU(\ti x)}^2}{8c_1}
$$
holds for all $x,\ti x\in \R^3\setminus \cC$, where $c_1\equiv c_1(s,\alpha)$ is the constant appearing in Proposition \ref{p.2}.
\end{proposition}
\begin{proof}
We write $x=S_{\fw}(y)$ and $\ti x=S_{\ti{\fw}}(\ti y)$ as in \rif{stop}, and we set $k:=\snr{\fw}$ and $l:=\snr{\ti{\fw}}$. As $Q$ is even, we can assume that $k\leq l$. By Lemma \ref{l.14} we have
\eqn{twopoints}
$$
DU(x)=\Lambda^kX_{\xi_{\fw}}(y)\qquad \mbox{and}\qquad DU(\ti x)=\Lambda^lX_{\xi_{\ti{\fw}}}(\ti y)\,,
$$
and \rif{xiw2} guarantees that Proposition \ref{p.2} can be applied to the matrices on the right-hand sides of \rif{twopoints}. We distinguish three cases.

\emph{Case 1: $k=l$.} In this case \rif{all} follows from \rif{twopoints} and \rif{single}, as $Q$ is homogeneous of degree two.

\emph{Case 2: $k<l$ and $\rr(y)\leq 2\Te$.} As $l\geq 1$, we have $\ti y\in \cD_0\subset B_{4R}$, and therefore \rif{twopoints}, \rif{lower} and \rif{alone} give
\eqn{case2}
$$
\snr{DU(\ti x)}\geq \frac{\Lambda^l}{c_*}\qquad \mbox{and}\qquad Q(DU(\ti x))\geq \frac{\snr{DU(\ti x)}^2}{c_1}\,.
$$
On the other hand, by \rif{twopoints} and \rif{upper} we have
\eqn{case22}
$$
\snr{DU(x)}\leq 2c^*\Te\Lambda^k\leq 2c^*\Te\Lambda^{l-1}\leq \frac{2c_*c^*\Te}{\Lambda}\, \snr{DU(\ti x)}\stackleq{choicem}\frac{\snr{DU(\ti x)}}{6\ell c_1}\,.
$$
Recalling that $\nr{Q}\leq \ell$ by \rif{normQ}, we can apply the second part of Lemma \ref{l.1} with $\mathfrak{n}=\ell$, $a=c_1$, $X=DU(\ti x)$ and $Y=DU(x)$, and \rif{all} follows from \rif{ratio2}.

\emph{Case 3: $k<l$ and $\rr(y)>2\Te$.} Let $i$ be the unique index such that $\rr_i(y)>2\Te$. By Lemma \ref{l.11} this means that $y=S_i(z)$ for some $z$ such that $0<\snr{z}<\rho_{\Lambda}$. On the other hand, $y\in \cD_{\infty}$ and therefore $y\not \in S_i(B_{4R})$, that is $\snr{z}\geq 4R$. Identity \rif{collar} holds in the open annulus $B_{\rho_{\Lambda}}\setminus \overline{B_{2R}}$, which contains $z$; differentiating it at $z$, and recalling \rif{affine} and \rif{defI}, we find $DV(y)=\Lambda DV(z)+(0,\cI(\mu\etai f_i))$, so that \rif{xiw2} yields
\eqn{promote}
$$
DU(x)=\Lambda^k\left[DV(y)+(0,\cI(\xi_{\fw}))\right]=\Lambda^{k+1}X_{\xi_{\fw i}}(z)\,.
$$
In other words, the gradient at $x$ is also the gradient generated, at the level $k+1$, by a point $z$ which is far from the origin. If $l=k+1$, then \rif{all} follows from \rif{promote}, \rif{twopoints}$_2$ and \rif{single}, exactly as in Case 1. If $l\geq k+2$, we observe that $\snr{z}\geq 4R$ implies $\rr(z)\leq 1$ by \rif{propPhi}$_2$ and \rif{rhoi}, so that \rif{promote} and \rif{upper} give $\snr{DU(x)}\leq c^*\Lambda^{k+1}\leq c^*\Lambda^{l-1}$. As \rif{case2} is still valid, we can proceed exactly as in \rif{case22}, thereby concluding as in Case 2. The proof is complete.
\end{proof}
\subsection{Additional components and the set of gradients} In order to apply the extension result of the next section we need the set of the gradients to be a closed submanifold. For this we add three scalar components to the map $U$, which make the position of each regular point readable from the gradient. We define
\eqn{defp}
$$
\fp(x):=(x_2x_3,x_1x_3,x_1x_2)\,, \qquad D\fp(x)=
\begin{pmatrix}
0&x_3&x_2\\
x_3&0&x_1\\
x_2&x_1&0
\end{pmatrix}\,, \qquad x\in \R^3\,,
$$
and
\eqn{defhatU}
$$
\hat U:=(U,\fp)\colon \R^3\to \bY\times \R^3\,.
$$
The matrix $D\fp(x)$ is symmetric, it has zero trace and it depends linearly on $x$. Therefore the quadratic null Lagrangian $\cE_2$ in \rif{defE2} satisfies
\eqn{propQ3}
$$
-\cE_2(D\fp(x))=\frac{\snr{D\fp(x)}^2}{2}=\snr{x}^2\qquad \mbox{for every $x\in \R^3$}\,.
$$
Finally, recalling \rif{defQ}, on the space $\bX\times \R^{3\times 3}=(\bY\times \R^3)\otimes \R^3$ we define
\eqn{finalQ}
$$
\cQ(Z,M,Y):=Q(Z,M)-\cE_2(Y)=Q_1(Z)+Q_2(M)-\cE_2(Y)\,.
$$
This is again a quadratic null Lagrangian and $\nr{\cQ}\leq \ell$ by \rif{propE2} and \rif{normQ}.
\begin{lemma}\label{l.15}
The set
\eqn{defK}
$$
\cK:=\left\{D\hat U(x)\, \colon \, x\in \R^3\setminus \cC\right\}\subset \bX\times \R^{3\times 3}
$$
is a closed, smooth, embedded submanifold of $\bX\times \R^{3\times 3}$, of dimension three. Moreover
\eqn{goalK}
$$
\cQ(X-\ti X)\geq \frac{\snr{X-\ti X}^2}{8c_1}\qquad \mbox{holds for all $X,\ti X\in \cK$}\,.
$$
\end{lemma}
\begin{proof}
As $D\fp$ is linear, by \rif{all} and \rif{propQ3} for all $x,\ti x\in \R^3\setminus \cC$ we have
\begin{eqnarray*}
\cQ(D\hat U(x)-D\hat U(\ti x))&=&Q(DU(x)-DU(\ti x))-\cE_2(D\fp(x-\ti x))\\
&\geq &\frac{\snr{DU(x)-DU(\ti x)}^2}{8c_1}+\frac{\snr{D\fp(x)-D\fp(\ti x)}^2}{2}\,,
\end{eqnarray*}
which gives \rif{goalK}. Next, consider the linear map $\mathfrak{L}\colon \bX\times \R^{3\times 3}\to \R^3$ defined by $\mathfrak{L}(Z,M,Y):=(Y_{23},Y_{13},Y_{12})$. By \rif{defp} we have $\mathfrak{L}(D\hat U(x))=x$ for every $x\in \R^3\setminus \cC$. Therefore the smooth map $D\hat U\colon \R^3\setminus \cC\to \bX\times \R^{3\times 3}$ admits a continuous, linear left inverse. It follows that it is an injective immersion and a homeomorphism onto its image $\cK$, which is therefore a smooth embedded submanifold. It remains to prove that $\cK$ is closed. Let $\{y_j\}\subset \R^3\setminus \cC$ be such that $D\hat U(y_j)\to X$. Then $y_j=\mathfrak{L}(D\hat U(y_j))\to \mathfrak{L}(X)=:x$. If it were $x\in \cC$, then we would have $\dist(y_j,\cC)\to 0$, and Proposition \ref{p.4} would imply $\snr{DU(y_j)}\to \infty$, which is impossible. Therefore $x\in \R^3\setminus \cC$ and, by continuity, $X=D\hat U(x)\in \cK$.
\end{proof}
We conclude this section by observing that, recalling \rif{dimsl}, the dimension of the target space $\bY\times \R^3=(\Sl)^m\times (\R^{3})^m\times \R^3$ of $\hat U$ is
\eqn{laenne}
$$
N:=m\left[\binom{\ell+2}{2}+3\right]+3\,.
$$

\section{An extension result}\label{extsec}
In this section we prove the extension result which, starting from \rif{goalK}, provides the integrand $F$ of Theorem \ref{t.1}. Results of this type are a basic ingredient in \cite{SY1, SY2, MS}. What matters here is that, although the set $\cK$ in \rif{defK} is unbounded, we need an integrand whose Hessian is bounded on the whole space. For this we use an argument based on infimal convolutions, that is, on the Moreau-Yosida regularisation of convex functions.
\begin{proposition}\label{p.6}
Let $\bV$ be an Euclidean space, let $\cK\subset \bV$ be a nonempty, closed, smooth embedded submanifold, and let $\cQ\colon \bV\to \R$ be a quadratic form such that
\eqn{extass}
$$
\cQ(X-\ti X)\geq \frac{\snr{X-\ti X}^2}{a}\qquad \mbox{holds for all $X,\ti X\in \cK$}\,,
$$
where $a\geq 1$. Then there exist a function $G\in C^{\infty}(\bV)$ and constants $0<\nu\leq L$, depending only on $a$ and $\nr{\cQ}$, such that
\eqn{ext1}
$$
\nu \snr{\xi}^2\leq \langle \partial^2G(X)\xi,\xi\rangle \leq L\snr{\xi}^2\qquad \mbox{holds for all $X,\xi\in \bV$}
$$
and
\eqn{ext2}
$$
G=\cQ \quad \mbox{and} \quad \partial G=\partial \cQ \qquad \mbox{hold on $\cK$}\,.
$$
\end{proposition}
\begin{proof}
We denote by $\bA\colon \bV\to \bV$ the symmetric linear map such that $\cQ(X)=\langle \bA X,X\rangle/2$, so that $\partial \cQ(X)=\bA X$, and by $\nr{\bA}=2\nr{\cQ}$ its operator norm. A natural candidate for $G$ is the supremum of the paraboloids touching $\cQ$ from below along $\cK$. This function has the required lower bound on the Hessian, but it might develop corners far from $\cK$. To remove them we shall take an infimal convolution with a quadratic kernel. As this operation moves the contact points in the direction of the gradient, we preliminarily move the data in the opposite direction. The proof is in four steps.

\step{1}{Moving the data.} We fix
\eqn{deftau}
$$
\tau:=\min \left\{\frac{1}{2(1+\nr{\bA})},\frac{1}{a(1+\nr{\bA})^2}\right\}\,, \qquad \mbox{so that}\qquad \tau \nr{\bA}\leq \frac 12\,, \quad \tau \nr{\bA}^2\leq \frac 1a\,,
$$
and we set
$$
\bT:=\mathbb{I}-\tau \bA\,, \qquad \cK':=\bT(\cK)\,, \qquad \cQ_{\tau}(Y):=\frac 12\langle \bA\bT^{-1}Y,Y\rangle\,,
$$
where $\mathbb{I}$ denotes the identity of $\bV$. By \rif{deftau} the map $\bT$ is symmetric and invertible, it commutes with $\bA$ and $\snr{X}/2\leq \snr{\bT X}\leq 3\snr{X}/2$ holds for every $X\in \bV$. Therefore $\cK'$ is again a nonempty, closed, smooth embedded submanifold, and $\cQ_{\tau}$ is a quadratic form with gradient $\partial \cQ_{\tau}(Y)=\bA\bT^{-1}Y$. For every $X\in \bV$ we have
\eqn{shift}
$$
\partial \cQ_{\tau}(\bT X)=\bA X\qquad \mbox{and}\qquad \cQ_{\tau}(\bT X)=\frac 12\langle \bA X,X-\tau \bA X\rangle =\cQ(X)-\frac{\tau}{2}\snr{\bA X}^2\,.
$$
In other words, $\cQ_{\tau}$ has at the point $\bT X$ the gradient that $\cQ$ has at $X$. This is exactly the way infimal convolution with the kernel $\snr{\cdot}^2/(2\tau)$ transports first order information, see \rif{gradG0} and \rif{projK} below; the correction of the value in \rif{shift} is designed accordingly.
Using \rif{shift}, \rif{extass} and \rif{deftau}, for all $X,\ti X\in \cK$ we find
$$
\cQ_{\tau}(\bT X-\bT \ti X)\geq \left(\frac 1a-\frac{\tau \nr{\bA}^2}{2}\right)\snr{X-\ti X}^2\geq \frac{\snr{X-\ti X}^2}{2a}\geq \frac{2\snr{\bT X-\bT \ti X}^2}{9a}\,.
$$
Therefore, setting
$$
\sigma:=\frac{1}{10a}\qquad \mbox{and}\qquad \cP(Y):=\cQ_{\tau}(Y)-\sigma \snr{Y}^2\,,
$$
we conclude with
\eqn{coerc}
$$
\cP(Y-\ti Y)\geq \sigma \snr{Y-\ti Y}^2\qquad \mbox{for all $Y,\ti Y\in \cK'$}\,.
$$
\step{2}{A strongly convex function which is smooth near $\cK'$.} For $Y\in \bV$ we define
\begin{eqnarray}
\notag f(Y)&:=&\sup_{W\in \cK'}\left\{\cQ_{\tau}(W)+\langle \partial \cQ_{\tau}(W),Y-W\rangle+\sigma \snr{Y-W}^2\right\}\\
&=&\cQ_{\tau}(Y)-\inf_{W\in \cK'}\cP(Y-W)\,,\label{support}
\end{eqnarray}
where the second equality follows from \rif{polar}$_2$, applied to $\cQ_{\tau}$. We fix $W_0\in \cK'$. For $Y\in \bV$ and $W\in \cK'$, by \rif{polar}$_1$, \rif{bil} and \rif{coerc} we have
\begin{eqnarray*}
\cP(Y-W)&=&\cP(W_0-W)+2\cP(Y-W_0,W_0-W)+\cP(Y-W_0)\\
&\geq &\sigma \snr{W-W_0}^2-2\nr{\cP}\snr{Y-W_0}\snr{W-W_0}-\nr{\cP}\snr{Y-W_0}^2\,.
\end{eqnarray*}
As $\cK'$ is closed, this implies that the infimum in \rif{support} is attained, and that the set of the points $W$ where this happens stays bounded when $Y$ varies in a bounded set. In particular, $f$ is real valued. Moreover, the first line of \rif{support} shows that
\eqn{strong}
$$
Y\mapsto f(Y)-\sigma \snr{Y}^2\qquad \mbox{is convex}\,,
$$
being the supremum of a family of affine functions. Next, we prove that
\eqn{contact}
$$
f=\cQ_{\tau} \quad \mbox{and} \quad \partial f=\partial \cQ_{\tau} \quad \mbox{on $\cK'$}\,, \qquad \mbox{and $f$ is smooth in a neighbourhood of $\cK'$}\,.
$$
Let $Y_0\in \cK'$. By \rif{coerc}, the function $W\mapsto \cP(Y_0-W)$ is positive on $\cK'\setminus \{Y_0\}$ and it vanishes at $Y_0$; therefore $f(Y_0)=\cQ_{\tau}(Y_0)$. Let now $Y_j\to Y_0$ and let $W_j\in \cK'$ be such that the infimum in \rif{support} for $Y=Y_j$ is attained at $W_j$. Then $\{W_j\}$ is bounded and $\cP(Y_j-W_j)\leq \cP(Y_j-Y_0)\to 0$, so that any limit point $W\in \cK'$ of $\{W_j\}$ satisfies $\cP(Y_0-W)\leq 0$; again \rif{coerc} gives $W=Y_0$. This means that
\eqn{minconv}
$$
\mbox{minimum points in \rif{support} converge to $Y_0$ when $Y\to Y_0$}\,.
$$
Let now $w\colon \mathcal{U}\to \cK'$ be a smooth local parametrization of $\cK'$ around $Y_0$. That is, $\mathcal{U}\subset \R^d$ is an open neighbourhood of the origin, where $d$ is the dimension of $\cK$, the map $w$ is a smooth embedding with $w(0)=Y_0$, and $w(\mathcal{U})$ is a relatively open subset of $\cK'$. Consider the smooth function $(Y,v)\mapsto \cP(Y-w(v))$. Its gradient with respect to $v$ vanishes at $(Y_0,0)$, while, as $\partial \cP(0)=0$, its Hessian with respect to $v$ at $(Y_0,0)$ is the quadratic form
$$
\eta\mapsto 2\cP(Dw(0)\eta)\geq 2\sigma \snr{Dw(0)\eta}^2\,, \qquad \eta\in \R^d\,.
$$
The last inequality follows applying \rif{coerc} to the points $w(t\eta)$ and $w(0)$, dividing by $t^2$ and letting $t\to 0$. As $Dw(0)$ is injective, this Hessian is positive definite, and the implicit function theorem yields a smooth map $Y\mapsto v(Y)$, defined in a neighbourhood of $Y_0$, such that $v(Y_0)=0$ and such that $v(Y)$ is the unique solution to $\partial_v[\cP(Y-w(v))]=0$ in a neighbourhood of the origin. On the other hand, by \rif{minconv}, and since $\cK'$ is embedded, when $Y$ is close enough to $Y_0$ every minimum point in \rif{support} is of the form $w(v)$ with $v$ close to the origin, and therefore it coincides with $w(v(Y))$. We conclude that
$$
f(Y)=\cQ_{\tau}(Y)-\cP(Y-w(v(Y)))
$$
holds in a neighbourhood of $Y_0$, so that $f$ is smooth there. Differentiating this last identity at $Y_0$, and using again that $\partial \cP(0)=0$, we find $\partial f(Y_0)=\partial \cQ_{\tau}(Y_0)$. The proof of \rif{contact} is complete.

\step{3}{Infimal convolution.} For $X\in \bV$ we define
\eqn{defG0}
$$
G_0(X):=\min_{Y\in \bV}\left\{f(Y)+\frac{\snr{X-Y}^2}{2\tau}\right\}\,.
$$
By \rif{strong} the function $f$ is convex, and therefore the function to minimise in \rif{defG0} is strictly convex and coercive. Therefore the minimum in \rif{defG0} is attained at a unique point, that we denote by $Y(X)$. We have that
\eqn{supportineq}
$$
Y=Y(X)\quad \Longleftrightarrow \quad f(W)-f(Y)\geq \frac{\langle X-Y,W-Y\rangle}{\tau} \quad \mbox{holds for every $W\in \bV$}\,.
$$
Indeed, if $Y=Y(X)$, testing the minimality of $Y$ with $Y+t(W-Y)$, for $t\in (0,1)$, estimating $f(Y+t(W-Y))\leq (1-t)f(Y)+tf(W)$, dividing by $t$ and letting $t\to 0$, we obtain the inequality in \rif{supportineq}. Conversely, adding $[\snr{X-W}^2-\snr{X-Y}^2]/(2\tau)$ to both sides of such inequality yields
$$
f(W)+\frac{\snr{X-W}^2}{2\tau}-f(Y)-\frac{\snr{X-Y}^2}{2\tau}\geq \frac{\snr{W-Y}^2}{2\tau}\geq 0\,,
$$
that is $Y=Y(X)$. Let now $X,\ti X\in \bV$ and set $Y:=Y(X)$ and $\ti Y:=Y(\ti X)$. Writing the inequality in \rif{supportineq} for $X$ with $W=\ti Y$, and for $\ti X$ with $W=Y$, and adding the resulting inequalities, we obtain
\eqn{firm}
$$
\snr{Y-\ti Y}^2\leq \langle X-\ti X,Y-\ti Y\rangle\,.
$$
This implies that both the maps $X\mapsto Y(X)$ and $X\mapsto X-Y(X)$ are Lipschitz continuous with constant one; for the second one expand $\snr{(X-\ti X)-(Y-\ti Y)}^2$ and use \rif{firm}. We now use $Y(X)$ as a competitor in the definition of $G_0(X+\xi)$, and $Y(X+\xi)$ as a competitor in the definition of $G_0(X)$. This gives
$$
\frac{\langle X+\xi-Y(X+\xi),\xi\rangle}{\tau}-\frac{\snr{\xi}^2}{2\tau}\leq G_0(X+\xi)-G_0(X)\leq \frac{\langle X-Y(X),\xi\rangle}{\tau}+\frac{\snr{\xi}^2}{2\tau}
$$
for all $X,\xi\in \bV$. As the first terms on the two sides differ at most by $\snr{\xi}^2/\tau$, we conclude that
\eqn{gradG0}
$$
G_0\in C^{1}(\bV)\,, \qquad \partial G_0(X)=\frac{X-Y(X)}{\tau}\,, \qquad \snr{\partial G_0(X)-\partial G_0(\ti X)}\leq \frac{\snr{X-\ti X}}{\tau}\,.
$$
As for a lower bound, completing the square we have
$$
\sigma \snr{Y}^2+\frac{\snr{X-Y}^2}{2\tau}=\frac{\sigma \snr{X}^2}{1+2\tau \sigma}+\frac{1+2\tau \sigma}{2\tau}\left| Y-\frac{X}{1+2\tau\sigma}\right|^2\,,
$$
and therefore
$$
G_0(X)-\frac{\sigma \snr{X}^2}{1+2\tau \sigma}=\min_{Y\in \bV}\left\{f(Y)-\sigma \snr{Y}^2+\frac{1+2\tau \sigma}{2\tau}\left| Y-\frac{X}{1+2\tau\sigma}\right|^2\right\}\,.
$$
By \rif{strong}, the function in curly brackets is jointly convex with respect to $(X,Y)$, and so its minimum with respect to $Y$ is a convex function of $X$. Together with \rif{gradG0}, this implies that $G_0$ is twice differentiable almost everywhere, with
\eqn{C11}
$$
b\snr{\xi}^2\leq \langle \partial^2G_0(X)\xi,\xi\rangle \leq \frac{\snr{\xi}^2}{\tau}\,, \qquad \mbox{where}\qquad b:=\frac{2\sigma}{1+2\tau \sigma}\,,
$$
for almost every $X\in \bV$ and every $\xi \in \bV$. We now look at what happens near $\cK$. Let $X\in \cK$. By \rif{contact} and \rif{shift} we have $\partial f(\bT X)=\partial \cQ_{\tau}(\bT X)=\bA X=(X-\bT X)/\tau$. As $f$ is convex, this means that the inequality in \rif{supportineq} is satisfied with $Y=\bT X$, and therefore
\eqn{projK}
$$
Y(X)=\bT X\qquad \mbox{for every $X\in \cK$}\,.
$$
Using \rif{projK}, \rif{defG0}, \rif{contact}, \rif{shift} and \rif{gradG0}, for every $X\in \cK$ we then obtain
\eqn{G0K}
$$
G_0(X)=\cQ_{\tau}(\bT X)+\frac{\tau}{2}\snr{\bA X}^2=\cQ(X)\qquad \mbox{and}\qquad \partial G_0(X)=\bA X=\partial \cQ(X)\,.
$$
Finally, we prove that $G_0$ is smooth in an open set $\mathcal{O}$ containing $\cK$. For this, let $X_0\in \cK$. By \rif{contact} and \rif{strong}, the function $f$ is smooth in a neighbourhood of $\bT X_0$, where its Hessian is positive definite. Therefore the differential of the map $Y\mapsto Y+\tau \partial f(Y)$ is positive definite in such a neighbourhood, and the inverse function theorem implies that this map is a smooth diffeomorphism between a neighbourhood $\mathcal{V}$ of $\bT X_0$ and a neighbourhood of $\bT X_0+\tau \partial f(\bT X_0)=X_0$. On the other hand, the map $X\mapsto Y(X)$ is continuous and $Y(X_0)=\bT X_0$ by \rif{projK}; therefore $Y(X)\in \mathcal{V}$ when $X$ is close enough to $X_0$. For such points $X$, the inequality in \rif{supportineq} and the differentiability of $f$ at $Y(X)$ imply $\partial f(Y(X))=(X-Y(X))/\tau$, that is, $Y(X)+\tau \partial f(Y(X))=X$. We conclude that $X\mapsto Y(X)$ is smooth in a neighbourhood of $X_0$, and so is $G_0$ by \rif{gradG0}. Notice that \rif{C11} then holds at every point of $\mathcal{O}$.

\step{4}{Smoothing far from $\cK$ and conclusion.} The open sets $\mathcal{O}$ and $\bV\setminus \cK$ cover $\bV$. Let $\{\psi_j\}_{j\geq 1}\subset C^{\infty}_c(\bV)$ be a locally finite partition of unity subordinate to this covering, that is, $0\leq \psi_j\leq 1$, $\sum_j\psi_j\equiv 1$, every point of $\bV$ has a neighbourhood intersecting only finitely many of the supports $\supp \psi_j$, and each of such supports is contained either in $\mathcal{O}$ or in $\bV\setminus \cK$. If $\supp \psi_j\subset \mathcal{O}$ we set $G_j:=G_0$. Otherwise we set $G_j:=G_0*\rho_{\delta_j}$, where $\{\rho_{\delta}\}_{\delta>0}$ is a family of standard mollifiers and, recalling \rif{gradG0}, the number $\delta_j>0$ is taken so small that
\eqn{mollchoice}
$$
2\nr{\partial \psi_j}_{L^{\infty}}\snr{\partial G_j-\partial G_0}+\nr{\partial^2\psi_j}_{L^{\infty}}\snr{G_j-G_0}\leq \frac{b}{2^{j+1}}\qquad \mbox{holds on $\supp \psi_j$}\,.
$$
In both cases $G_j$ is smooth in a neighbourhood of $\supp \psi_j$, where it satisfies \rif{C11} at every point. We define
$$
G:=\sum_{j\geq 1}\psi_jG_j\in C^{\infty}(\bV)\,.
$$
The union of the supports $\supp \psi_j$ which are not contained in $\mathcal{O}$ is a closed set, by local finiteness, and it does not intersect $\cK$. In its complement, which is an open set containing $\cK$, we have $G=G_0$, and therefore \rif{ext2} follows from \rif{G0K}. Moreover, as $\sum_j\partial \psi_j\equiv 0$ and $\sum_j\partial^2\psi_j\equiv 0$, we have
$$
\partial^2G=\sum_{j\geq 1}\psi_j\partial^2G_j+\sum_{j\geq 1}\left[\partial \psi_j\otimes (\partial G_j-\partial G_0)+(\partial G_j-\partial G_0)\otimes \partial \psi_j\right]+\sum_{j\geq 1}(G_j-G_0)\partial^2\psi_j\,.
$$
By \rif{mollchoice}, the quadratic form associated to the sum of the last two series is bounded, in absolute value, by $b\snr{\xi}^2/2$, while the one associated to the first series satisfies \rif{C11}. Therefore \rif{ext1} holds with $\nu:=b/2$ and $L:=1/\tau+b/2$, and the proof is complete.
\end{proof}

\section{Proof of Theorem \ref{t.1}}\label{finalsec}
Here we complete the proof of Theorem \ref{t.1}. The numbers $s,\alpha$ are fixed as in \rif{range}, and all the objects considered in Section \ref{itsec} are available. The proof is divided in several steps, that we distribute over the next subsections.
\subsection{The integrand and the minimizer} We fix an orthonormal basis of $\bY\times \R^3$, thereby identifying this space with $\R^N$, where $N\equiv N(s,\alpha)$ is the integer in \rif{laenne}, and the space $\bX\times \R^{3\times 3}=(\bY\times \R^3)\otimes \R^3$ with $\R^{N\times 3}$. By Lemma \ref{l.15} we can apply Proposition \ref{p.6} with $\bV=\R^{N\times 3}$, with $\cK$ being the set in \rif{defK}, with $\cQ$ being the quadratic null Lagrangian in \rif{finalQ}, and with $a=8c_1$. This provides us with a function $G\in C^{\infty}(\R^{N\times 3})$ satisfying \rif{ext1}-\rif{ext2}, for constants $0<\nu_0\leq L_0$ depending only on $c_1$ and $\ell$, and therefore ultimately on $s,\alpha$. We define
\eqn{defF}
$$
F_3(z'):=G(z')-G(0)-\langle \partial G(0),z'\rangle\,, \qquad F(z):=F_3(z')+\frac{\snr{z''}^2}{2}\,,
$$
where $z'\in \R^{N\times 3}$ and $z\equiv (z',z'')\in \R^{N\times 3}\times \R^{N\times (n-3)}\equiv \R^{N\times n}$. When $n=3$ we simply take $F:=F_3$. Then $F\in C^{\infty}(\R^{N\times n})$ satisfies $F(0)=0$, $\partial_zF(0)=0$ and \rif{ell} with $\nu:=\min\{\nu_0,1\}$ and $L:=\max\{L_0,1\}$. As a consequence
\eqn{growthF}
$$
\begin{cases}
\displaystyle
\ \frac{\nu \snr{z}^2}{2}\leq F(z)\leq \frac{L\snr{z}^2}{2}\,, \qquad \snr{\partial_zF(z)}\leq L\snr{z}\\[10pt]
\displaystyle
\ F(z_2)\geq F(z_1)+\langle \partial_zF(z_1),z_2-z_1\rangle +\frac{\nu \snr{z_2-z_1}^2}{2}
\end{cases}
$$
hold for all $z,z_1,z_2\in \R^{N\times n}$. Finally, recalling \rif{defhatU}, we define
\eqn{defu}
$$
u(x):=\hat U(x')\,, \qquad x=(x',x'')\in \R^3\times \R^{n-3}\,.
$$
The Cantor set $\cC$ is the one defined in \rif{cantor}. By Lemma \ref{l.13} it is compact, and it is contained in $B_1$ and in a line. Moreover, by \rif{cantor2} and \rif{pieces}, for every $k\geq 1$ the set $\cC$ is the union of the $m^k$ sets $\cC_{\fw}$ with $\snr{\fw}=k$, whose diameter does not exceed $4\lambda^k/3$, and whose mutual distance is larger than $2\lambda^k$, since the points $x_{\fw}$ are more than $8R\lambda^k$ far apart from each other. It follows that $\cC$ is totally disconnected. It is also perfect since, given a point of $\cC$ as in \rif{cantor2}, changing the index $i_{k+1}$ produces a different point of $\cC$, whose distance from the original one does not exceed $4\lambda^k/3$. Therefore $\cC$ is a Cantor set.
\subsection{Regularity of $u$ and the gradient blow-up} By Proposition \ref{p.3} the map $U$ is bounded on bounded sets and satisfies \rif{holder}; therefore $U$ is H\"older continuous with exponent $1-\alpha$ on bounded subsets of $\R^3$. As $\fp$ is smooth, by \rif{defu} we conclude that
\eqn{regu}
$$
u\in C^{0,1-\alpha}(\overline{\cB_2};\R^N)\qquad \mbox{and}\qquad u\in W^{2,q}(\cB_2;\R^N) \quad \mbox{whenever} \ \ 1\leq q<\frac{3-s}{1+\alpha}\,,
$$
where we have used the second assertion of Proposition \ref{p.3} and the fact that $u$ does not depend on $x''$. In particular, as $(3-s)/(1+\alpha)>2$ by \rif{range}, we have $u\in W^{1,2}(\cB_2;\R^N)$. Moreover, by Lemma \ref{l.14},
\eqn{smoothu}
$$
u\in C^{\infty}(\R^n\setminus (\cC\times \R^{n-3});\R^N)\,.
$$
We now prove \rif{power}. By \rif{defu} and \rif{defp}, at every point $x$ with $x'\not \in \cC$ we have $\snr{Du(x)}^2=\snr{DU(x')}^2+2\snr{x'}^2$. Therefore, if $x\in \cB_2$ and $0<\dist(x',\cC)\leq d_0:=(4R-1)\lambda/2$, Proposition \ref{p.4} gives
$$
\frac{1}{c\, [\dist(x',\cC)]^{\alpha}}\leq \snr{DU(x')}\leq \snr{Du(x)}\leq \snr{DU(x')}+2\sqrt{2}\leq \frac{c+2\sqrt{2}}{[\dist(x',\cC)]^{\alpha}}\,,
$$
where we have used that $d_0<1$ by \rif{choicem}$_1$. This is \rif{power}.
\subsection{Minimality} We first work in three dimensions and prove that
\eqn{EL3}
$$
\int_{\R^3}\langle \partial F_3(D\hat U),D\varphi\rangle\dx=0\qquad \mbox{holds for every $\varphi \in C^{\infty}_c(\R^3;\R^N)$}\,.
$$
Indeed, by \rif{defK}, \rif{ext2} and \rif{defF}, we have
$$
\partial F_3(D\hat U(x))=\partial \cQ(D\hat U(x))-\partial G(0)\qquad \mbox{for every $x\in \R^3\setminus \cC$}\,,
$$
and therefore almost everywhere, as $\cC$ is negligible. By Proposition \ref{p.3} we have $\hat U\in W^{1,2}_{\loc}(\R^3;\R^N)$, and its pointwise gradient outside $\cC$ coincides almost everywhere with the distributional one. As $\cQ$ is a quadratic null Lagrangian, Lemma \ref{l.2} implies that the integral of $\langle \partial \cQ(D\hat U),D\varphi\rangle$ vanishes, and the same obviously happens for the integral of $\langle \partial G(0),D\varphi\rangle$. This proves \rif{EL3}. Next, let $\varphi \in C^{\infty}_c(\cB_2;\R^N)$, that we extend to $\R^n$ by zero. By \rif{defF} and \rif{defu}, we have $\langle \partial_zF(Du(x)),D\varphi(x)\rangle=\langle \partial F_3(D\hat U(x')),D_{x'}\varphi(x',x'')\rangle$, where $D_{x'}\varphi$ denotes the gradient of $\varphi$ with respect to the first three variables. Applying Fubini's theorem and \rif{EL3}, for every fixed $x''$, we obtain
\eqn{ELn}
$$
\int_{\cB_2}\langle \partial_zF(Du),D\varphi\rangle\dx=0\,.
$$
By \rif{growthF}$_1$ and \rif{regu} we have $\partial_zF(Du)\in L^2(\cB_2;\R^{N\times n})$, and therefore, by density, \rif{ELn} continues to hold whenever $\varphi\in W^{1,2}_0(\cB_2;\R^N)$. For any such $\varphi$, using \rif{growthF}$_2$ with $z_1=Du$ and $z_2=Du+D\varphi$, integrating and using \rif{ELn}, we conclude with
$$
\cF(u+\varphi;\cB_2)-\cF(u;\cB_2)\geq \frac{\nu}{2}\int_{\cB_2}\snr{D\varphi}^2\dx\,.
$$
Note that the integrals involved are finite by \rif{growthF}$_1$. This proves that $u$ is the unique minimizer of $\cF(\cdot;\cB_2)$ in its Dirichlet class.
\subsection{The singular set} We prove that
\eqn{nodiff}
$$
\mbox{$U$ is not differentiable at any point of $\cC$}\,.
$$
Blow-up of the gradient around $\cC$ is not sufficient for this, and we use a more precise argument, based on \rif{copy}. We consider the three collinear points
$$
z_{-}:=\frac{5R}{2}\, e_1\,, \qquad z_0:=3Re_1\,, \qquad z_+:=\frac{7R}{2}\, e_1\,.
$$
They belong to $B_{4R}\setminus B_{2R}$, where $U=V$ is given by \rif{outer}, see Proposition \ref{p.3}. As $t\mapsto t^{\beta}$ is strictly concave on $(0,\infty)$, recalling \rif{defg} we have
$$
\mathfrak{b}:=U(z_-)+U(z_+)-2U(z_0)=\frac{R^{\beta}}{K}\left[\left(\frac 52\right)^{\beta}+\left(\frac 72\right)^{\beta}-2\cdot 3^{\beta}\right]\left(f_0\otimes e_1^{\otimes \ell},0\right)\not=0\,.
$$
Let now $x_0\in \cC$ and let $\{i_j\}$ be a sequence as in \rif{cantor2}; for $k\geq 1$ we set $\fw_k:=(i_1,\ldots,i_k)$. Iterating \rif{copy} we find that
$$
U(S_{\fw_k}(y))=\cA_{\fw_k}(y)+(\lambda\Lambda)^kU(y)\qquad \mbox{holds for every $y\in B_{4R}$}\,,
$$
where $\cA_{\fw_k}$ is an affine map. As $S_{\fw_k}$ is affine too, and $z_0$ is the midpoint of $z_-$ and $z_+$, the affine terms cancel out in the second difference, and we obtain
\eqn{seconddiff}
$$
U(S_{\fw_k}(z_-))+U(S_{\fw_k}(z_+))-2U(S_{\fw_k}(z_0))=(\lambda\Lambda)^k\mathfrak{b}\,.
$$
By \rif{pieces} we have $x_0=S_{\fw_k}(y_0)$ for some $y_0\in \cC\subset \overline{B_{2/3}}$, and therefore the three points $S_{\fw_k}(z_{-})$, $S_{\fw_k}(z_{0})$ and $S_{\fw_k}(z_{+})$ lie within distance $4R\lambda^k$ from $x_0$. If $U$ were differentiable at $x_0$, the left-hand side of \rif{seconddiff} would then be $o(\lambda^k)$ as $k\to \infty$, since the linear part of the first order Taylor expansion of $U$ at $x_0$ cancels out in the second difference. Dividing \rif{seconddiff} by $\lambda^k$ we would get $\Lambda^k\snr{\mathfrak{b}}\to 0$, which is impossible as $\Lambda>1$. This proves \rif{nodiff}. Now, if $u$ were differentiable at a point $(x_0,x'')$ with $x_0\in \cC$, then by \rif{defu} and \rif{defhatU} the map $U$ would be differentiable at $x_0$. We conclude that $u$ is not differentiable at any point of the set $(\cC\times \R^{n-3})\cap \cB_2$, which is therefore contained in $\Sigma_u$. Recalling \rif{smoothu} and \rif{singset}, we have proved that
$$
\Sigma_u=(\cC\times \R^{n-3})\cap \cB_2\,, \qquad u\in C^{\infty}(\cB_2\setminus \Sigma_u;\R^N)\,.
$$
\begin{remark}
The same argument shows that the H\"older continuity exponent $1-\alpha$ in \rif{regu} cannot be improved at any point of the singular set. Indeed, \rif{seconddiff} implies that the oscillation of $U$ in the ball $B_{4R\lambda^k}(x_0)$ is at least $\lambda^{k(1-\alpha)}\snr{\mathfrak{b}}/4$, whenever $x_0\in \cC$ and $k\geq 1$.
\end{remark}
\subsection{The Hausdorff measure of the singular set} We start constructing the natural measure on $\cC$.
\begin{lemma}\label{l.16}
There exists a Borel probability measure $\fm$ on $\R^3$ such that $\fm(\R^3\setminus \cC)=0$ and
\eqn{frost}
$$
\fm(B_{\rr}(x))\leq \lambda^{-s}\rr^{s}\qquad \mbox{holds for every $x\in \R^3$ and $\rr>0$}\,.
$$
\end{lemma}
\begin{proof}
Consider the map $\{1,\ldots,m\}^{\mathbb{N}}\ni \{i_j\}\mapsto \sum_{j}\lambda^{j-1}x_{i_j}\in \cC$, which is onto by \rif{cantor2}, and continuous when $\{1,\ldots,m\}^{\mathbb{N}}$ is equipped with the product topology. We let $\fm$ be the push-forward, via this map, of the product measure assigning weight $1/m$ to each index, at each place. Then, by \rif{pieces} and \rif{scales2}, for every word $\fw$ of length $k\geq 1$ we have $\fm(\cC_{\fw})=m^{-k}=\lambda^{ks}$. Let now $x\in \R^3$ and $\rr>0$. If $\rr\geq \lambda$ then \rif{frost} is trivial, as $\fm$ is a probability measure. Otherwise, let $k\geq 1$ be such that $\lambda^{k+1}\leq \rr<\lambda^k$. As already observed after \rif{defu}, the mutual distance of the sets $\cC_{\fw}$ with $\snr{\fw}=k$ is larger than $2\lambda^k$, and therefore $B_{\rr}(x)$ intersects at most one of them. We conclude with $\fm(B_{\rr}(x))\leq \lambda^{ks}\leq \lambda^{-s}\rr^{s}$.
\end{proof}
We set
\eqn{defCn}
$$
\cC_n:=\cC\times \overline{B^{n-3}_1} \quad \mbox{if $n>3$}\,,\qquad \cC_3:=\cC\,, \qquad \mbox{so that}\qquad \cC_n\subset \Sigma_u\,,
$$
as the points of $\cC_n$ have norm not larger than $(4/9+1)^{1/2}<2$. On $\R^n$ we consider the measure $\fm_n$ defined as the product of $\fm$ and of the restriction of the Lebesgue measure of $\R^{n-3}$ to $B_1^{n-3}$, when $n>3$, and as $\fm_3:=\fm$ when $n=3$. Then $\fm_n$ is a finite Borel measure, $\fm_n(\cC_n)=\fm_n(\R^n)>0$ and, by \rif{frost}, there exists a constant $c\equiv c(n,s,\alpha)$ such that
\eqn{frostn}
$$
\fm_n(\cB_{\rr}(x))\leq c\rr^{n-3+s}\qquad \mbox{holds for every $x\in \R^n$ and $\rr>0$}\,.
$$
Indeed, $\cB_{\rr}(x)$ is contained in the product of the balls with radius $\rr$ of $\R^3$ and $\R^{n-3}$, centred at $x'$ and $x''$, respectively. By \rif{frostn} and \rif{defCn}, Lemma \ref{l.3} gives
$$
\cH^{n-3+s}(\Sigma_u)\geq \cH^{n-3+s}(\cC_n)>0\,.
$$
In order to prove that $\cH^{n-3+s}(\Sigma_u)$ is finite, we fix $k\geq 1$ and cover the ball $B_2^{n-3}$ with cubes of side $\lambda^k$; this can be done using at most $c(n)\lambda^{-k(n-3)}$ cubes. As $\Sigma_u\subset \cC\times B_2^{n-3}$, the products of the $m^k$ sets $\cC_{\fw}$ with $\snr{\fw}=k$ and of these cubes cover $\Sigma_u$, and their diameter does not exceed $c(n)\lambda^k$. Therefore
$$
\cH^{n-3+s}_{c(n)\lambda^k}(\Sigma_u)\leq c(n)m^k\lambda^{-k(n-3)}\lambda^{k(n-3+s)}=c(n)\left(m\lambda^{s}\right)^k\stackrel{\rif{scales2}}{=}c(n)\,.
$$
When $n=3$ this argument simply amounts to cover $\cC$ with the sets $\cC_{\fw}$. Letting $k\to \infty$ we obtain $\cH^{n-3+s}(\Sigma_u)<\infty$, and the proof of \rif{misura} is complete.
\subsection{Second derivatives} The implication $\Longleftarrow$ in \rif{sobolev} has been proved in \rif{regu}. The opposite one is a consequence of the following result, which only uses \rif{power} and the size and the location of the set $\cC$, and which, at the same time, clarifies the role of the bound on $\alpha$ in \rif{range}.
\begin{proposition}\label{p.7}
Let $w\in W^{2,q}(\cB_2;\R^k)$, where $k\geq 1$ and $1\leq q<\infty$, be a map which is of class $C^1$ in $\cB_2\setminus (\cC\times \R^{n-3})$, and assume that there exist numbers $\alpha>0$, $c\geq 1$ and $d_0\in (0,1)$ such that
\eqn{powerw}
$$
\frac{1}{c\, [\dist(x',\cC)]^{\alpha}}\leq \snr{Dw(x)}\leq \frac{c}{[\dist(x',\cC)]^{\alpha}}
$$
holds whenever $x=(x',x'')\in \cB_2$ is such that $0<\dist(x',\cC)\leq d_0$. Then
\eqn{necq}
$$
q<\frac{3-s}{1+\alpha}\,.
$$
In particular, if $q=2$, then $s+2\alpha<1$.
\end{proposition}
\begin{proof}
The proof is in three steps. We use the set $\cC_n$ and the measure $\fm_n$ introduced above.

\step{1}{A lower bound on balls centred on $\cC_n$.} Let $M\geq 2$ be a number to be chosen in a few lines, let $y\in \cC_n$ and let $0<r\leq d_0/(4M)$. We denote $e:=(e_1,0)\in \R^3\times \R^{n-3}$ and consider the balls
$$
\cB':=\cB_{r/4}(y+re)\,, \qquad \cB'':=\cB_{r/4}(y+Mre)\,, \qquad \cB:=\cB_{2Mr}(y)\,.
$$
Then $\cB'\cup \cB''\subset \cB\subset \cB_2$, as $\snr{y}<5/4$ and $2Mr\leq 1/2$. By Lemma \ref{l.13}, the first three coordinates $y'$ of $y$ belong to $\cC$, and $\cC$ is contained in the line spanned by $e_3$, which is orthogonal to $e_1$. It follows that
$$
\begin{cases}
\displaystyle
\ \frac{3r}{4}\leq \dist(x',\cC)\leq \frac{5r}{4}\qquad \mbox{for every $x\in \cB'$}\\[8pt]
\displaystyle
\ \left(M-\frac 14\right)r\leq \dist(x',\cC)\leq \left(M+\frac 14\right)r\leq d_0\qquad \mbox{for every $x\in \cB''$}\,.
\end{cases}
$$
Therefore \rif{powerw} can be used in both balls, and it gives
$$
\inf_{\cB'}\, \snr{Dw}\geq \frac 1c\left(\frac{4}{5r}\right)^{\alpha}\qquad \mbox{and}\qquad \sup_{\cB''}\, \snr{Dw}\leq c\left(M-\frac 14\right)^{-\alpha}r^{-\alpha}\,.
$$
We now choose $M\equiv M(c,\alpha)\geq 2$ so large that $c(M-1/4)^{-\alpha}\leq (4/5)^{\alpha}/(2c)$. Then, setting $\ti c:=4c(5/4)^{\alpha}$, the last display implies
$$
\inf_{\cB'}\, \snr{Dw}-\sup_{\cB''}\, \snr{Dw}\geq \frac{2}{\ti c\, r^{\alpha}}\,.
$$
It follows that the function $\snr{\snr{Dw}-(\snr{Dw})_{\cB}}$ is not smaller than $1/(\ti c\, r^{\alpha})$ either on the whole $\cB'$ or on the whole $\cB''$. On the other hand, $\snr{Dw}\in W^{1,q}(\cB)$ and $\snr{D\snr{Dw}}\leq \snr{D^2w}$ holds almost everywhere. Therefore Poincar\'e's inequality yields
$$
\frac{\snr{\cB_{1/4}}r^{n-q\alpha}}{\ti c^{q}}\leq \int_{\cB}\snr{\snr{Dw}-(\snr{Dw})_{\cB}}^q\dx\leq c(n,q)(Mr)^q\int_{\cB}\snr{D^2w}^q\dx\,.
$$
We conclude that there exists a constant $c_5\geq 1$, depending on $n,q,\alpha$ and on the constant $c$ in \rif{powerw}, but otherwise independent of $y$ and $r$, such that
\eqn{lowerD2}
$$
\int_{\cB_{2Mr}(y)}\snr{D^2w}^q\dx\geq \frac{r^{n-q(1+\alpha)}}{c_5}\qquad \mbox{holds whenever $y\in \cC_n$ and $0<r\leq d_0/(4M)$}\,.
$$
\step{2}{Covering.} We fix $r\in (0,d_0/(4M)]$ and take a maximal family of points $\{y_j\}_{j\leq J}\subset \cC_n$ such that the balls $\cB_{2Mr}(y_j)$ are pairwise disjoint; such a family is finite as $\cC_n$ is bounded. By maximality, the balls $\cB_{4Mr}(y_j)$ cover $\cC_n$, and therefore \rif{frostn} gives
$$
0<\fm_n(\cC_n)\leq \sum_{j\leq J}\fm_n(\cB_{4Mr}(y_j))\leq cJ(4Mr)^{n-3+s}\,.
$$
This means that $J\geq r^{-(n-3+s)}/c$, for a constant $c$ which is independent of $r$. As the balls $\cB_{2Mr}(y_j)$ are pairwise disjoint and contained in the set $\mathcal{N}_r:=\{x\in \cB_2 \, \colon \, \dist(x,\cC_n)<2Mr\}$, summing up inequalities \rif{lowerD2} written for $y=y_j$ we obtain
\eqn{lowerD22}
$$
\int_{\mathcal{N}_r}\snr{D^2w}^q\dx\geq \frac{Jr^{n-q(1+\alpha)}}{c_5}\geq \frac{r^{3-s-q(1+\alpha)}}{c}\,,
$$
where $c\geq 1$ is independent of $r$.

\step{3}{Conclusion.} The set $\cC_n$ is compact and has zero Lebesgue measure, and therefore $\snr{\mathcal{N}_r}\to 0$ when $r\to 0$. By the absolute continuity of the integral, the left-hand side in \rif{lowerD22} tends to zero when $r\to 0$. This forces $3-s-q(1+\alpha)>0$, that is \rif{necq}.
\end{proof}
We can now conclude the proof of Theorem \ref{t.1}. By \rif{regu}, \rif{smoothu} and \rif{power}, the map $u$ satisfies the assumptions of Proposition \ref{p.7} for every $q\in [1,\infty)$ such that $u\in W^{2,q}(\cB_2;\R^N)$. Therefore \rif{necq} holds for any such $q$, and this proves the implication $\Longrightarrow$ in \rif{sobolev}. All the assertions of Theorem \ref{t.1} have been proved.

\end{document}